\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,hmargin=25mm,vmargin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{booktabs,array}
\usepackage{tikz}
\usepackage{xcolor}
\definecolor{navy}{HTML}{164B70}
\definecolor{lagoon}{HTML}{007574}
\definecolor{rust}{HTML}{B24E21}
\usepackage[colorlinks=true,linkcolor=navy,citecolor=lagoon,urlcolor=navy,
  bookmarksnumbered=true,pdfdisplaydoctitle=true,
  pdftitle={The critical excitation ratio for arbitrarily fast stabilization},
  pdfkeywords={persistent excitation, single-input linear systems, stabilization},
  pdfauthor={Haibo Lu}]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Hp}{\mathbb H}
\newcommand{\Lap}{\mathcal L}
\newcommand{\cost}{\mathcal C}
\newcommand{\Fam}{\mathcal F}
\newcommand{\Prof}{\mathcal P}
\newcommand{\Act}{\mathcal A}
\newcommand{\Reg}{\mathcal R}
\newcommand{\Adm}{\mathcal H}
\newcommand{\PE}{\mathcal G}
\newcommand{\off}{o_u}
\newcommand{\real}{\operatorname{Re}}
\newcommand{\imag}{\operatorname{Im}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\spr}{\operatorname{spr}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\ab}{\operatorname{ab}}
\newcommand{\RC}{\operatorname{RC}}
\newcommand{\RD}{\operatorname{RD}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\ee}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\half}{\tfrac12}
\newcommand{\norm}[1]{\lVert#1\rVert}

\newcommand{\sect}[1]{Section~\ref{#1}}
\newcommand{\app}[1]{Appendix~\ref{#1}}
\newcommand{\Thm}[1]{Theorem~\ref{#1}}
\newcommand{\Lem}[1]{Lemma~\ref{#1}}
\newcommand{\Prop}[1]{Proposition~\ref{#1}}
\newcommand{\Cor}[1]{Corollary~\ref{#1}}
\newcommand{\Def}[1]{Definition~\ref{#1}}
\newcommand{\fig}[1]{Figure~\ref{#1}}

\title{The critical excitation ratio for arbitrarily fast stabilization}
\author{Haibo Lu\\ \small Shanghai Institute of Technology}
\date{}

\def\proofdigest{b503f0adce4aa43dea40198fbf0738eb5baabdff48ef3d2cb62f8cbc172f9166}

\begin{document}
\maketitle
\begin{abstract}
In a controllable real single-input linear system of dimension $n$,
the measurable transmission coefficient in $[0,1]$ averages at least
$\rho$ on every window of fixed length. For each prescribed rate we seek
one constant feedback row giving uniform exponential decay at that
rate for all such signals.
We prove that arbitrarily fast stabilization is possible exactly
when $\rho>\gamma_n$, with $\gamma_n$ depending only on $n$.
At equality the attainable rates are bounded above.
We obtain $\gamma_n=1-C_*/n+o(1/n)$ with effective convergence and
a scalar variational formula for $C_*$.
We also study auxiliary feedback rows with poles $-\ell_{nj}$ and
asymptotically optimal growth bounds. We characterize the possible
joint limits of normalized pole products and empirical distributions
of $n\ell_{nj}$, and realize each combination along the full sequence
of dimensions.
Computer-assisted bounds give $1.656942<C_*\le5000/1689$.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

An actuator may be available often enough to stabilize a system
even when the controller cannot predict when it will be available.
For the double integrator, Chaillet, Chitour, Lor\'ia and Sigalotti
\cite[Theorem~11]{CCLS} proved that any positive lower bound on the
fraction of time available in each window suffices for stabilization.
How large must that fraction be to allow arbitrarily fast decay?
Chitour and Sigalotti \cite[Propositions~4.4 and~4.5]{CS} showed
that arbitrarily fast decay is possible at sufficiently large
fractions in each dimension and impossible at small positive
fractions in dimension two. They asked how the threshold varies
with dimension.

\subsection{The critical ratio}

Consider a real controllable pair $(A_0,b_0)$ of dimension $n$, with
one input. For $T>0$ and $0\le\rho\le1$, let $\PE(T,\rho)$ consist of
all measurable $\alpha\colon[0,\infty)\to[0,1]$ such that
\begin{equation}\label{eq:pe}
       \int_\tau^{\tau+T}\alpha(t)\dd t\ \ge\ \rho T
       \qquad\text{for every }\tau\ge0.
\end{equation}
Write $\Phi_{\alpha,K}(t,s)$ for the transition matrix of
\begin{equation}\label{eq:plant}
       \dot x=(A_0-\alpha(t)b_0 K)x .
\end{equation}
We say that a real rate $v$ is attainable if there are a constant real
row $K$ and a finite $M$ such that
\begin{equation}\label{eq:rate}
    \norm{\Phi_{\alpha,K}(t,s)}_2\le M\ee^{-v(t-s)}
    \qquad(t\ge s\ge0,\ \alpha\in\PE(T,\rho)).
\end{equation}
For each $v$ we may choose $K$ and $M$ anew, but the same choices
must work for every signal in \eqref{eq:pe}. We write
$R_T(A_0,b_0;\rho)$ for the supremum of the attainable rates.

Our first result identifies a single sequence of thresholds and gives
its first-order asymptotics.
\begin{theorem}\label{th:main}
There are numbers $\gamma_n\in[0,1)$, with $\gamma_1=0$ and
$\gamma_n>0$ for $n\ge2$, such that for every real controllable
single-input pair of dimension $n$ and every $T>0$,
\begin{equation}\label{eq:threshold}
       R_T(A_0,b_0;\rho)=+\infty
        \quad\Longleftrightarrow\quad \rho>\gamma_n .
\end{equation}
In particular the rates are bounded above at $\rho=\gamma_n$.
There is a finite constant $C_*>1$ such that
\begin{equation}\label{eq:law}
       \lim_{n\to\infty} n(1-\gamma_n)=C_* .
\end{equation}
Given any rational $\eps>0$, an algorithm terminates with a rational
interval of length less than $\eps$ and an integer $N$ such that the
interval contains $C_*$ and all $n(1-\gamma_n)$ for $n\ge N$.
\end{theorem}

Thus the supremum of the admissible losses $1-\rho$ for arbitrarily
fast decay is $1-\gamma_n\sim C_*/n$. We can also fix $0<\rho<1$
and ask for the largest dimension $N_+(\rho)$ in which arbitrarily
fast stabilization is possible. Then
\[
                   (1-\rho)N_+(\rho)\longrightarrow C_*
                         \qquad(\rho\uparrow1).
\]
The same limit holds for the largest $N_-(\rho)$ for which all
dimensions up to $N_-(\rho)$ admit arbitrarily fast stabilization.
Indeed, for $0<\delta<C_*$ and all sufficiently large $n$, the test
$n(1-\rho)<C_*-\delta$ suffices, whereas $n(1-\rho)>C_*+\delta$
precludes arbitrarily fast decay. For any fixed finite set of dimensions,
all of them admit arbitrarily fast decay once $\rho$ is close
enough to one. Taking integer parts and then
letting $\delta$ decrease to zero gives both limits.

Chitour and Sigalotti \cite[(29), (33), (34)]{CS} use signalwise
Lyapunov exponents. They optimize the gain separately for convergence
($\RC$, using upper exponents) and divergence ($\RD$, using lower
exponents), as in \eqref{eq:extrema}. For $0<\rho\le1$ we prove in
\sect{sec:signalwise} that
\[
 \RC(A_0,T,\rho T)=+\infty
      \quad\Longleftrightarrow\quad \rho>\gamma_n
      \quad\Longleftrightarrow\quad \RD(A_0,T,\rho T)=+\infty .
\]
The equivalence of the two infinite rates was known in dimension
two \cite[Proposition~4.3]{CS}. This answers Open Problem~1
of \cite[Section~5]{CS} for the same plant in every dimension.

For fixed $n$, Proposition~4.4 of \cite{CS} gives a number
$r\in(0,1)$ such that both rates are infinite for every controllable
single-input pair of order $n$, every $T>0$ and every $\rho\in(r,1]$.
The infimum of all such $r$ is $\gamma_n$, so \eqref{eq:law}
answers Open Problem~2. For each fixed pair and $T$, the infimum
of the ratios with infinite $\RC$ in \cite[(48)]{CS} also equals
$\gamma_n$. This answers Open Problem~4. Positivity for $n>2$
extends the small-ratio obstruction of \cite[Proposition~4.5]{CS}
to those dimensions, as conjectured in Open Problem~3.

\subsection{How to compare systems of different orders}

Two short interruptions can be separated by an arbitrarily long
interval of full transmission. An approximation valid on a fixed time
interval may therefore fail to describe even the response to two
interruptions. To compare different dimensions, we need estimates
that hold for every spacing of the interruptions.

We first reduce the window constraint to two growth estimates in a
common norm. A change of time and coordinates reduces the original
plant to a small perturbation of a nilpotent chain. The strict decay
estimate in \eqref{eq:close} allows us to remove this perturbation.
In the resulting auxiliary problem the open-loop matrix is a single
Jordan block at $1/n$, and feedback changes only the last row.
We require the flow under full transmission to be nonexpanding and
minimize the exponential growth allowed per unit of lost transmission. The infimum is
\begin{equation}\label{eq:priceintro}
                     c_n=\frac{1}{n(1-\gamma_n)} .
\end{equation}
Since the difference of the two generators has rank one, a scalar
integral equation describes the response to any sequence of
interruptions. The resulting growth functional is upper
semicontinuous under uniform approximation of the scalar kernel on the
whole positive half-line.

In the reciprocal Laplace variable the open-loop factor contributes
a pole of order $n$ at $n$ to the quotient $F_n$ in \eqref{eq:finiteF}.
We work with its reciprocal, which has a zero of order $n$ there.
After translation we remove this zero with its full multiplicity
using a factor of unit modulus on a vertical line. The resulting
exponential bound persists in the limit. From this bound we derive a counting law
for small closed-loop poles. Conversely, we replace the tail of a limiting sequence of
poles by the zeros of a sum of two powers. Using the counting law, we control the
error in this replacement even at frequencies tending to zero. This construction
works for every sufficiently large integer order. The variational
formula \eqref{eq:cstar} of \Thm{th:formula} expresses $1/C_*$
using only scalar kernels with finitely many free parameters.

Write the closed-loop poles of the auxiliary matrix as $-\ell_{nj}$.
When the allowed growth tends to $1/C_*$, \Thm{th:optimal}
describes the limiting products that record a possible pole at
infinity, the finite nonzero limiting poles and the total decay
contributed by poles tending to zero. The second limit concerns the
empirical distribution of $n\ell_{nj}$ in the closed right half-plane.
In \Thm{th:bulk} we characterize and realize the two limits jointly.
For a given limiting product, the limiting empirical
distribution is unique precisely when the number of finite limiting poles with modulus at least $r$
is asymptotic to $2/(\pi r)$ as $r\downarrow0$. In that case we
obtain the standard Cauchy law on the imaginary axis.

\subsection{Quantitative comparisons and related results}

One consequence of \Thm{th:main} is that for each $\eta>0$ we have
$\gamma_m>\gamma_n$ whenever $m\ge(1+\eta)n$ and $n$ is sufficiently
large. To get an explicit comparison for all $n$, we bound $c_n$ in \eqref{eq:priceintro} from two sides.
The finite checks in the next theorem use integer and rational
arithmetic. The source and inputs for all computations are available
in the archive \texttt{proof-data.zip} (\sect{sec:data}).

\begin{theorem}[Computer-assisted]\label{th:numbers}
For all $n\ge1$ we have $c_n\ge1689/5000$. For $n\ge5$ we have
$c_n\le 0.6035213+0.11/n^2$. Consequently,
\begin{equation}\label{eq:constants}
     1.656942 < \frac{10^7}{6035213}\le C_*\le\frac{5000}{1689}<3,
     \qquad
     \gamma_m>\gamma_n\quad\text{if }m\ge\frac95 n .
\end{equation}
The following stronger comparison holds at twice the dimension.
\begin{equation}\label{eq:doubling}
        1-\gamma_{2n}<0.90(1-\gamma_n)\qquad(n\ge1).
\end{equation}
\end{theorem}

In the first four dimensions we can identify the thresholds exactly.
With $a_0>0$ defined by $a_0\ee^{a_0}=\ee^{-1}$ we find
\[
    0=\gamma_1<\gamma_2=\frac{a_0}{1+a_0}<\gamma_3<\gamma_4
                         <\frac{34}{59}<\inf_{n\ge5}\gamma_n.
\]
In \Thm{th:small} we specify $\gamma_3$ and $\gamma_4$ by isolated
solutions of finite systems involving two periodic products.
At consecutive indices the first-order terms differ by only
a quantity of order $n^{-2}$, so the asymptotic formula alone does not settle strict
monotonicity.

For $n\ge2$ and $0<\mu=\rho T<T$, Chitour, Colonius and Sigalotti
\cite[Definitions~2.1--2.2, Theorem~6.5, (39), and Corollary~6.6]{CCS}
proved for controllable single-input systems that
$\RC(A_0)=\RD(-A_0)$, suppressing the fixed $T,\mu$.
If $A_0$ is similar to $-A_0+2(\tr A_0)I/n$, they also proved
$\RC(A_0)=\RD(A_0)-2(\tr A_0)/n$. Their gain has the opposite
sign, which leaves the optimization unchanged. Their whole-line
signals restrict to \eqref{eq:pe}. Conversely, extending any signal
in \eqref{eq:pe} by one at negative times preserves the bound
since $r+\int_0^{T-r}\alpha\ge\int_0^T\alpha$ for $0\le r\le T$.

The published definitions assume $\mu<T$, while Definition~2.1
of \cite{CCS} in arXiv version~2 allows equality.
At $\mu=T$ both rates are infinite by pole assignment.
For $n=1$ and $\rho>0$, integrating \eqref{eq:plant} with
$b_0K\to+\infty$ for convergence and $b_0K\to-\infty$ for
divergence gives the same conclusion,
since $\int_0^t\alpha\ge\rho(t-T)$.
Our equivalence for infinite rates on the same plant holds without
a similarity assumption. With a common Lipschitz bound on the signals,
Mazanti, Chitour and Sigalotti \cite[Theorem~3.1]{MCS} obtained
arbitrarily fast convergence for every positive ratio in dimension two.

For unrestricted
continuous-time switching among a finite list of generators with convex
combinations allowed, Bochi and Morris \cite[Theorem~3.9]{BM} study
whether asymptotic stability for each periodic switching law implies
uniform exponential stability. They obtain this implication in
dimensions at most three. Morris \cite[Theorem~1]{Morris} gives a
counterexample with four matrices of order four. In \Prop{prop:period}(2) we fix $T$ and test \eqref{eq:period}
on all admissible piecewise constant binary signals of period $T$
with one gain per prescribed exponent. Equal-integral approximation
then extends this test to measurable periods.

\paragraph{Organization.}
The reduction in \sect{sec:threshold} and the scalar response in
\sect{sec:response} lead to the variational formula in
\sect{sec:formula}. Its proof requires two approximations.
In Sections~\ref{sec:compact} through~\ref{sec:recovery} we extract
limits from finite systems and construct finite systems of every
sufficiently large order from limiting data. We use these arguments
again to obtain effective bounds in \sect{sec:effective} and to
characterize and realize the limiting spectra in
Sections~\ref{sec:optimal} and~\ref{sec:laws}.

For explicit comparisons between dimensions, \sect{sec:compare}
connects the threshold to the finite calculations in the appendices.
\app{app:dual} gives rational certificates for strict lower bounds
on the price. Appendices~\ref{app:compression}--\ref{app:support}
prove the quantitative estimates, and
Appendices~\ref{app:small}--\ref{app:blocks} supply the calculations
in dimensions three and four.

\paragraph{Conventions and notation.}
State spaces and feedbacks are real. We take spectra over $\C$.
For a square matrix $D$, $\ab D$ and $\spr D$ denote the maximum real
part and the maximum modulus of its eigenvalues. Roots are counted with
multiplicity.

The matrix $J=J_n$ has ones on the first superdiagonal
and zeros elsewhere, $e=e_n$ is the last coordinate vector, and $I$
is the identity of the indicated size. We put $d=1/n$ and write
$\Hp=\{z\in\C:\real z>0\}$, $\ii^2=-1$, and
$\Lap h(z)=\int_0^\infty \ee^{-zt}h(t)\dd t$.
All terminating decimals used in inequalities denote rationals.

\section{From a sliding window to two generators}\label{sec:threshold}

To identify the threshold in \eqref{eq:threshold}, we show that
the infimum in \eqref{eq:priceintro} governs both uniform and
signalwise rates. The key step is to deduce growth bounds under
unrestricted switching from decay on admissible windows. We close
a long trajectory into an admissible period using estimates that
remain uniform as the prescribed rate increases. The relative sizes
of the closed-loop poles may be arbitrary.

There is a related approach for a fixed family of generators.
Chitour, Mason and Sigalotti \cite[Sections~II-B and III-A,
Theorem~7]{CMS} use concatenable subfamilies of signals. For
persistent excitation their finite segments end with full
transmission for a duration $T-\rho T$. Under their assumptions
A0--A3, including irreducibility of the associated semigroup,
they obtain trajectories comparable to maximal exponential growth
up to constant factors. Here the generators change with the gain.
We need uniform control of the factors as the prescribed rate tends
to infinity, and the completed trajectory must have period exactly $T$.

\subsection{Unrestricted switching and the price of lost transmission}\label{sec:unrestricted}

For two generators $D_0,D_1$, an unrestricted transition of duration
$t$ is the solution operator on $[0,t]$ for the generator
$(1-\alpha)D_0+\alpha D_1$ with any measurable $\alpha\in[0,1]$.
We call the pair strictly stable if these operators have norms at most
$M\ee^{-\delta t}$ for some $M<\infty$, $\delta>0$. Equivalently, in
some norm $N$ on the state space we have
\begin{equation}\label{eq:common}
            \norm{\ee^{tD_i}}_N\le\ee^{-\delta t}
                    \qquad (i=0,1,\ t\ge0)
\end{equation}
for some $\delta>0$. Indeed, taking the supremum of
$\ee^{\delta t}|\Phi(t)x|_2$ over all unrestricted transitions gives
such a norm. Conversely, the estimate for finite products extends to
all measurable controls.

Here and below the extension follows from a useful compactness fact.
On a fixed interval, the primitives of the controls are nondecreasing,
$1$-Lipschitz and zero at the left endpoint. They form a compact set in
the uniform norm, and their derivatives give precisely the allowed
controls up to null sets. Uniform convergence of primitives implies
uniform convergence of transitions from the left endpoint. To see this, we integrate the difference of the controls by parts
against the limiting matrix trajectory in the integral equation.
This trajectory is absolutely continuous, so the resulting error
tends to zero uniformly. We then apply Gronwall's inequality. In particular the transition and
the integral of the control form a compact set of pairs. Replacing a
control on each cell by a pulse with the same integral gives a binary
approximation with convergent primitives.

For the auxiliary problem we add $dI$ to the chain $J$, so that
the trace is one. The reduction of a general plant to this chain
will use the decay margin in \eqref{eq:close}.
\begin{definition}\label{def:feasible}
A price $c$ is feasible in dimension $n$ if there exist a real row $k$
and a norm $N$ such that, with
\begin{equation}\label{eq:AB}
     A=J+dI,\qquad B=A-ek ,
\end{equation}
one has
\begin{equation}\label{eq:feasible}
     \norm{\ee^{tA}}_N\le\ee^{ct},\qquad
     \norm{\ee^{tB}}_N\le1\qquad(t\ge0).
\end{equation}
Let $c_n$ be the infimum of the feasible prices. We say there is a
strict margin if the two bounds hold with an additional common factor
$\ee^{-\delta t}$ for some $\delta>0$.
\end{definition}

The infimum satisfies $d\le c_n\le1$. The lower bound follows from the
spectrum of $A$. For the upper bound we use the triangular representation
\begin{equation}\label{eq:triangular}
 A^\circ_{ij}=d\ind_{i=j}+2d\ind_{i>j},\qquad
 w=n^{-1/2}(1,\ldots,1)\T .
\end{equation} The first nonzero entry of
$(A^\circ-dI)^j w$ is in position $j+1$ for $0\le j<n$. Thus
$(A^\circ,w)$ is similar to $(A,e)$. Since
$A^\circ+(A^\circ)\T=2ww\T$, the Euclidean growth bounds for
$A^\circ$ and $A^\circ-ww\T$ are $1$ and $0$, respectively, in
exponential rate.

Every $c'>c_n$ admits a strict margin. Indeed, we choose a
feasible $c<c'$ and multiply both $A-cI$ and $B$ by a number
$\lambda>1$ sufficiently close to $1$.
A diagonal similarity restores $\lambda J$ to $J$ and preserves the
form of the feedback term. To obtain the pair for $c'$ we subtract
from the respective generators the scalar matrices with coefficients
\begin{equation}\label{eq:slack}
       c'-d-\lambda(c-d)>0,\qquad (\lambda-1)d>0 .
\end{equation}
Conversely a strict margin allows a small reduction of $c$. For
$0<\rho<1$ put $a=\rho/(1-\rho)$. Multiplying both generators by $n$
and restoring the superdiagonal shows that
\begin{equation}\label{eq:paid}
 \begin{gathered}
 \text{some real row $k$ makes } J-aI,\ J-ek+I
      \text{ strictly stable}\\
             \Longleftrightarrow\qquad
             \frac{1+a}{n}>c_n .
 \end{gathered}
\end{equation}
The interruption weight $a$ corresponds to price $c=(1+a)/n$.
The same scaling carries nonexpanding pairs to nonexpanding pairs.
Rows in different normalizations are allowed to differ.

\subsection{An exact test using a single window length}

The next result links \eqref{eq:paid} to the original control problem.
It is convenient to test an entire period, with no prefactor for the
transient part of a solution.
\begin{prop}\label{prop:period}
For fixed $(A_0,b_0),T$ and $0<\rho<1$, the following are equivalent.
\begin{enumerate}
\item $R_T(A_0,b_0;\rho)=+\infty$.
\item For arbitrarily large $v$ there is a real row $K$ for which
\begin{equation}\label{eq:period}
       \spr\Phi_{\alpha,K}(T,0)\le\ee^{-vT}
\end{equation}
for every piecewise constant binary $T$-periodic $\alpha$ with
$\int_0^T\alpha\ge\rho T$.
\item The strict stability condition in \eqref{eq:paid} holds.
\end{enumerate}
\end{prop}

\begin{proof}
\noindent\textbf{(1) $\Rightarrow$ (2).}
Every sliding window of length $T$ in a $T$-periodic signal has the
same integral. Applying \eqref{eq:rate} to all powers of the period
matrix gives \eqref{eq:period}.

\par\noindent\textbf{(2) $\Rightarrow$ (3).}
By binary approximation with the same integral and continuity of the
spectral radius, \eqref{eq:period} holds for every measurable control
on a period with the required integral.
We use the full-transmission spectral abscissa to choose a time scale.
We then bound short transitions on that scale, minimize an unrestricted
growth exponent, and close two maximizing pieces into a period.

\paragraph{Step 1. Scaling and fixed-duration connections.}
In controllable companion coordinates $b_0=e$ and $A_0=J-ep$.
For completeness, the rows of the coordinate change can be taken
as $l A_0^j$ for $0\le j<n$, where
$l A_0^j b_0=\ind_{j=n-1}$ on these indices. Such a row $l$ exists by controllability. Pairing these rows with
the controllability columns gives an antitriangular matrix with
ones on the antidiagonal, so the change of coordinates is invertible. We keep the symbol $K$ for the row in these
coordinates. For $L>0$ introduce time $\tau=Lt$ and coordinates
$y_i(\tau)=L^{1-i}x_i(\tau/L)$. The two generators become
\[
     G=J+E_L,\qquad H=G-e k,\qquad
     E_L=-e\mathcal D_{1/L}p,\qquad k=\mathcal D_{1/L}K,
     \quad (\mathcal D_z p)_i=z^{n-i+1}p_i .
\]
In particular $\norm{E_L}_2=O(1/L)$.

Take a sequence as in (2) with $v\to\infty$. The constant signal
$\alpha=1$ gives $L=-\ab(A_0-b_0 K)\ge v$. With this choice
$\ab H=-1$ and the scaled window length is $\ell=LT$.
Let $a_H=\det(-H)$. All the roots of $\det(zI-H)$ have modulus
at least one and real part at most $-1$, so $a_H\ge1$. Dividing
the characteristic polynomial by $a_H$ expresses each coefficient
as an elementary symmetric function of negative reciprocal roots.
Hence after passage to a subsequence,
\[
                        k/a_H\longrightarrow h,\qquad h_1=1 .
\]
The first component follows from the constant term and $E_L\to0$.

Index this subsequence by $j$. For the unrestricted connections
we use the levels $0$ and $1/a_{H_j}\in(0,1]$. Their generators satisfy
\[
       G_j\longrightarrow J,\qquad
       G_j-\frac{e k_j}{a_{H_j}}\longrightarrow J-eh .
\]
We choose a finite list of switching schedules on the unit interval.
The switching times and the choice of the first or second level
on each piece are independent of $j$, while the second level itself
may vary. For all sufficiently large $j$ the resulting sets of
transitions $\mathcal U_j$ will satisfy, for one
$\kappa>0$ independent of $j$,
\begin{equation}\label{eq:connections}
  \max_{U\in\mathcal U_j}\norm{XUY}_2\ge\kappa\norm X_2\norm Y_2,\qquad
  \max_{U\in\mathcal U_j}|\tr(UX)|\ge\kappa\norm X_2
\end{equation}
for all real matrices $X,Y$ of order $n$. We first construct a basis
of transitions for $J,J-eh$. In a unit interval
of the first flow we switch to the second on two short subintervals
starting at $s,t$, where $0<s<t<1$. The mixed right derivative in the two
lengths at zero belongs to the linear span of unit-time transitions
and equals
\[
       \ee^{(1-t)J}e\,\big(h\ee^{(t-s)J}e\big)\,h\ee^{sJ}.
\]
The middle polynomial is nonzero on a product of open intervals
since $h_1=1$. On the respective intervals the columns and rows
span their whole spaces, by expansion in powers of $J$. We can
therefore select a basis of matrices among the unit-time transitions.
The corresponding transitions remain a uniformly conditioned basis
along the subsequence. Trace duality gives the second bound in
\eqref{eq:connections}. For the first, apply the same duality to
rank-one matrices formed from unit singular vectors of $X$ and $Y$.

\paragraph{Step 2. Uniform bounds for short transitions.}
Let $X$ be any unrestricted transition of duration $u\le1$. Put
$D=1-\rho$, $m=\lfloor D\ell/4\rfloor$ and
$r=\ell-mu-m-1\ge\rho\ell$ for large $\ell$. We concatenate $\ee^{rH}$
and $m$ copies of $X$, choosing each of the $m$ connections by the
first bound in \eqref{eq:connections}. For the final connection we
use the trace bound. The resulting period is admissible since the full
segment alone supplies the required integral. Using
$\norm{\ee^{rH}}_2\ge\ee^{-r}$ and \eqref{eq:period}, we obtain
\[
                  \kappa^{m+1}\norm X_2^m\ee^{-r}
                    \le n\ee^{-vT}\le n .
\]
Since $r/m$ stays bounded, so does $\norm X_2$. Concatenating unit
intervals gives $C\ee^{Ct}$ as a bound for unrestricted transitions
of any duration $t$, with $C$ uniform along the subsequence.

\paragraph{Step 3. A minimizing weight.}
For the scaled pair $G,H$ write $X_\alpha(t)$ for the unrestricted
transition and
$z_\alpha(t)=\int_0^t(\alpha(u)-\rho)\dd u$. For $q\ge0$ let
\[
     \lambda(q)=\lim_{t\to\infty}\frac1t
          \log\sup_\alpha\norm{\ee^{q z_\alpha(t)}X_\alpha(t)}_2 .
\]
Submultiplicativity and local boundedness give the limit as the
infimum over positive times. It is convex and $1$-Lipschitz as a
pointwise limit of convex $1$-Lipschitz functions. Since
$\lambda(q)\ge-1+Dq$ and $\lambda(0)$ is uniformly bounded above,
a minimizer $q_*$ exists. Both $q_*$ and $\mu=\lambda(q_*)$ are
uniformly bounded.

Write $Q_\alpha(t)=\ee^{q_* z_\alpha(t)-\mu t}X_\alpha(t)$.
Every such matrix has spectral radius at most one by repetition.
The second estimate in \eqref{eq:connections} also holds for the
normalized connections with a smaller uniform constant, because
their durations are one. Closing any normalized product by one
connection and using the trace bound $n$ gives
$\sup_{\alpha,t}\norm{Q_\alpha(t)}_2\le C'$. Thus
\[
           N(x)=\sup_{\alpha,t}|Q_\alpha(t)x|_2
\]
is a norm uniformly equivalent to the Euclidean norm, and every
$Q_\alpha(t)$ is nonexpanding in $N$. At any fixed positive length the operator norm in $N$ attains
its maximum by compactness. This maximum is one. If it were smaller,
iteration would give a negative normalized growth exponent, whereas
the choice of $\mu$ gives exponent zero.

For $q_*>0$ and each length $r$, some maximizer satisfies
$z_\alpha(r)\ge0$ and some maximizer satisfies $z_\alpha(r)\le0$. Indeed, if all
maximizers had strictly positive deviation, compactness would give
the same uniform positive lower bound on the deviation of all
near-maximizers. Decreasing $q_*$ slightly would then strictly
contract every normalized transition of that length in $N$, contradicting
minimality. Increasing $q_*$ treats strictly negative deviations and
also works at $q_*=0$. In the latter case we only need a maximizing
control of nonnegative deviation.

\paragraph{Step 4. Closing at the prescribed length.}
Fix $\sigma>3\rho/D$ and now take $r=\ell-3-\sigma$.
If $q_*>0$, we take a prefix of the first maximizing control and
a suffix of the second, with a common cut in $[0,r]$. As the cut moves
from zero to $r$, the total deviation varies continuously from a
nonpositive value to a nonnegative one. We choose a cut with zero
deviation. If $q_*=0$, we split a maximizing control of nonnegative
deviation at any cut.
Both pieces have normalized operator norm one, because they come
from products of norm one with nonexpanding factors.

We join the two pieces and a full-transmission segment of length
$\sigma$ with two connections. The third connection supplies the
trace estimate. The transmission
integral is at least $\rho r+\sigma\ge\rho\ell$.
Write $X_i$ for the two unweighted pieces and $r_i,z_i$ for their
lengths and deviations. Since $q_*(z_1+z_2)=0$ and
$\norm{X_i}_N=\exp(\mu r_i-q_*z_i)$, the two estimates in \eqref{eq:connections} yield
\[
   n\ee^{-vT}\ \ge\ \kappa^3\ee^{-\sigma}\norm{X_1}_2\norm{X_2}_2
   \ \ge\ \kappa^3\ee^{-\sigma}(C')^{-2}\ee^{\mu r}.
\]
Here $|x|_2\le N(x)\le C'|x|_2$. As $\mu$ is bounded and
$\ell-r$ is fixed, for a uniform constant $\kappa'>0$ we obtain
\begin{equation}\label{eq:close}
       \kappa'\ee^{\mu\ell}\le n\ee^{-vT},\qquad
                      L\mu\le-v+O(1).
\end{equation}
In $N$, both $G-q_*\rho I$ and $H+q_*D I$ generate flows bounded by
$\ee^{\mu t}$. Subtracting $E_L$ from each costs $O(1/L)$ in the
exponent, by variation of constants. Since $v$ tends to infinity, \eqref{eq:close} implies that
the exponent remains negative after this perturbation for all
sufficiently large indices. We must have $q_*>0$ since
$J$ alone is not strictly stable. Dividing the two generators by
$q_*D$ and restoring the superdiagonal gives \eqref{eq:paid}.

\par\noindent\textbf{(3) $\Rightarrow$ (1).}
We choose a row $k$ from \eqref{eq:paid} and set
$K=\mathcal D_L k$ in companion coordinates. In the scaled time the common perturbation
$E_L$ preserves a fixed strict margin for all sufficiently large
$L$. Removing the scalar weights adds to the logarithmic bound over
each full window at most
\[
        a\int(1-\alpha)-\int\alpha\le0 .
\]
On a remaining interval of length less than $LT$ the increase is at
most $aLT$, which is absorbed in the prefactor. The rate in original
time is at least a fixed positive constant times $L$.
\end{proof}

\subsection{Endpoints, signalwise rates and the planar threshold}\label{sec:signalwise}

We set $\gamma_n=1-1/(n c_n)$. Equations~\eqref{eq:paid} and
\eqref{eq:period} with \Prop{prop:period} give
\eqref{eq:threshold} in the open interval of ratios. For $\rho=0$
the zero signal and zero feedback give $R_T=-\ab A_0$ as a
supremum. For $\rho=1$ the signal is one almost everywhere, and
pole assignment gives $R_T=+\infty$. Since $1/n\le c_n\le1$,
we have $\gamma_1=0$ and $\gamma_n<1$ for every $n$.

For $0<\rho\le1$, Chitour and Sigalotti \cite[Definition~2.1]{CS}
use the integral lower bound $\mu=\rho T$ as the second argument
of the signal class. We denote the transpose of their gain column
by $K$. For $t>0$ and $|x_0|_2=1$ put
\[
       L_t(\alpha,K,x_0)=\frac1t\log|\Phi_{\alpha,K}(t,0)x_0|_2 .
\]
In the notation of \cite[(29), (33), (34)]{CS}, with the extrema
over all such initial states and all $\alpha\in\PE(T,\rho)$, we have
\begin{equation}\label{eq:extrema}
 \begin{aligned}
 \RC(A_0,T,\rho T)&=\sup_K\left(-\sup_{\alpha,x_0}
                                  \limsup_{t\to\infty} L_t(\alpha,K,x_0)\right),\\
 \RD(A_0,T,\rho T)&=\sup_K\inf_{\alpha,x_0}
                                  \liminf_{t\to\infty} L_t(\alpha,K,x_0).
 \end{aligned}
\end{equation}
Suppose $0<\rho<1$. For a $T$-periodic signal the largest upper
exponent is $T^{-1}\log\spr\Phi_{\alpha,K}(T,0)$ by the Jordan
form. Thus $\RC(A_0,T,\rho T)=+\infty$ implies \Prop{prop:period}(2).
Conversely \eqref{eq:rate} bounds every upper exponent by $-v$.
For divergence, $\Phi_{\alpha,K}(T,0)^{-1}$ is the period matrix
for $(-A_0,b_0)$ with gain $-K$ and signal $\alpha(T-t)$ on $[0,T]$.
Indeed, the reversed trajectory is $x(T-t)$.
The smallest lower exponent of the original $T$-periodic signal
is the logarithm of the smallest multiplier modulus divided by $T$,
by the Jordan form. Since reversal permutes the admissible binary periods, infinite
divergence implies \Prop{prop:period}(2) for $(-A_0,b_0)$.

Conversely, suppose $\rho>\gamma_n$. Fix $v>0$ and choose a gain
$-K$ for $(-A_0,b_0)$ by the construction in \Prop{prop:period},
$(3)\Rightarrow(1)$. For any $t\ge s\ge0$ and $\alpha\in\PE(T,\rho)$,
use $\alpha(t-\tau)$ on $0\le\tau\le t-s$. Every full window there
corresponds to a full window in $[s,t]$. The construction uses only
these window bounds, so the same $M$ works on every reversed segment.
Its transition matrix is $\Phi_{\alpha,K}(t,s)^{-1}$, whence
\[
 \norm{\Phi_{\alpha,K}(t,s)^{-1}}_2\le M\ee^{-v(t-s)},\qquad
 |\Phi_{\alpha,K}(t,s)x|_2\ge M^{-1}\ee^{v(t-s)}|x|_2 .
\]
Thus $\RD(A_0,T,\rho T)=+\infty$. At full transmission
pole assignment works in either direction. If the zero signal is
allowed, testing it bounds both rates. Hence for $0<\rho\le1$
each supremum in \eqref{eq:extrema} is infinite exactly when
$\rho>\gamma_n$.

The last two coordinates already yield a positive lower bound
independent of the order. They give the exact value when $n=2$.
\begin{prop}\label{prop:planar}
Let $a_0>0$ solve $a_0\ee^{a_0}=\ee^{-1}$. Then
\[
              \gamma_n\ge\gamma_2=\frac{a_0}{1+a_0}
                        \qquad(n\ge2).
\]
\end{prop}
\begin{proof}
Suppose the pair in \eqref{eq:paid} is strictly stable. We scale
the common unit ball so that the maximum of the penultimate
coordinate is one, and choose a point attaining this maximum. The right derivative of that
coordinate along the full-transmission flow is $1+x_n$, whence
$x_n\le-1$. Along the other flow,
$\ee^{-at}|1+t x_n|\le1$. At $t=1+1/a$ this requires
$a^{-1}\ee^{-a-1}\le1$. By \eqref{eq:paid} we may let $a\downarrow nc_n-1$. Hence
$nc_n-1\ge a_0$.

For the reverse bound in dimension $n=2$, we choose $a>a'>a_0$,
then $\kappa>1$ close enough to one and
$P>\kappa$ large enough that $h=P\kappa/(P-\kappa)<a'/a_0$.
Take $k=(P\kappa,P+\kappa)$ in \eqref{eq:paid}. The coordinates
$(w,y)=(x+y/P,y)$ preserve $J$ and transform $J-ek$ into
$-\kappa I-(P-\kappa)(I-\Pi)$, with $\Pi(w,y)=(w,-hw)$.
The norm
\[
               N(w,y)=\sup_{t\ge0}\ee^{-a't}|w+ty|
\]
gives $\norm{\ee^{sJ}}_N\le\ee^{a's}$. Since
$\sup_{t\ge0}\ee^{-a't}|1-ht|=\max\{1,(h/a')\ee^{-1-a'/h}\}=1$,
the projection $\Pi$ is nonexpanding. The flow of
$-(P-\kappa)(I-\Pi)$ is a convex combination of $I$ and $\Pi$.
Thus the strict margins in the two modes are $a-a'$ and $\kappa-1$.
\end{proof}

\section{A scalar response to arbitrary interruptions}\label{sec:response}

The norm in \Def{def:feasible} lives on a different space for each
order $n$. To compare the prices we express them through a functional
on a single space of scalar kernels. We also bound the prices uniformly
away from one for $n\ge2$. We will use this bound to control how many
poles can tend to infinity.

\subsection{Growth per unit of interruption}

In the unrestricted problem put $u=1-\alpha$ and
$\off(t,s)=\int_s^t u(v)\dd v$. Thus $u$ is the fraction lost, and
$\off$ is its integral. All suprema over $u$ in this section allow
every measurable function with values in $[0,1]$.

\begin{definition}\label{def:response}
For a bounded continuous real function $h$ on $[0,\infty)$ let
$R_h$ solve
\begin{equation}\label{eq:volterra}
  R_h(t,s;u)=h(t-s)+\int_s^t h(t-v)u(v)R_h(v,s;u)\dd v .
\end{equation}
For $l\ge0$ define
\begin{align}
 S_h(l)&=\sup\big\{|R_h(t,s;u)|:\ t\ge s\ge0,\ \off(t,s)\le l\big\},
                 \label{eq:Sh}\\
 \cost(h)&=\inf\big\{c\ge0:\ \sup_{l\ge0}\ee^{-cl} S_h(l)<\infty\big\}.
                 \label{eq:cost}
\end{align}
\end{definition}

Put $v_0=s,\ v_{j+1}=t$. The term with $j$ integration variables in
the iteration of \eqref{eq:volterra} is
\begin{equation}\label{eq:ordered}
   \int_{s<v_1<\cdots<v_j<t}
       \prod_{i=0}^j h(v_{i+1}-v_i)
       \prod_{i=1}^j u(v_i)\dd v_1\cdots\dd v_j .
\end{equation}
If $\norm h_\infty\le M$, its absolute value is at most
$M^{j+1}\off(t,s)^j/j!$, by symmetry of the product of the $u$'s.
The series gives the unique solution, since iteration gives the same
factorial bound for the difference of two solutions on any bounded
time interval. In particular $\cost(h)\le M$.

Although elapsed time is unrestricted in \eqref{eq:Sh}, to certify a strict upper
bound it suffices to consider a finite loss budget. Indeed, by
\eqref{eq:costinf} below,
\[
 c>\cost(h)\quad\Longleftrightarrow\quad
 \exists\, l\in\N,\ l\ge1,\qquad 1+lS_h(l)<\ee^{cl}.
\]
\begin{lemma}\label{lem:cost}
One has
\begin{equation}\label{eq:costinf}
     \cost(h)=\inf_{l\in\N,\ l\ge1}
                 \frac{\log(1+l S_h(l))}{l}
             =\lim_{l\to\infty}\frac{\log(1+l S_h(l))}{l}.
\end{equation}
The functional $\cost$ is upper semicontinuous in the supremum norm
on $[0,\infty)$. Damping $h(t)$ by $\ee^{-\eps t}$, $\eps\ge0$,
does not increase $S_h(l)$ for any $l$. For $R>0$,
$\cost(Rh(R\,\cdot))=R\cost(h)$.
\end{lemma}
\begin{proof}
Given a total loss at most $l+m$, we split the interval into two
parts with losses at most $l$ and $m$, respectively.
Terms of \eqref{eq:ordered} without an integration point in the first
part sum to a response with the control set to zero on that part. For
the other terms fix the last integration point $v$ in the first part.
The factors before $v$ sum to $R_h(v,s;u)$, and those after $v$ to
a response with the remaining control in the first part set to zero.
Thus
\[
                   S_h(l+m)\le (1+lS_h(l))S_h(m).
\]
Iteration at any fixed positive integer $l$ gives the corresponding
upper bound on $\cost(h)$ in \eqref{eq:costinf}. Conversely a bound
$S_h(m)\le K\ee^{cm}$ gives
$\limsup_{m\to\infty}m^{-1}\log(1+mS_h(m))\le c$.
This proves \eqref{eq:costinf} along integers, and monotonicity of
$S_h$ extends the limit to real arguments.

For $\norm h_\infty,\norm g_\infty\le M$, replacing one kernel factor
at a time in \eqref{eq:ordered} gives
\begin{equation}\label{eq:Scontinuous}
             |S_h(l)-S_g(l)|
                \le (1+Ml)\ee^{Ml}\norm{h-g}_\infty .
\end{equation}
The infimum in \eqref{eq:costinf} gives upper semicontinuity. Damping
multiplies each term by $\ee^{-\eps(t-s)}$. Time dilation gives
$S_{R h(R\,\cdot)}(l)=R S_h(Rl)$ by a change of variables.
\end{proof}

\subsection{The determinant quotient}

In the iterated integral for a transition, fix the first and last
ordered integration points in each term with at least two such points.
The sum over the intervening points is a scalar response. Integrating
over the two outer points costs at most a quadratic factor in the
total loss.

\begin{prop}\label{prop:poly}
For $A,B$ as in \eqref{eq:AB}, suppose that $\ee^{tB}$ is bounded
for $t\ge0$. Set $h(t)=k\ee^{tB}e$. For this fixed row, the infimum
of \eqref{eq:feasible} over prices and norms is $\cost(h)$. In
particular
\begin{equation}\label{eq:finite}
  c_n=\inf_{p}\cost(h_p),\qquad
        1-\Lap h_p(z)=\frac{(z-1/n)^n}{p(z)},\quad z\in\Hp ,
\end{equation}
where the infimum runs over the monic real Hurwitz polynomials of
degree $n$.
\end{prop}
\begin{proof}
Let $\Phi_u$ be generated by $B+u e k$. Variation of constants gives
$k\Phi_u(t,s)e=R_h(t,s;u)$. Under \eqref{eq:feasible} its absolute
value is bounded by $\norm{ek}_N\ee^{c\off(t,s)}$.
For the converse we choose $\cost(h)<c_0<c$. In the expansion of $\Phi_u$,
the terms with at most one integration point have norm at most
$C(1+\off(t,s))$. In the remaining terms fix the first and last
integration points $v<w$. Summing gives the double integral of
\[
      \ee^{(t-w)B}e\,u(w) R_h(w,v;u) u(v)\,k\ee^{(v-s)B}.
\]
The norm of this integral is at most $C'\off(t,s)^2\ee^{c_0\off(t,s)}$.
Since $c_0<c$, the exponential weight in
$\sup_{u,t}\ee^{-c\off(t,0)}|\Phi_u(t,0)x|_2$ absorbs both polynomial
factors. This supremum is finite and defines a norm satisfying
\eqref{eq:feasible} for the given row. Indeed,
prepending a constant segment to any continuation changes the
loss by precisely the length of the segment for $A$ and by zero
for $B$.

All monic real polynomials $p$ of degree $n$ occur exactly once as
$\det(zI-B)$, since
$p(z)-(z-d)^n=\sum_{j=1}^n k_j(z-d)^{j-1}$.
The rank-one determinant identity gives
\begin{equation}\label{eq:ranklap}
           1-k(zI-B)^{-1}e=\frac{\det(zI-A)}{\det(zI-B)} .
\end{equation}
By \eqref{eq:slack} we can approach $c_n$ with strictly stable
$B$, proving \eqref{eq:finite}.
\end{proof}

\subsection{An analytic strict upper bound}\label{sec:compression}

The triangular representation \eqref{eq:triangular} gives a
particularly simple comparison with a system of order one less.
In this subsection write $A^\circ$ as $A$ and let
$P=I-ww\T$. The compression $H=PA|_{w^\perp}$ is skew-symmetric.

\begin{lemma}\label{lem:compression}
If $c>d$ and
\begin{equation}\label{eq:compress}
                   \norm{P\ee^{tA}P}_2\le\ee^{ct}\qquad(t\ge0),
\end{equation}
then $c_n\le c$. In particular $\sup_{n\ge2}c_n<1$.
\end{lemma}
\begin{proof}
We first derive the price bound from the compression estimate,
then verify that estimate for a common $c<1$ in dimensions $n\ge2$.

\par\noindent\textbf{Step 1. From the compression to a feedback row.}
Consider all products of $\ee^{t(A-cI)}$ and
$U(t)=\ee^{tH}P$, including $U(0)=P$. Between successive projections
we have a contraction by \eqref{eq:compress}. At the two ends
$\ee^{t(A-cI)}$ is bounded because $c>d$. Thus all products are
uniformly bounded for this fixed dimension and admit a common
nonexpanding norm, by taking a supremum over products.

In $\R w\oplus w^\perp$ write
\[
          A=\begin{pmatrix}1&-g\T\\ g&H\end{pmatrix}.
\]
A feedback along $w$ changes the first block row to $(-L,0)$.
Under $(x,y)\mapsto(x,y+gx/L)$ this closed-loop matrix becomes
$\diag(-L,H)+O(L^{-1})$, and the open-loop matrix becomes
$A+O(L^{-1})$. Also $L(U(1/L)-I)=\diag(-L,H)+O(L^{-1})$.
Its exponential is a Poisson average of powers of $U(1/L)$ and is
nonexpanding in the common norm. In this norm the two growth rates
are therefore at most $O(L^{-1})$ and $c+O(L^{-1})$, respectively.
Returning by similarity to the chain, we can absorb both errors
in \eqref{eq:slack} by first fixing $c'>c$ and $\lambda$ and then
taking $L$ large. Hence $c_n\le c$.

\noindent\textbf{Step 2. A bound uniform in the dimension.}
Take $x\perp w$, $|x|_2=1$, and
$y(t)=\ee^{tA}x$. We have $\norm A_2\le\norm A_F\le\sqrt2$ and
\[
            \frac{\dd}{\dd t}|y|_2^2=2|w\T y|^2 .
\]
Here $\norm{\cdot}_F$ is the Frobenius norm.
For $0\le t\le 1/10$ we have $|y|_2\ge1$ and
$|w\T y|\le\ee^{\sqrt2/10}-1<1/4$. Thus
$\log |y(t)|_2\le t-(15/16)\min(t,1/10)$ for every $t\ge0$.
For $t\ge128$ use the nilpotent part $D=A-dI$. Both the row sums
and the column sums of $D^j$ are at most
$(2/n)^j\binom{n}{j}\le 2^j/j!$, by counting increasing indices.
Hence
\[
       \norm{\ee^{tA}}_2\le \ee^{dt}
                  \sum_{j\ge0}\frac{(2t)^j}{(j!)^2}
           \le\ee^{dt+2\sqrt{2t}}\le\ee^{3t/4}\qquad(n\ge2).
\]
Together these bounds give \eqref{eq:compress}, for example with
$c=1-1/2000$ for all $n\ge2$.
\end{proof}

\section{The limiting variational problem}\label{sec:formula}

Both the numerator and the class of denominators in
\eqref{eq:finite} depend on the order. We give a variational formula
in which neither depends on $n$. The two directions of approximation
play different roles. A subsequence suffices for the lower bound on
the limiting price, whereas the upper bound requires a construction
in every sufficiently large dimension.

\subsection{An explicit family of scalar kernels}

Use the reciprocal variable $\zeta=1/z$. For a monic Hurwitz
polynomial $p$ with roots $-\ell_j$, formula \eqref{eq:finite}
involves the reciprocal of
\begin{equation}\label{eq:finiteF}
        F_n(\zeta)=\frac{\prod_{j=1}^n(1+\ell_j\zeta)}
                               {(1-\zeta/n)^n}.
\end{equation}
We also allow $\real\ell_j\ge0$. The numerator is nonzero at
$\zeta=n$, so $F_n$ has a pole of order $n$ there. On each
fixed disk these quotients are holomorphic for all sufficiently
large $n$. Any locally uniform finite limit on expanding disks is
therefore entire. To recover the corresponding kernels we need an inversion
formula that also applies when the reciprocal has no boundary
value at $z=0$.

\begin{lemma}\label{lem:inverse}
Let $F$ be analytic near zero with $F(0)=1$, and suppose
$S(z)=1/F(1/z)$ is bounded and analytic in $\Hp$, continuous on
$\overline\Hp\setminus\{0\}$ and real on the positive axis. Put
$m=F'(0)$ and $D(z)=1-S(z)-m/(1+z)$. Then
\begin{equation}\label{eq:invert}
 h_F(t)=m\ee^{-t}+\frac1{2\pi}\int_{\R}\ee^{\ii yt}D(\ii y)\dd y
                                     \qquad(t\ge0)
\end{equation}
is continuous, real and tends to zero at infinity, with
$1-\Lap h_F=S$. For two such functions $F,G$,
\[
 \norm{h_F-h_G}_\infty\le |m_F-m_G|
       +(2\pi)^{-1}\norm{D_F(\ii\,\cdot)-D_G(\ii\,\cdot)}_{L^1(\R)} .
\]
\end{lemma}
\begin{proof}
The remainder $D$ is bounded near zero and $O(|z|^{-2})$ at infinity.
Its inverse Fourier integral is real by conjugation, continuous and
vanishes at infinity. It is zero for $t\le0$ by closing a semicircle
in the right half-plane, with a small semicircle about zero removed.
In the Laplace integral for $\real z>0$, integration first in $t$
gives the kernel $(z-\ii y)^{-1}$. Cauchy's formula on the same
half-annuli gives $D(z)$. The last estimate follows directly from
\eqref{eq:invert}.
\end{proof}

We start with a sum of two exponentials. We may remove finitely
many of its zeros, provided we insert at least as many new zeros.
This restriction will keep the reciprocal bounded on the right
half-plane.

\begin{definition}\label{def:F}
Take real $a>1$, $b\ge0$, $a+b\ge2$, and set $q=\ee^{-2}$. Define
\begin{equation}\label{eq:G}
       G_{a,b}(\zeta)
          =\ee^{a\zeta}\frac{\cosh(1+b\zeta)}{\cosh 1}
          =\frac{\ee^{(a+b)\zeta}+q\ee^{(a-b)\zeta}}{1+q}.
\end{equation}
If $b>0$, let $\mathcal M_b$ consist of
\[
          \mu_j=\frac{b}{1-\ii\pi(j+1/2)},\qquad j=0,1,\ldots,
\]
and their conjugates. Let $\mathcal M_0$ be empty. Denote by $\Fam$
the family
\begin{equation}\label{eq:F}
       F(\zeta)=G_{a,b}(\zeta)
           \frac{\prod_{j=1}^{M}(1+\xi_j\zeta)}
                {\prod_{\mu\in E}(1+\mu\zeta)} ,
\end{equation}
where $E\subset\mathcal M_b$ is finite, $M\ge |E|$ and
$\xi_j\in\Hp$. Both $E$ and the list of $\xi_j$ are closed under
conjugation. Repetitions are allowed in the latter list. In
$\Fam_0$ we require $a,b,\real\xi_j,\imag\xi_j$ to be rational.
\end{definition}

Throughout, we take products over conjugate pairs together. We have
\begin{equation}\label{eq:cosh}
           G_{a,b}(\zeta)=\ee^{a\zeta}
                         \prod_{\mu\in\mathcal M_b}(1+\mu\zeta).
\end{equation}
Indeed, the polynomials
$((1+x/N)^N+(1-x/N)^N)/2$ have zeros
$\pm\ii N\tan(\pi(j+1/2)/N)$ for positive angles below $\pi/2$.
The squared inverse moduli are bounded by
$1/(\pi(j+1/2))^2$. Taking the limit of the paired products on
compact sets gives the product for $\cosh x$. Dividing its values
at $1+b\zeta$ and $1$ proves \eqref{eq:cosh}. In particular
\eqref{eq:F} is entire. By \eqref{eq:G}, the rational modification
in \eqref{eq:F} leaves
$\lim_{x\to\infty}x^{-1}\log F(x)=a+b\ge2$ unchanged. The
corresponding bound for limiting products is proved in
\eqref{eq:count}. For $\real\zeta\ge0$,
\begin{equation}\label{eq:Gbound}
     |1/G_{a,b}(\zeta)|\le\frac{1+q}{1-q}\ee^{-(a+b)\real\zeta}.
\end{equation}
The rational factor in $1/F$ is bounded there, since $M\ge |E|$
and $\real\xi_j>0$. Thus \Lem{lem:inverse} defines $h_F$.
For example, $a=2,b=0$ with empty lists gives
$1-\Lap h_F(z)=\ee^{-2/z}$. One may recover the kernel directly by
the series $\sum_{j\ge0}(-1)^j 2^{j+1}t^j/(j!(j+1)!)$.

For fixed deletion indices and $M$, the kernel varies continuously
in the supremum norm under perturbations of the parameters within
the stated domain, with $b>0$ or with $b=0$ fixed. Indeed
\eqref{eq:Gbound} gives a locally uniform bound on the imaginary
axis, and analyticity near $\zeta=0$ gives locally uniform
$O(|y|^{-2})$ remainders after the subtraction in
\eqref{eq:invert}. Dominated convergence proves the assertion.
Rational parameters are dense on each such branch. By
\Lem{lem:cost} the infimum of $\cost(h_F)$ over $\Fam$ therefore
equals the one over $\Fam_0$ used in \eqref{eq:cstar}.

\subsection{Two approximation statements and the limit}

The family of explicit kernels gives trial values for the limiting
price. To bound the price from below we need a class that also
contains the limits obtained from finite systems. For these limits
we require only boundedness of the kernel, since convergence on
bounded time intervals need not preserve decay at infinity.

\begin{definition}\label{def:H}
A pair $(f,h)$ belongs to $\Adm$ if $h$ is a bounded continuous
real function on $[0,\infty)$ and
\begin{align}
 f(\zeta)&=\ee^{a\zeta}\prod_j(1+\lambda_j\zeta),
     &a&\ge1,\quad \lambda_j\in\Hp,\quad
       \sum_j(\real\lambda_j+|\lambda_j|^2)<\infty ,
        \label{eq:profile}\\
 1-\Lap h(z)&=1/f(1/z) &&(z\in\Hp),\label{eq:transform}\\
 |1/f(\zeta)|&\le K(1+|\zeta|)^2\ee^{-2\real\zeta}
                         &&(\real\zeta\ge0) \label{eq:type}
\end{align}
for some finite $K$. The list is finite or countable and closed
under conjugation. Empty products are allowed.
\end{definition}

The product converges locally uniformly since each real factor differs
from one by $\lambda_j\zeta$ and a paired factor differs from one by
$2\real\lambda_j\,\zeta+|\lambda_j|^2\zeta^2$. The kernel, if it
exists, is unique by uniqueness of Laplace transforms.

We first pass from feasible rows to $\Adm$. We work with prices at
most two, which suffice since $c_n\le1$. For rational functions of
the form \eqref{eq:finiteF}, local uniform convergence means that
each fixed compact set is eventually free of poles and convergence
is uniform there.
\begin{prop}\label{prop:necessary}
Suppose that along a strictly increasing sequence of dimensions
there are feasible prices $c^{(n)}\le2$ tending to $c$.
For every $0<s<1/4$ there exists $(f,h)\in\Adm$ such that
\begin{equation}\label{eq:Rnecess}
 |R_h(t,0;u)|\le(5/s)\exp\!\left(\frac{c}{1-sc}\off(t,0)\right)
                          \qquad(t\ge0,\ 0\le u\le1).
\end{equation}
The function $f$ can be obtained as a locally uniform subsequential
limit of $F_n(s+\zeta)/F_n(s)$.
\end{prop}

To return to polynomials, we use $\Fam$ as an intermediate class.
A uniform limit of kernels of Hurwitz polynomials vanishes at
infinity. For the bounded kernels in \Def{def:H} we only need
approximation of the cost from above.
\begin{prop}\label{prop:sufficient}
For each polynomial $p_n$ use $F_n$ from \eqref{eq:finiteF} and
$h_{p_n}$ from \eqref{eq:finite}.
\begin{enumerate}
\item For each $F\in\Fam$ there are real monic Hurwitz polynomials
$p_n$ of degree $n$ for every sufficiently large $n$ such that
$F_n\to F$ locally uniformly and $h_{p_n}\to h_F$ uniformly on
$[0,\infty)$.
\item For each $(f,h)\in\Adm$ there are $F_j\in\Fam$ with
$F_j\to f$ locally uniformly and
$\limsup_j\cost(h_{F_j})\le\cost(h)$.
\end{enumerate}
\end{prop}

For the limiting price we need only the estimates on the kernels.
The local convergence of products in \Prop{prop:sufficient} will
also identify the limiting spectra in Sections~\ref{sec:optimal}
and~\ref{sec:laws}.
\begin{theorem}\label{th:formula}
Define $c_*$ independently of the finite-dimensional optimization by
\begin{equation}\label{eq:cstar}
   \boxed{\displaystyle
      c_*=\inf_{\substack{F\in\Fam_0\\l\in\N,\ l\ge1}}
                  \frac{\log(1+l S_{h_F}(l))}{l}.}
\end{equation}
Then
\[
        0<\lim_{n\to\infty}c_n=c_*
            =\inf_{(f,h)\in\Adm}\cost(h)<1,\qquad C_*=1/c_* .
\]
\end{theorem}
\begin{proof}
By \Lem{lem:cost} and parameter continuity, the infimum in
\eqref{eq:cstar} equals $\inf_{F\in\Fam}\cost(h_F)$.
Let $\underline c=\liminf_n c_n$. Along a subsequence approaching
$\underline c$, choose feasible prices with errors tending to zero.
For each $0<s<1/4$, we obtain the following inequalities from \eqref{eq:finite},
\eqref{eq:Rnecess} and \Prop{prop:sufficient}.
\begin{equation}\label{eq:chain}
   \limsup_n c_n
      \le \inf_{F\in\Fam}\cost(h_F)
      \le \inf_{(f,h)\in\Adm}\cost(h)
      \le \frac{\underline c}{1-s\underline c}.
\end{equation}
For the first inequality, fix $F\in\Fam$. By part~(1), the kernels
of a sequence of polynomials, one in each sufficiently large
dimension, converge uniformly to $h_F$. Upper semicontinuity
therefore bounds the full limit superior by $\cost(h_F)$.
For the second inequality, part~(2) gives trial functions whose
costs have limit superior at most the cost of the given pair.
For the third, we apply the response bound to the chosen subsequence
at this fixed shift. Letting $s\downarrow0$ now gives equality
throughout in the limit.
The strict upper bound follows from \Lem{lem:compression}.

If $\underline c=0$, \Prop{prop:necessary} gives a bounded response
even for $u\equiv1$. Writing $r(t)=R_h(t,0;1)$ and taking Laplace
transforms in $r=h+h*r$ gives $\Lap r(z)=f(1/z)-1$ for $z>0$.
Consequently $|f(x)-1|\le(5/s)x$ for $x>0$. But
\eqref{eq:profile} gives $f(x)\ge\ee^x$ there. This contradiction proves
positivity. By \eqref{eq:priceintro} we obtain \eqref{eq:law}.
\end{proof}

\section{A moving zero and a counting law for the poles}\label{sec:compact}

To prove \Prop{prop:necessary}, we need estimates uniform in
dimension even when the original closed-loop matrices have no
uniform bound. We apply the same resolvent transformation to both
generators. The reciprocal
$1/F_n$ in \eqref{eq:finiteF} has a zero of order $n$ at $n$.
For $0<s<1/4$ the transformation moves this zero to $n-s$ in
$S_{n,s}(\zeta)=F_n(s)/F_n(s+\zeta)$, as in \eqref{eq:quotient}.
Removing it gives a pole count uniform in dimension and explicit
tail estimates for \sect{sec:effective}.

\subsection{A bounded rank-one difference}

Fix a feasible price $c^{(n)}\le2$ and work in its norm in
\eqref{eq:feasible}. For $0<s<1/4$ set
\[
      D_s=D(I-sD)^{-1}=\frac{(I-sD)^{-1}-I}{s},
                      \qquad D=A,B.
\]
Integrating $\ee^{svD}$ against $\ee^{-v}\dd v$ gives the resolvent
$(I-sD)^{-1}$. Expanding the exponential of $D_s$ in powers of the
resolvent gives
\begin{align}
 \norm{\ee^{tA_s}}&\le\exp\!\left(\frac{c^{(n)}t}{1-sc^{(n)}}\right),
       &\norm{\ee^{tB_s}}&\le1, \label{eq:regularflow}\\
 \norm{A_s}&\le3/s, & \norm{B_s}&\le2/s . \notag
\end{align}
Put $b_s=(I-sA)^{-1}e$ and $k_s=k(I-sB)^{-1}$. Since $A-B=ek$,
the resolvent identity gives
\begin{equation}\tag{5.1a}\label{eq:resdiff}
       (I-sA)^{-1}-(I-sB)^{-1}=s b_s k_s,\qquad A_s-B_s=b_s k_s .
\end{equation}
The norm of $A_s-B_s$ equals $\norm{b_s}\norm{k_s}_*\le5/s$, where the star
denotes the dual norm. Consequently, with $M_s=5/s$ and
$h_{n,s}(t)=k_s\ee^{tB_s}b_s$,
\begin{align}
 |h_{n,s}^{(j)}(0)|&\le M_s(2/s)^j,\qquad
       \norm{h_{n,s}}_\infty\le M_s ,\label{eq:deriv}\\
 |R_{h_{n,s}}(t,0;u)|
    &\le M_s\exp\!\left(\frac{c^{(n)}}{1-sc^{(n)}}\off(t,0)\right).
          \label{eq:regularR}
\end{align}
Indeed, let $\Phi_{u,s}$ be the transition for
$B_s+u b_s k_s=(1-u)B_s+u A_s$. As in the proof of
\Prop{prop:poly}, variation of constants shows that
$k_s\Phi_{u,s}(t,0)b_s$ solves \eqref{eq:volterra} with kernel
$h_{n,s}$ and initial time zero. Thus
\begin{equation}\tag{5.3a}\label{eq:resresponse}
        k_s\Phi_{u,s}(t,0)b_s=R_{h_{n,s}}(t,0;u).
\end{equation}
The bound \eqref{eq:regularR} follows by applying
\eqref{eq:regularflow} to binary products and then using
equal-integral approximation for measurable $u$ as in
\sect{sec:unrestricted}.

The eigenvalues of $A_s$ equal $1/(n-s)$. If $-\ell_{nj}$ are the
eigenvalues of $B$, put $\lambda_{nj}=\ell_{nj}/(1+s\ell_{nj})$.
These are the negatives of the eigenvalues of $B_s$ and satisfy
\begin{equation}\label{eq:disks}
 \real\lambda_{nj}\ge s|\lambda_{nj}|^2,\quad
 \frac{n}{n-s}+\sum_j\real\lambda_{nj}=k_s b_s\le M_s,\quad
 \sum_j|\lambda_{nj}|^2\le M_s/s .
\end{equation}
Here the first inequality uses $\real\ell_{nj}\ge0$ and the equality
is the trace of the rank-one difference.

\subsection{Removing the full multiplicity before taking limits}

Write $P_{n,s}(\zeta)=\prod_j(1+\lambda_{nj}\zeta)$. By
\eqref{eq:ranklap} and the definition of $D_s$ we have, for
$\zeta\in\Hp$,
\begin{equation}\label{eq:quotient}
   S_{n,s}(\zeta)
      :=\frac{(1-\zeta/(n-s))^n}{P_{n,s}(\zeta)}
       = \frac{F_n(s)}{F_n(s+\zeta)}
       = 1-\Lap h_{n,s}(1/\zeta) .
\end{equation}
At $\zeta=n-s$ we use the removable value zero for the quotient
involving $F_n$. Taking the limit of the numerator alone would give only
$\ee^{-\zeta}$. To retain the effect of all $n$ zeros we estimate
the quotient on a slightly larger half-plane.

\begin{lemma}\label{lem:remove}
Let $K_s=10^9/s^2$ and $Q_s=400/s^2$. For $\real\zeta\ge0$,
\begin{equation}\label{eq:half}
    K_s|1+\zeta|^2 |P_{n,s}(\zeta)|
          \ \ge\ \left|1+\frac{\zeta+s/2}{n-s}\right|^n .
\end{equation}
In particular,
\begin{equation}\label{eq:countfinite}
            \#\{j:|\lambda_{nj}|\ge r\}\le Q_s/r\qquad(r>0).
\end{equation}
\end{lemma}
\begin{proof}
Put $v=s/2$. By \eqref{eq:quotient},
$S_{n,s}(\zeta)=S_{n,v}(\zeta+v)/S_{n,v}(v)$.
For $\real\zeta\ge-s/4$, the Laplace integral and \eqref{eq:deriv}
give
\[
        |S_{n,v}(\zeta+v)|\le 1+(5/v)(4/s)|\zeta+v|^2 .
\]
Also $|1/S_{n,v}(v)|\le\ee^9$. Indeed,
$-n\log(1-v/(n-v))\le nv/(n-2v)<1$, and by
\eqref{eq:disks} with parameter $v$,
\[
  \log |P_{n,v}(v)|\le
           v\sum_j\real\lambda_{nj}(v)
           +\tfrac12v^2\sum_j|\lambda_{nj}(v)|^2\le 15/2 .
\]
It follows that $S_{n,s}(\zeta)/(1+\zeta)^2$ is bounded there by
$K_s$. Here $|1+\zeta|\ge 1-s/4$ and $|\zeta+v|\le|1+\zeta|$.

Let $N=n-s$. To remove the zero of order $n$ while preserving the
boundary estimate, we divide $S_{n,s}(\zeta)/(1+\zeta)^2$ by
\[
                   \left(\frac{\zeta-N}{\zeta+N+s/2}\right)^n .
\]
The singularity at $N$ is removable. The divisor has modulus one
on the line $\real\zeta=-s/4$ and tends to one at infinity.
The maximum modulus principle therefore gives the same bound for
the quotient. Cancelling the numerator yields \eqref{eq:half}.

To deduce the counting estimate we use Harnack's inequality. For a nonnegative
harmonic $U$ in $\Hp$, $x>0$ and $\zeta\in\Hp$, one has
\begin{equation}\label{eq:harnack}
  \frac{1-\theta}{1+\theta}U(x)\le U(\zeta)
       \le\frac{1+\theta}{1-\theta}U(x),\qquad
             \theta=\left|\frac{\zeta-x}{\zeta+x}\right|.
\end{equation}
This follows by mapping $x$ to the disk center and bounding the
Poisson kernel on circles with radii tending to one. In particular
$U(x)/x$ is nonincreasing on the positive axis. By \eqref{eq:half},
\begin{equation}\label{eq:Un}
  U_{n,s}(\zeta)=\log\big(K_s |1+\zeta|^2 |P_{n,s}(\zeta)|\big)
        -n\log\left|1+\frac{\zeta+s/2}{n-s}\right|
\end{equation}
is nonnegative and harmonic in $\Hp$. By \eqref{eq:disks},
$U_{n,s}(1)\le\log(4K_s)+5/s+5/(2s^2)\le100/s^2$.
For $x\ge1$ it follows that
$\log P_{n,s}(x)\le(100/s^2+2)x$.
Each factor has modulus at least one, and each with
$|\lambda_{nj}|\ge1/x$ contributes at least $(\log 2)/2$ to this
logarithm. This gives \eqref{eq:countfinite} for $r\le1$.
For $r>1$ use the sum of squares in \eqref{eq:disks}.
\end{proof}

We can now take limits without a quadratic term in the exponential.
\begin{proof}[Proof of \Prop{prop:necessary}]
We group the parameters $\lambda_{nj}$ into real singletons and
conjugate pairs, order the groups by decreasing modulus and pad
the list with zeros. Passing to a subsequence, we may assume that
each group has a fixed type and a limiting value and that the
total real part tends to $T_s$. The two members of a conjugate
pair may have the same real limit.
For group $j$ the modulus is at most $Q_s/j$, so the sum of squares
beyond group $m$ is at most $2Q_s^2/m$. On any fixed disk we may use
\begin{equation}\label{eq:logtail}
          |\log(1+w)-w|\le 2|w|^2\qquad(|w|\le1/2)
\end{equation}
on the entire tail for $m$ sufficiently large.
Writing $\lambda_j$ for the individual nonzero limits, we get locally
uniform convergence
\[
     P_{n,s}(\zeta)\longrightarrow
     P(\zeta)=\exp\!\left((T_s-\textstyle\sum_j\real\lambda_j)\zeta\right)
                                 \prod_j(1+\lambda_j\zeta).
\]
The exponential coefficient is nonnegative by the finite partial
sum bounds. Each nonzero limit lies in $\Hp$ by \eqref{eq:disks}.
Thus $F_n(s+\zeta)/F_n(s)\to f(\zeta)=\ee^\zeta P(\zeta)$, which
satisfies \eqref{eq:profile}. Taking limits in \eqref{eq:half}
gives $K_s|1+\zeta|^2|P(\zeta)|\ge\ee^{\real\zeta+s/2}$.
The exponential in this bound and the factor $\ee^\zeta$ in
$f$ each contribute one unit to the exponent in \eqref{eq:type}.

By \eqref{eq:deriv}, after a further diagonal extraction the Taylor
coefficients of $h_{n,s}$ converge and the series converge locally
uniformly on $\C$ to an entire function $h$ bounded by $M_s$ on
the positive real axis. Dominated convergence in \eqref{eq:quotient}
gives \eqref{eq:transform}. On each fixed time interval, convergence
of \eqref{eq:ordered} passes \eqref{eq:regularR} to the limit, giving
\eqref{eq:Rnecess}.
\end{proof}

\subsection{Counting poles from growth on a ray}

To approximate a limiting product by polynomials we need a sharper
count than \eqref{eq:countfinite}. This is a Tauberian question.
Differentiating the logarithmic integral below leads to a Stieltjes
transform. For a fixed nonzero positive measure $\sigma$ with
$\int(1+t)^{-1}\dd\sigma(t)<\infty$, Karamata's theorem relates regular
variation of the transform and of the distribution function
\cite[Theorem~A.7]{LW}. We give a direct proof for varying measures
and allow the leading coefficient to vanish. We use vague convergence
on $(0,\infty)$, that is, convergence against continuous functions of
compact support.

\begin{lemma}\label{lem:measure}
Suppose positive measures $\nu_i$ on $(0,\infty)$ satisfy
$\nu_i([v,\infty))\le C/v$ for all $v>0$, and
\begin{equation}\label{eq:measure}
      \frac12\int\log(1+t^2v^2)\dd\nu_i(v)\longrightarrow \beta t
                                          \qquad(t>0).
\end{equation}
Then $\nu_i$ converge vaguely to $(2\beta/\pi)v^{-2}\dd v$, and
$\nu_i([v,\infty))\to 2\beta/(\pi v)$ for every $v>0$.
\end{lemma}
\begin{proof}
The tail bound gives subsequential vague compactness, for instance
by diagonal selection of the monotone tail functions at rational
arguments. In \eqref{eq:measure} the integrals over $(0,\eta)$
and $(L,\infty)$ are $O_t(\eta)$ and $O_t((1+\log L)/L)$ for
$0<\eta<1<L$, by summation on dyadic intervals. Using continuous cutoffs in \eqref{eq:measure} and then removing
them, we obtain for
each vague limit $\nu$
\[
          \frac12\int_{(0,\infty)}\log(1+t^2v^2)\dd\nu(v)=\beta t
                                  \qquad(t>0).
\]
Integration by
parts verifies this identity for $(2\beta/\pi)v^{-2}\dd v$.

Differentiating in $t^2$ determines all integrals of
$v^2/(1+t^2v^2)$. On compact positive parameter intervals the
derivatives are dominated by a constant times $\min(v^2,1)$.
We push the finite measure $v^2(1+v^2)^{-1}\dd\nu$ forward by
$w=v^2/(1+v^2)$. For the resulting measure we thus know the
integrals of $1/(1+(t^2-1)w)$. Expanding about $t^2=1$ determines
all its moments.
Polynomial approximation on $[0,1]$ proves uniqueness. The limit
has no atoms, and the uniform tail bound then gives convergence
on $[v,\infty)$.
\end{proof}

For a product as in \eqref{eq:profile}, write
$N_f(r)=\#\{j:|\lambda_j|\ge r\}$. The exponent $a$ is uniquely
determined by $f$ since its zeros determine the entire list and the
grouped product is fixed.
\begin{prop}\label{prop:count}
For $(f,h)\in\Adm$ there is $\beta\ge0$ such that
\begin{equation}\label{eq:count}
        D:=\lim_{x\to\infty}\frac{\log f(x)}x=a+\beta\ge2,\qquad
        \lim_{r\downarrow0}rN_f(r)=\frac{2\beta}{\pi}.
\end{equation}
More precisely $r\sum_j\delta_{|\lambda_j|/r}$ converges vaguely
to $(2\beta/\pi)v^{-2}\dd v$.
\end{prop}
\begin{proof}
By \eqref{eq:type} and $(1+|\zeta|)^2\le2|1+\zeta|^2$ on $\Hp$,
\[
       U(\zeta)=\log(2K|1+\zeta|^2|f(\zeta)|)-2\real\zeta
\]
is nonnegative harmonic. By \eqref{eq:harnack}, $U(x)/x$ has a
finite nonnegative limit as $x\to\infty$. Thus $D$ exists and
$D\ge2$. The factors have modulus at least one on the positive
axis, so $\beta=D-a\ge0$. Counting factors at $x=1/r$ as in
\Lem{lem:remove} gives $N_f(r)\le C/r$. For each factor,
\begin{equation}\label{eq:logreal}
 0\le\log|1+x\lambda|-\half\log(1+x^2|\lambda|^2)
 =\half\log\!\left(1+\frac{2x\real\lambda}{1+x^2|\lambda|^2}\right)
 \le x\real\lambda .
\end{equation}
After division by $x$ the difference tends to zero for each fixed
$\lambda$. Since the real parts are summable, the sum of the
normalized differences tends to zero by dominated convergence.
Taking $x=t/r$ now gives
\eqref{eq:measure} for $r\sum_j\delta_{|\lambda_j|/r}$.
\Lem{lem:measure} proves both assertions.
\end{proof}

In particular, if $a<2$, infinitely many poles must approach zero.
A finite change to the pole list cannot affect the coefficient
$\beta$. We use this freedom first to damp the response and then to
approximate the remaining small poles by an explicit sequence.

\section{Damping the response on the entire half-line}\label{sec:damping}

The counting law describes how the poles of $(f,h)\in\Adm$
accumulate at zero. To recover finite systems we also need control
of the kernel for large times, and $h$ may fail to decay.
Multiplication by $\ee^{-\eps t}$ would give decay without increasing
any $S_h(l)$. In the reciprocal variable, however, this amounts to
replacing $\zeta$ by $\zeta/(1+\eps\zeta)$, and the resulting
function need no longer be entire. We approximate the substitution
by moving finitely many poles and inserting small real ones. The first two terms of a logarithmic expansion
determine the inserted poles.

\begin{definition}\label{def:regular}
Let $\Reg$ consist of products $f$ as in \eqref{eq:profile} with
$a>1$ for which, for some $\beta\ge0$ and $K<\infty$,
\begin{equation}\label{eq:reg}
 rN_f(r)\longrightarrow 2\beta/\pi,\quad
 a+\beta>2,\qquad
 |1/f(\zeta)|\le K(1+|\zeta|)^{-2}\quad(\real\zeta\ge0).
\end{equation}
Here the count is taken as $r\downarrow0$. Write $h_f$ for the
kernel given by \Lem{lem:inverse}.
\end{definition}

The strict margins in \eqref{eq:reg} come from a dilation by $R>1$.
We keep track of $R$ to recover the original cost.
\begin{lemma}\label{lem:damping}
Given $(f,h)\in\Adm$ with parameters $a,\beta$ in \eqref{eq:count},
and $R>1$, there are $f_\eps\in\Reg$ for all sufficiently small
$\eps>0$ such that
\begin{align}
 f_\eps(\zeta)&\longrightarrow f(R\zeta)
       \quad\text{locally uniformly},&
 a_\eps&\longrightarrow Ra,\qquad \beta_\eps=R\beta ,
       \label{eq:dampfunc}\\
 \sup_{t\ge0}|h_{f_\eps}(t)-\ee^{-\eps t}Rh(Rt)|&\longrightarrow0,
   & \limsup_{\eps\downarrow0}\cost(h_{f_\eps})&\le R\cost(h).
       \label{eq:dampkernel}
\end{align}
\end{lemma}

\begin{proof}
In the proof we use $f,h$ for the dilated functions $f(R\zeta)$,
$Rh(Rt)$, and $a,\beta,\lambda_j$ for the corresponding dilated
parameters. Thus $a>1$, $a+\beta>2$, and by \eqref{eq:type},
\[
       |1/f(\zeta)|\le C(1+|\zeta|)^2\ee^{-2R\real\zeta}
                                  \qquad(\real\zeta\ge0).
\]
Constants denoted by $C$ in this proof may depend on the original
pair and $R$. We construct the product, bound the error in logarithms,
and then estimate the Fourier integral.

\par\noindent\textbf{Step 1. A finite modification.}
Put $r=\eps^{4/5}$. Call the $L$ indices with $|\lambda_j|\ge r$
large and the others small. Write $d$ for the sum of the real parts
over the small indices. By \Prop{prop:count},
$L=O(r^{-1})$ and $\sum_{\rm small}|\lambda_j|^2=O(r)$, the latter
by summation on dyadic intervals. Choose
\begin{align}
 k&=\lceil r^{-1}\rceil,\quad k\ell^2=2\eps(a+d)-L\eps^2,
        \quad \ell>0,\qquad a_\eps=a-L\eps-k\ell , \label{eq:insert}\\
 f_\eps(\zeta)&=\ee^{a_\eps\zeta}(1+\ell\zeta)^k
      \prod_{\rm large}(1+(\lambda_j+\eps)\zeta)
      \prod_{\rm small}(1+\lambda_j\zeta).\notag
\end{align}
Since $L\eps\to0$ and $a>1$, the right side of the equation
for $k\ell^2$ is positive for sufficiently small $\eps$.
We have $\ell\asymp\eps^{9/10}$ and $a_\eps\to a$. Only finitely
many factors change for each $\eps$, so the count coefficient stays
equal to the dilated $\beta$. Increasing a real part by $\eps$
increases $|1+\lambda_j\zeta|^2$ by
$2\eps(\real\zeta+\real\lambda_j|\zeta|^2)+\eps^2|\zeta|^2$.
Therefore
\begin{equation}\label{eq:dampbound}
 |1/f_\eps(\zeta)|\le C(1+|\zeta|)^2
     \ee^{-(2R-a+a_\eps)\real\zeta}(1+\ell^2|\zeta|^2)^{-k/2}
                  \qquad(\real\zeta\ge0).
\end{equation}
In particular $f_\eps\in\Reg$. For local convergence on the entire
plane, group conjugate factors in the two products. On each fixed
disk the sum of the changes in the large groups is $O(L\eps)$,
and the sum of the deviations from one of all original groups is
bounded. A telescoping sum gives convergence of the products there,
since also $k\ell\to0$. This proves \eqref{eq:dampfunc}.

\par\noindent\textbf{Step 2. Matching two coefficients.}
Put $Y=\eps^{-101/200}$, $w=\zeta/(1+\eps\zeta)$. For
$|\zeta|\le Y$ in the closed right half-plane we compare
$f_\eps(\zeta)$ and $f(w)$. In $f(w)$ each large factor becomes
$(1+(\lambda_j+\eps)\zeta)/(1+\eps\zeta)$. We divide both products by the common large numerators and
by the small factors evaluated at $\zeta$. We take the logarithms
of the remaining factors with value zero at the origin. The change in
the logarithms of the small factors is
\[
 \sum_{\rm small}\big[\log(1+\lambda_j w)-\log(1+\lambda_j\zeta)\big]
 =-d\eps\zeta^2+O\big((\eps^2+\eps r)|\zeta|^3\big).
\]
Indeed the linear terms contribute $-d\eps\zeta^2/(1+\eps\zeta)$.
After subtraction of the linear term the derivative on the segment
from $\zeta$ to $w$ is bounded by $C|\lambda_j|^2|\zeta|$, since
$rY\to0$. The segment has length at most $\eps|\zeta|^2$.

Thus the remaining logarithm for $f(w)$ is
\[
 (a-L\eps)\zeta+
  (-a\eps+L\eps^2/2-d\eps)\zeta^2
  +O\big((\eps^2+L\eps^3+\eps r)|\zeta|^3\big).
\]
For $f_\eps$ it is $a_\eps\zeta+k\log(1+\ell\zeta)$.
By \eqref{eq:insert} the linear and quadratic terms agree.
The remainder in the expansion of $k\log(1+\ell\zeta)$ is
$O(k\ell^3|\zeta|^3)$. Consequently
\begin{equation}\label{eq:match}
 \left|\log\frac{f_\eps(\zeta)}{f(w)}\right|
             \le C\eps^{9/5}|\zeta|^3\le C\eps^{57/200}.
\end{equation}

\par\noindent\textbf{Step 3. The two frequency ranges.}
Write $S_\eps(z)=1/f_\eps(1/z)$ and
$S^0_\eps(z)=1/f(1/(z+\eps))$.
For $|y|\ge Y^{-1}$ we obtain from \eqref{eq:match}
\[
 |S_\eps(\ii y)-S^0_\eps(\ii y)|
       \le C\eps^{9/5}|y|^{-3}|S^0_\eps(\ii y)|.
\]
The function $1-S^0_\eps(\ii y)$ is the Fourier transform of
$\ee^{-\eps t}h(t)$ extended by zero to negative times. Its $L^2$
norm is at most $C\eps^{-1/2}$ by Plancherel's identity. We write $S^0_\eps=1-(1-S^0_\eps)$, integrate the term with
the constant directly and apply Cauchy--Schwarz to the other term.
The integral of the absolute difference on this range is at most
\[
       C\eps^{9/5}(Y^2+Y^{5/2}\eps^{-1/2})=O(\eps^{3/80}).
\]

On $0<|y|<Y^{-1}$, $\real(1/(\eps+\ii y))\ge\eps Y^2/2$,
so $|S^0_\eps(\ii y)|\le C\eps^{-2}\ee^{-R\eps Y^2}$.
In \eqref{eq:dampbound}, $(1+v)^2(1+\ell^2v^2)^{-k/2}$ is
decreasing for $v\ge Y$ when $\eps$ is small, since
$k\ell^2Y^2/(1+\ell^2Y^2)\to\infty$.
At $Y$ it is at most $CY^2\ee^{-c_0\eps Y^2}$ for some $c_0>0$,
as $\ell Y\to0$. Since $\eps Y^2=\eps^{-1/100}$, both integrals
on this range tend to zero.

The coefficients of $1/z$ at infinity agree by \eqref{eq:insert}.
Restoring the original notation for $h$, put
\[
 g_\eps(t)=\ee^{-\eps t}Rh(Rt),\qquad S^0_\eps=1-\Lap g_\eps .
\]
For fixed $\eps>0$ this transform is bounded on $\Hp$. By
\Lem{lem:inverse}, uniqueness of the Laplace transform and the two
integral estimates, $\norm{h_{f_\eps}-g_\eps}_\infty\to0$.
In the time domain we have the uniform bounds
\[
 \norm{g_\eps}_\infty\le R\norm h_\infty,\qquad
 S_{g_\eps}(l)\le S_{Rh(R\,\cdot)}(l).
\]
For each fixed integer $l\ge1$, \eqref{eq:Scontinuous} therefore
gives $\limsup_{\eps\downarrow0}S_{h_{f_\eps}}(l)
\le S_{Rh(R\,\cdot)}(l)$. Taking the infimum over $l$ in
\eqref{eq:costinf} and applying \Lem{lem:cost} proves
\eqref{eq:dampkernel}.
\end{proof}

\section{Realization in every sufficiently large dimension}\label{sec:recovery}

We prove \Prop{prop:sufficient} in two stages. First we realize
the data in \eqref{eq:F} by modifying finitely many roots of a sum
of two powers. We then approximate a product in $\Reg$ by choosing
which roots to modify. In both stages we must control the reciprocal
on the imaginary axis, especially near the origin in the Laplace
variable $z$.

\subsection{From the explicit family to polynomials}

We give the realizing polynomials for the whole range $a+b\ge2$.
The freedom in $b$ will be useful when prescribing a limiting
distribution in \sect{sec:laws}.

\begin{proof}[Proof of \Prop{prop:sufficient}\,(1)]
For the data of \Def{def:F}, write $d=1/n$, $L=n-M+|E|$,
$u=a+b-1$, $v=a-b-1$. Thus $u\ge1$ and $|v|\le u$. For $L>0$ let
\begin{equation}\label{eq:two}
              P_L(z)=\frac{(z+ud)^L+q(z+vd)^L}{1+q}.
\end{equation}
On $\real z\ge0$, $|z+vd|\le|z+ud|$, so $P_L$ is Hurwitz.
For $b=0$ this is a single power. For $b>0$ its roots are simple
and the negatives of its roots have the form
\begin{equation}\label{eq:omegaroot}
       \mu_{n,j}=d\,\frac{u-v\omega_j}{1-\omega_j},\qquad
       \omega_j=\exp\!\left(\frac{-2+(2j+1)\pi\ii}{L}\right)
                  \quad(0\le j<L).
\end{equation}
For each fixed $j\ge0$, $\mu_{n,j}\to\mu_j$ in \Def{def:F}.
For each conjugate pair in $E$ we delete the corresponding pair
of roots of $P_L$. Since $E$ is finite, all roots to be deleted are
distinct for sufficiently large $n$. Denoting the corresponding numbers in \eqref{eq:omegaroot} by
$\mu_n$, we obtain the real monic Hurwitz polynomial
\begin{equation}\label{eq:finitechange}
             p_n(z)=P_L(z)\,
                    \frac{\prod_{j=1}^M(z+\xi_j)}
                         {\prod_{\mu\in E}(z+\mu_n)}
\end{equation}
of degree $n$. We have locally uniformly in $\zeta$
\[
     \zeta^L P_L(1/\zeta)
       \longrightarrow \frac{\ee^{u\zeta}+q\ee^{v\zeta}}{1+q}
       =\ee^{-\zeta}G_{a,b}(\zeta).
\]
Hence $F_n\to F$ locally uniformly by \eqref{eq:finiteF}. To extend the convergence across the deleted zeros, we surround
them by small disks with disjoint closures and apply the maximum
modulus principle to the difference on each disk.

Since $|z-d|\le|z+ud|$ for $\real z\ge0$, we have
$|(z-d)^L/P_L(z)|\le (1+q)/(1-q)$. The remaining factor in
$(z-d)^n/p_n(z)$ is
\[
             (z-d)^{M-|E|}
              \frac{\prod_{\mu\in E}(z+\mu_n)}
                   {\prod_{j=1}^M(z+\xi_j)}.
\]
This factor is uniformly bounded on the closed right half-plane.
The numerator has bounded coefficients, and the fixed denominator
has the same degree and no zeros there.
On a fixed disk about $\zeta=0$, convergence of $1/F_n$ implies
convergence of the linear coefficient and a uniform quadratic
remainder on a smaller disk. The boundary remainders in
\eqref{eq:invert} are thus dominated by $C/(1+y^2)$, and converge
pointwise for $y\ne0$. By \Lem{lem:inverse},
$\norm{h_{p_n}-h_F}_\infty\to0$.
\end{proof}

\subsection{Replacing poles close to zero}

Let $f\in\Reg$ have parameters $a,\beta$. For a list $\lambda$ write
$P^\lambda_{\ge r}(\zeta)=\prod_{|\lambda|\ge r}(1+\lambda\zeta)$,
and use analogous notation for strict cutoffs and for the list
$\mathcal M_b$. At a radius $r$ we retain all large factors of $f$
and use the small factors from \eqref{eq:cosh}. The next lemma
specifies the admissible density of this replacement.

\begin{lemma}\label{lem:replace}
Suppose $f\in\Reg$, $b\ge0$, $a+b\ge2$, and either $b=0$ or
$b<\beta$. There exist radii $r\downarrow0$ and integers $k_r\ge0$
with $rk_r\to0$ such that
\begin{equation}\label{eq:replace}
          F_r=G_{a,b}\frac{P^\lambda_{\ge r}}{P^\mu_{\ge r}}
                            (1+r\zeta)^{k_r}\in\Fam,\qquad
          F_r\to f\ \text{locally uniformly},\qquad
          \norm{h_{F_r}-h_f}_\infty\to0.
\end{equation}
\end{lemma}

Two integrals determine the comparison on either side of $|y|=r$
for $z=\ii y$. For $0\le u,t\le1$ write
\begin{equation}\label{eq:IJ}
  I(u)=\int_1^\infty\log(x^2-u^2)\frac{\dd x}{x^2},
  \qquad J_0(t)=-\int_0^1\log(1-t^2x^2)\frac{\dd x}{x^2}.
\end{equation}
They are continuous, $I$ is decreasing, and $J_0(t)/t^2$ extends
to a positive continuous function with value one at zero. Substitution
of $1/x$ in $I$ and integration by parts in $J_0$ give
\begin{align*}
 I(u)&=(1+1/u)\log(1+u)+(1-1/u)\log(1-u),\\
 J_0(t)&=(1+t)\log(1+t)+(1-t)\log(1-t),
\end{align*}
with endpoint values by continuity. In particular
$I(1)=J_0(1)=2\log 2$. \fig{fig:bands} shows $I(X)$ and $J_0(1/X)$
meeting at $X=1$. For $b>0$ the comparison of the two lists of
poles requires the weighted difference in \eqref{eq:densitygap}
for $X\ge1$ and the estimates \eqref{eq:inner1}--\eqref{eq:inner3}
for $X\le1$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=3.45cm,y=1.65cm,font=\small]
\draw[->] (0,0) -- (3.32,0) node[right] {$X=|y|/r$};
\draw[->] (0,0) -- (0,2.32);
\foreach \v in {1,2,3} \draw (\v,.038)--(\v,-.038) node[below] {$\v$};
\draw (0,0) node[below left] {$0$};
\draw (.02,2) -- (-.02,2) node[left] {$2$};
\draw[gray,dotted] (0,1.3862944) node[left,black] {$2\log 2$}
      -- (1,1.3862944) -- (1,0);
\draw[lagoon,line width=1pt] plot coordinates {
(0.0000000,2.0000000)
(0.0199000,1.9998680)
(0.0396000,1.9994770)
(0.0591000,1.9988345)
(0.0784000,1.9979474)
(0.0975000,1.9968222)
(0.1164000,1.9954652)
(0.1351000,1.9938824)
(0.1536000,1.9920794)
(0.1719000,1.9900616)
(0.1900000,1.9878341)
(0.2079000,1.9854018)
(0.2256000,1.9827694)
(0.2431000,1.9799414)
(0.2604000,1.9769220)
(0.2775000,1.9737155)
(0.2944000,1.9703257)
(0.3111000,1.9667565)
(0.3276000,1.9630115)
(0.3439000,1.9590942)
(0.3600000,1.9550082)
(0.3759000,1.9507566)
(0.3916000,1.9463427)
(0.4071000,1.9417696)
(0.4224000,1.9370403)
(0.4375000,1.9321577)
(0.4524000,1.9271247)
(0.4671000,1.9219440)
(0.4816000,1.9166184)
(0.4959000,1.9111506)
(0.5100000,1.9055432)
(0.5239000,1.8997987)
(0.5376000,1.8939196)
(0.5511000,1.8879085)
(0.5644000,1.8817678)
(0.5775000,1.8755000)
(0.5904000,1.8691074)
(0.6031000,1.8625926)
(0.6156000,1.8559578)
(0.6279000,1.8492054)
(0.6400000,1.8423379)
(0.6519000,1.8353577)
(0.6636000,1.8282672)
(0.6751000,1.8210687)
(0.6864000,1.8137648)
(0.6975000,1.8063580)
(0.7084000,1.7988506)
(0.7191000,1.7912454)
(0.7296000,1.7835448)
(0.7399000,1.7757515)
(0.7500000,1.7678683)
(0.7599000,1.7598979)
(0.7696000,1.7518431)
(0.7791000,1.7437069)
(0.7884000,1.7354923)
(0.7975000,1.7272024)
(0.8064000,1.7188404)
(0.8151000,1.7104096)
(0.8236000,1.7019136)
(0.8319000,1.6933558)
(0.8400000,1.6847401)
(0.8479000,1.6760704)
(0.8556000,1.6673506)
(0.8631000,1.6585852)
(0.8704000,1.6497786)
(0.8775000,1.6409354)
(0.8844000,1.6320607)
(0.8911000,1.6231596)
(0.8976000,1.6142375)
(0.9039000,1.6053003)
(0.9100000,1.5963542)
(0.9159000,1.5874055)
(0.9216000,1.5784611)
(0.9271000,1.5695284)
(0.9324000,1.5606151)
(0.9375000,1.5517294)
(0.9424000,1.5428803)
(0.9471000,1.5340771)
(0.9516000,1.5253300)
(0.9559000,1.5166498)
(0.9600000,1.5080481)
(0.9639000,1.4995376)
(0.9676000,1.4911319)
(0.9711000,1.4828456)
(0.9744000,1.4746947)
(0.9775000,1.4666967)
(0.9804000,1.4588705)
(0.9831000,1.4512372)
(0.9856000,1.4438196)
(0.9879000,1.4366434)
(0.9900000,1.4297370)
(0.9919000,1.4231324)
(0.9936000,1.4168657)
(0.9951000,1.4109785)
(0.9964000,1.4055187)
(0.9975000,1.4005431)
(0.9984000,1.3961202)
(0.9991000,1.3923356)
(0.9996000,1.3893025)
(0.9999000,1.3871848)
(1.0000000,1.3862944)
};
\draw[rust,densely dashed,line width=1pt] plot coordinates {
(1.0000000,1.3862944)
(1.0002000,1.3842527)
(1.0008000,1.3792403)
(1.0018000,1.3718942)
(1.0032000,1.3625618)
(1.0050000,1.3514923)
(1.0072000,1.3388838)
(1.0098000,1.3249027)
(1.0128000,1.3096939)
(1.0162000,1.2933864)
(1.0200000,1.2760972)
(1.0242000,1.2579334)
(1.0288000,1.2389942)
(1.0338000,1.2193717)
(1.0392000,1.1991518)
(1.0450000,1.1784153)
(1.0512000,1.1572377)
(1.0578000,1.1356901)
(1.0648000,1.1138390)
(1.0722000,1.0917472)
(1.0800000,1.0694732)
(1.0882000,1.0470722)
(1.0968000,1.0245956)
(1.1058000,1.0020914)
(1.1152000,0.9796044)
(1.1250000,0.9571761)
(1.1352000,0.9348449)
(1.1458000,0.9126466)
(1.1568000,0.8906136)
(1.1682000,0.8687761)
(1.1800000,0.8471614)
(1.1922000,0.8257942)
(1.2048000,0.8046971)
(1.2178000,0.7838902)
(1.2312000,0.7633914)
(1.2450000,0.7432166)
(1.2592000,0.7233798)
(1.2738000,0.7038930)
(1.2888000,0.6847666)
(1.3042000,0.6660093)
(1.3200000,0.6476281)
(1.3362000,0.6296289)
(1.3528000,0.6120160)
(1.3698000,0.5947924)
(1.3872000,0.5779602)
(1.4050000,0.5615203)
(1.4232000,0.5454726)
(1.4418000,0.5298161)
(1.4608000,0.5145489)
(1.4802000,0.4996686)
(1.5000000,0.4851719)
(1.5202000,0.4710550)
(1.5408000,0.4573135)
(1.5618000,0.4439425)
(1.5832000,0.4309367)
(1.6050000,0.4182904)
(1.6272000,0.4059977)
(1.6498000,0.3940522)
(1.6728000,0.3824474)
(1.6962000,0.3711765)
(1.7200000,0.3602327)
(1.7442000,0.3496089)
(1.7688000,0.3392980)
(1.7938000,0.3292928)
(1.8192000,0.3195861)
(1.8450000,0.3101705)
(1.8712000,0.3010389)
(1.8978000,0.2921838)
(1.9248000,0.2835982)
(1.9522000,0.2752749)
(1.9800000,0.2672067)
(2.0082000,0.2593867)
(2.0368000,0.2518078)
(2.0658000,0.2444634)
(2.0952000,0.2373466)
(2.1250000,0.2304508)
(2.1552000,0.2237695)
(2.1858000,0.2172965)
(2.2168000,0.2110253)
(2.2482000,0.2049500)
(2.2800000,0.1990646)
(2.3122000,0.1933632)
(2.3448000,0.1878402)
(2.3778000,0.1824899)
(2.4112000,0.1773071)
(2.4450000,0.1722864)
(2.4792000,0.1674226)
(2.5138000,0.1627109)
(2.5488000,0.1581464)
(2.5842000,0.1537243)
(2.6200000,0.1494400)
(2.6562000,0.1452892)
(2.6928000,0.1412675)
(2.7298000,0.1373708)
(2.7672000,0.1335949)
(2.8050000,0.1299360)
(2.8432000,0.1263901)
(2.8818000,0.1229538)
(2.9208000,0.1196232)
(2.9602000,0.1163951)
(3.0000000,0.1132660)
};

\fill[lagoon] (1,1.3862944) circle (1.5pt);
\node[lagoon] at (.61,2.2) {$I(X)$};
\node[rust] at (1.75,.95) {$J_0(1/X)$};
\end{tikzpicture}
\caption{The two integrals in \eqref{eq:IJ} at the frequency cutoff.}
\label{fig:bands}
\end{figure}

\begin{proof}[Proof of \Lem{lem:replace}]
We insert real factors to control the error from the real parts
of the small poles. We then compare the omitted factors for
$|y|\ge r$ and the retained factors for $|y|\le r$.

\par\noindent\textbf{Step 1. Real factors.}
If $b>0$, take $r$ to be successive midpoints between distinct
neighboring moduli in $\mathcal M_b$. Otherwise take any sequence
$r\downarrow0$. Let $D_\lambda,D_\mu$ be the numbers of factors
with modulus at least $r$ in the respective lists. Thus
$rD_\lambda\to2\beta/\pi$ and $rD_\mu\to2b/\pi$. In particular
$D_\lambda\ge D_\mu$ eventually, including when $b=0$.

Take $0<\theta<1$ to be specified below, and let
$C_\theta=3/(1-\theta)^2$. For $|y|\ge r$,
\begin{equation}\label{eq:outerineq}
 \log|P^\lambda_{<r}(1/(\ii y))|
 \le \half\sum_{|\lambda|<r}\log(1-\theta|\lambda/y|^2)
        +\frac{C_\theta}{y^2}\sum_{|\lambda|<r}(\real\lambda)^2 .
\end{equation}
Indeed, for a conjugate pair we have
\begin{equation}\label{eq:paired}
 \left|\left(1+\frac{\lambda}{\ii y}\right)
        \left(1+\frac{\bar\lambda}{\ii y}\right)\right|^2
       =(1-|\lambda/y|^2)^2+4(\real\lambda/y)^2 .
\end{equation}
For $|\lambda|<r$ we increase the first term to
$(1-\theta|\lambda/y|^2)^2$ and use $\log(1+x)\le x$.
For a real factor apply this estimate to two copies and divide by
two. Set
\begin{equation}\label{eq:kr}
       k_r=\left\lceil4C_\theta r^{-2}
                       \sum_{|\lambda|<r}(\real\lambda)^2\right\rceil .
\end{equation}
Then $rk_r\to0$ by summability of the real parts, and
$k_r\log|1+r/(\ii y)|\ge k_r r^2/(4y^2)$. Thus the inserted factors
compensate for the last term of \eqref{eq:outerineq}. We have
$F_r\in\Fam$ for small $r$, and local convergence to $f$ follows
from \eqref{eq:cosh}, since both small products tend locally to one.

On the imaginary axis the product representations
\eqref{eq:profile} and \eqref{eq:cosh} give an exact cancellation.
For $\zeta=1/(\ii y)$ with $y\ne0$, the definition of $F_r$ gives
\[
     \frac{f(\zeta)}{F_r(\zeta)}
      =\frac{P^\lambda_{<r}(\zeta)}{P^\mu_{<r}(\zeta)}
         (1+r\zeta)^{-k_r}.
\]
We next bound the reciprocal separately on the two ranges to prove
\begin{equation}\label{eq:need}
               \sup_{r\ {\rm small},\ y\ne0}|1/F_r(1/(\ii y))|<\infty .
\end{equation}

\par\noindent\textbf{Step 2. The range $|y|\ge r$.}
For $b=0$ the omitted model product is one, so
\eqref{eq:outerineq} and \eqref{eq:kr} give $|f/F_r|\le1$ at
$1/(\ii y)$. By \eqref{eq:reg} this suffices on $|y|\ge r$.

For the rest of Step~2 suppose $b>0$. Then $\beta>b$. By the
continuity of $J_0(t)/t^2$ at zero and on $[0,1]$, we can fix
$\theta$ close enough to one and $\eta>0$ so that
\begin{equation}\label{eq:densitygap}
     \beta J_0(\sqrt\theta\,t)-bJ_0(t)\ge\eta t^2
                          \qquad(0\le t\le1).
\end{equation}
Put $t=r/|y|$. The counting laws give, uniformly in $0<t\le1$,
\begin{align}
 \frac r2\sum_{|\lambda|<r}\log(1-\theta t^2|\lambda/r|^2)
       &=-\frac\beta\pi J_0(\sqrt\theta\, t)+o(1)t^2,
                                     \label{eq:outerlam}\\
 r\log|P^\mu_{<r}(1/(\ii y))|
       &\ge\frac r2\sum_{|\mu|<r}\log(1-t^2|\mu/r|^2)
         =-\frac b\pi J_0(t)+o(1)t^2. \label{eq:outermu}
\end{align}
The inequality in \eqref{eq:outermu} follows from \eqref{eq:paired}. We
detail the uniformity because the logarithm in \eqref{eq:outermu}
is singular at the endpoint.

Taking differences of tail counts gives convergence of the
scaled counting measures $r\sum\delta_{|\lambda|/r}$ and
$r\sum\delta_{|\mu|/r}$ on compact subintervals of $(0,\infty)$. Their tails above $x$ are at most
$C/x$. After division by $t^2$ the integrands at zero are $O(x^2)$
uniformly, giving an $O(\delta)$ contribution on $0<x<\delta$.
On compact subintervals of $(0,1)$ the functions form a compact
family in the uniform norm, so convergence of their integrals is
uniform by a finite net. This extends through $x=1$ in
\eqref{eq:outerlam} since $\theta<1$ and the limit has no atom there.

For \eqref{eq:outermu} the power series gives
$t^{-2}|\log(1-t^2x^2)|\le|\log(1-x^2)|$.
Near $x=1$ consecutive distinct moduli $|\mu|/r$ are separated by
distances between two positive multiples of $r$. Indeed the indices
there are comparable to $1/r$ and the derivative of
$b(1+\pi^2(j+1/2)^2)^{-1/2}$ in $j$ has modulus comparable to
$r^2$. By the midpoint choice the closest point also has distance
at least $c r$ from one. Thus the discrete contribution from
$1-\delta<x<1$ is at most
\[
             C r\sum_{1\le j\le 1+C\delta/r}
                              (1+|\log(c rj)|).
\]
Its upper limit is $O(\delta(1+|\log\delta|))$ by integral comparison.
The continuous integral has the same tail estimate. This proves
\eqref{eq:outermu}.

In the logarithm of the quotient from Step~1,
\eqref{eq:outerineq} and \eqref{eq:kr} allow us to drop the real-part
error together with the compensating term
$-k_r\log|1+r\zeta|$. Applying \eqref{eq:outerlam} to the remaining
sum and \eqref{eq:outermu} to the denominator, we obtain
\[
  r\log\left|\frac{f(\zeta)}{F_r(\zeta)}\right|
   \le -\frac{\beta J_0(\sqrt\theta\,t)-bJ_0(t)}{\pi}
                         +o(1)t^2,\quad \zeta=1/(\ii y).
\]
By \eqref{eq:densitygap}, for all sufficiently small $r$ the right
side is at most $-\eta t^2/(2\pi)$ uniformly in $0<t\le1$. Hence
\begin{equation}\label{eq:outerratio}
       |f(1/(\ii y))/F_r(1/(\ii y))|
             \le\exp\!\left(-\frac{\eta t^2}{2\pi r}\right)
                                      \qquad(|y|\ge r).
\end{equation}
By \eqref{eq:reg} this proves \eqref{eq:need} on the outer range.

\par\noindent\textbf{Step 3. The range $0<|y|\le r$.}
Take $y>0$ by symmetry. If $b=0$, the modulus of each retained
pair is nondecreasing as $y$ decreases from $r$, by \eqref{eq:paired}. The same holds for the real and inserted factors,
and $|G_{a,0}(1/(\ii y))|=1$. Thus the bound at $y=r$ suffices.

Suppose $b>0$. Put $u=y/r$ and
\[
   L_r(u)=r\sum_{|\lambda|\ge r}\log|\ii u+\lambda/r|,
   \qquad M_r(u)=r\sum_{|\mu|\ge r}\log|\ii u+\mu/r|.
\]
In $r\log |F_r(1/(\ii y))/G_{a,b}(1/(\ii y))|$ the terms besides
$L_r-M_r$ are $-r(D_\lambda-D_\mu)\log u$ and
$rk_r\log|1+1/(\ii u)|$, both nonnegative. We show that $L_r-M_r$
is bounded below by a positive constant on $[0,1]$. For fixed
$0<\delta<1$ we claim the uniform estimates
\begin{align}
 L_r(u)&\ge(\beta/\pi) I(u)-o(1) &&(0\le u\le1-\delta),\label{eq:inner1}\\
 M_r(u)&\le(b/\pi)I(u)+o(1) &&(0\le u\le1),\label{eq:inner2}\\
 M_r(1)&\longrightarrow(b/\pi)I(1). &&\label{eq:inner3}
\end{align}
For $x=|\lambda|/r\ge1$, the modulus for a pair in $L_r$ is
$\sqrt{(x^2-u^2)^2+4u^2(\real\lambda/r)^2}\ge x^2-u^2$.
This proves \eqref{eq:inner1} by the counting law, with real factors
again counted twice and halved. The logarithmic growth at infinity
is harmless by the $C/x$ tail bound. For the $\mu$ list we have
$\real\mu/r=O_H(r)$ on $1+\delta'\le x\le H$.
On $1\le x<1+\delta'$ the logarithms have a common upper bound
and the scaled mass is $O(\delta')+o(1)$. The omitted integral has
absolute value at most $O(\delta'(1+|\log\delta'|))$. Taking
$\delta'\downarrow0$ and $H\uparrow\infty$ proves \eqref{eq:inner2}.
At $u=1$ we also have the lower bound $x^2-1$ for the modulus
of a pair. Applying the spacing estimate of Step~2 now to the points
above one gives \eqref{eq:inner3}.

At $u=1$, $|G_{a,b}(1/(\ii r))|\le1$, and the inserted factors
contribute $o(1)$ to $r\log|F_r|$. Hence \eqref{eq:reg} and
\eqref{eq:outerratio} imply $L_r(1)-M_r(1)\ge\eta/(3\pi)$ eventually.
For $1-\delta\le u\le1$, the modulus of each pair in $L_r$ is at
least $u$ times its value at one, and the same holds for a real
factor. Thus
\[
      L_r(u)\ge L_r(1)+rD_\lambda\log(1-\delta).
\]
Since $rD_\lambda$ is bounded, \eqref{eq:inner2}--\eqref{eq:inner3}
and continuity of $I$ at one give the desired positive gap for
small fixed $\delta$. On $[0,1-\delta]$ use \eqref{eq:inner1} and
\eqref{eq:inner2}, since $\beta>b$ and $I(u)\ge2\log2$.
Finally \eqref{eq:Gbound} gives \eqref{eq:need} on the inner range.

We now have \eqref{eq:need} on both ranges. Local convergence near
$\zeta=0$ gives uniform quadratic remainders for the reciprocals,
as in the proof of \Prop{prop:sufficient}\,(1). In \eqref{eq:invert}
these bounds give an integrable majorant at infinity, while
\eqref{eq:need} gives one near $y=0$. By \Lem{lem:inverse} and
dominated convergence the kernels converge uniformly on the entire
half-line, completing \eqref{eq:replace}.
\end{proof}

We can now choose the pole density separately for each damped
product and then let the damping and the dilation tend to their
limiting values.
\begin{proof}[Proof of \Prop{prop:sufficient}\,(2)]
We take $R\downarrow1$ in \Lem{lem:damping}. For each $R$ we
choose $\eps$ so that the products approximate $f(R\zeta)$ on
successively larger disks with errors tending to zero and have
costs at most $R\cost(h)+o(1)$. For a product with parameters
$a_\eps,\beta_\eps$ we set $b=\max(0,2-a_\eps)$. If $b>0$, then
$b<\beta_\eps$ by \eqref{eq:reg}. We may therefore apply
\Lem{lem:replace}. We choose $r$ small enough to approximate the
product on the same disk and, by \Lem{lem:cost}, to increase the
cost by at most $o(1)$.
\end{proof}

For each fixed choice of the resulting finite data,
\eqref{eq:finitechange} gives one real feedback row in every
sufficiently large dimension by pole placement. This completes the approximation arguments
for \Thm{th:formula}.

\section{An effective modulus of convergence}\label{sec:effective}

The two sides of \eqref{eq:chain} require different searches.
A single member of $\Fam_0$ and one value of $l$ can certify a strict
upper bound. To exclude all feedbacks below a proposed price, we
use closed tests on a compact space. For each bound we compute a
starting dimension beyond which it holds uniformly. This proves the
termination assertion of \Thm{th:main} without a complexity bound.

\subsection{Extending an upper bound to the tail}

We show that for any rational $U>c_*$ we can find $N$ with
$c_n<U$ for all $n\ge N$. We enumerate the data in
\eqref{eq:cstar} and refine the accuracy for all candidates in
parallel. We need to compute the cost bound for each candidate and
to transfer a strict margin to all sufficiently large finite orders.

\paragraph{Computing the kernel.}
In \eqref{eq:invert} for $F\in\Fam_0$, an explicit bound near
$y=0$ follows from \eqref{eq:Gbound} and the rational factor of
$1/F$. For example in the $z$ variable its denominator on the
imaginary axis is bounded below in modulus by $\prod_j\real\xi_j$.
At infinity a bound $C/|y|^2$ on the remainder follows by expanding
at $\zeta=0$. One may find a rational disk on which the denominators
are bounded away from zero by the convergent exponential series,
bound the analytic functions there, and use Cauchy estimates on
the half-radius disk. Hence both ends of the integral can be
discarded with arbitrarily small known error. On the remaining
compact intervals, interval subdivision gives rational complex step
functions approximating $D(\ii y)$ in $L^1$. Conjugate symmetry
can be imposed by reflection. All constants here and below from
exponentials and logarithms on compact sets can be enclosed by
their power series after range reduction.

Inverting a step on $[p,q]$ uses
$(\ee^{\ii qt}-\ee^{\ii pt})/(\ii t)$, with value $q-p$ at zero.
For a requested accuracy $\varepsilon>0$ take a step function
$D_0=\sum_j d_j\ind_{[p_j,q_j]}$ giving uniform inversion error
less than $\varepsilon/4$. Let $g$ be \eqref{eq:invert} with
$D(\ii y)$ replaced by $D_0(y)$. Then
\[
 \norm{g'}_\infty\le |m|+\frac1{2\pi}\int_\R |yD_0(y)|\dd y,\qquad
 |g(t)|\le |m|\ee^{-t}+\frac{1}{\pi t}\sum_j|d_j| \quad(t>0).
\]
The first bound follows by differentiation and the second from
$|\ee^{\ii q_jt}-\ee^{\ii p_jt}|\le2$. Using the first bound for
an oscillation of at most $\varepsilon/2$, or the second for a tail
below $\varepsilon/2$, gives the required modulus or cutoff for $h_F$.

\paragraph{Computing $S_h(l)$.}
Write $h=h_F$, and take a rational $M\ge\|h\|_\infty$. Truncate
\eqref{eq:ordered} at $j=m$ by the factorial bound. If the duration
exceeds $(m+1)H$, every retained term has at least one gap of length
greater than $H$. The absolute value of the truncated sum is then
at most $\ee^{Ml}\sup_{v>H}|h(v)|$. This gives an effective
rational upper cutoff $T_0$ on the duration, up to any specified
absolute error in the supremum.

For each duration $t\in[0,T_0]$, we divide $[0,t]$ into $p$
equal cells. In the kernel factors alone we replace each integration
point by the left endpoint of its cell. Each gap changes by at most
$2T_0/p$, so the error is bounded by the continuity modulus times
$(1+Ml)\ee^{Ml}$ as in \eqref{eq:Scontinuous}. Let $d_i$ be the
integral of $u$ over cell $i$. For $j_i$ ordered points in that
cell the weight is exactly $d_i^{j_i}/j_i!$ by symmetry. All
vectors in the rational polytope
\[
        0\le t\le T_0,\qquad 0\le d_i\le t/p,\qquad
                                  \sum_{i=1}^p d_i\le l
\]
are realizable by constant values on cells, with zero mass at
$t=0$. The approximating finite sum has a computable continuity
modulus on this polytope. A rational net, for example by subdivision
of convex combinations of its vertices, gives two-sided bounds
on the supremum of its absolute value. This procedure keeps the
whole measurable class in \eqref{eq:Sh}.

\paragraph{A common starting dimension.}
Once a strict margin below $U$ is certified, \eqref{eq:Scontinuous}
gives a sufficient kernel accuracy for the same strict inequality.
In \eqref{eq:two}--\eqref{eq:finitechange} put $x=1/n$,
$k=M-|E|$ with $M$ now the number in \Def{def:F}. On any fixed
disk in $\zeta$, the powers with coefficient $v$ or $u$ can be
enclosed for all $0\le x\le1/N$ using
\[
 (1+v x\zeta)^{1/x-k}
     =\exp\!\left((1-kx)\,\frac{\log(1+v x\zeta)}x\right).
\]
Choose $N$ so that $|v x\zeta|\le1/2$ and remove the singularity by
the series for the logarithm. The same procedure applies with
coefficient $-1$ and $k=0$ to the open-loop power. In
\eqref{eq:omegaroot} the quantity $(1-\omega_j)/x$ has a nonzero
limit for each fixed deletion index, by the exponential series with
$1/L=x/(1-kx)$. Increase $N$ to separate all indices and conjugates.

The bound near $z=0$ in the proof of \Prop{prop:sufficient}\,(1)
is effective and uniform for these integers, using bounds on
$|\mu_n|$ and $\prod_j\real\xi_j$. At infinity a common small
disk about $\zeta=0$ gives uniform quadratic remainders as above.
For the intermediate frequency intervals all denominators in
$1/F_n$ as expressed by \eqref{eq:two} and \eqref{eq:finitechange}
stay away from zero for small $x$, since they do so at $x=0$.
Subdivision on those compact intervals, together with decreasing
$1/N$, therefore certifies the needed $L^1$ error after subtraction
in \eqref{eq:invert}, and the error in the first derivative at zero.
The enumeration succeeds by \eqref{eq:cstar}, and this last search
terminates by the uniform bounds just given.

\subsection{Excluding all prices below a proposed lower bound}

Fix a rational $0<L<c_*$, and try rational $0<s<1/4$ in parallel.
We use $M_s,Q_s,K_s$ of \sect{sec:compact}. Our candidate data
are an infinite sequence of groups as in the proof of
\Prop{prop:necessary}, a number $T'\in[0,M_s]$, and real numbers
$h_j$ with $|h_j|\le M_s(2/s)^j$, $j\ge0$. A group has one real
entry or two conjugate entries, possibly zero. Impose the closed
constraints
\begin{equation}\label{eq:tests0}
 \real\lambda\ge s|\lambda|^2,\quad
 |\lambda|\le\min(1/s,Q_s/j)\ \text{in group }j\ge1,\quad
 T_m:=\sum_{\text{first }m\text{ groups}}\real\lambda\le T'
\end{equation}
and nonincreasing group moduli. The underlying product of compact
boxes and finite sets of types is compact. Use
\begin{align}
 P(\zeta)&=\lim_{m\to\infty}P_m(\zeta),\qquad
 P_m(\zeta)=\ee^{(T'-T_m)\zeta}
      \prod_{\text{first }m\text{ groups}}(1+\lambda\zeta),
                                               \label{eq:computep}\\
 h(t)&=\sum_{j\ge0} h_j t^j/j! .\notag
\end{align}
For $|\zeta|\le D$ and $DQ_s/(m+1)\le1/2$, \eqref{eq:logtail}
gives $P=P_m\exp E_m$ with $|E_m|\le4D^2Q_s^2/m$. This expression
is valid even at zeros of $P_m$, by taking logarithms only in the
tail. A prefix bound is
$|P_m|\le\exp(DM_s+D^2M_s/(2s))$, using
$|1+w|\le\exp(\real w+|w|^2/2)$ and grouping conjugates.
Thus the first $m$ groups and the additional scalar $T'$ suffice
for this approximation. We allow $T'>\lim_m T_m$ because the real parts lost in the
limit contribute to the exponential factor in $P$.

We impose three families of tests at $x=0$. The same expressions
will also be used at $x=1/n$.
\begin{align}
  \left(1-\sum_{j\ge0}h_j\zeta^{j+1}\right)P(\zeta)
     &=\left(1-\frac{x\zeta}{1-sx}\right)^{1/x},
                  &&\text{as series at }\zeta=0,\label{eq:tests1}\\
 K_s|1+\zeta|^2|P(\zeta)|
     &\ge\left|1+\frac{x(\zeta+s/2)}{1-sx}\right|^{1/x},
                  &&\real\zeta\ge0,\label{eq:tests2}\\
 |R_h(t,0;u)|&\le M_s\exp\!\left(\frac{L\off(t,0)}{1-sL}\right),
                  &&t\ge0,\ 0\le u\le1 .\label{eq:tests3}
\end{align}
At $x=0$ the right sides of \eqref{eq:tests1} and \eqref{eq:tests2}
extend continuously to $\ee^{-\zeta}$ and $\ee^{\real\zeta+s/2}$. It suffices to test each coefficient, each rational complex point
in the indicated half-plane, and each rational time with each
piecewise constant control having rational values and breakpoints. Indeed, these are closed tests, and the general bounds follow by
continuity and $L^1$ approximation on each fixed time interval in
\eqref{eq:ordered}. The factorial bound there uses
only a local bound on $h$, available from its Taylor series even
before \eqref{eq:tests3} has been checked.

Suppose $c_n<L$. By \eqref{eq:slack} we can choose a row and a
norm feasible at price $L$. Write the eigenvalues of $B$ as
$-\ell_{nj}$, counting multiplicities. At $x=1/n$ we take
\[
 \lambda_{nj}=\frac{\ell_{nj}}{1+s\ell_{nj}},\qquad
 T'=\sum_{j=1}^n\real\lambda_{nj},\qquad
 h_j=h_{n,s}^{(j)}(0)\quad(j\ge0).
\]
Thus the $\lambda_{nj}$ are the \emph{negatives} of the eigenvalues
of $B_s$. We arrange the real singletons and conjugate pairs in
nonincreasing order of modulus and append zero singletons.
By \eqref{eq:disks} and \eqref{eq:countfinite} these groups satisfy
\eqref{eq:tests0}, and \eqref{eq:deriv} bounds the $h_j$.
Once the prefix contains all $n$ entries, $T_m=T'$ and
$P=P_m=P_{n,s}$. Since $\norm{B_s}\le2/s$ by the resolvent bound in
\sect{sec:compact}, for $|\zeta|<s/2$ we have
\[
  \sum_{j\ge0} h_j\zeta^{j+1}
       =\zeta k_s(I-\zeta B_s)^{-1}b_s .
\]
Hence \eqref{eq:quotient} gives \eqref{eq:tests1} as a power series
at zero. Test \eqref{eq:tests2} follows from \eqref{eq:half}.
For the response in \eqref{eq:resresponse}, the product estimate
\eqref{eq:regularflow} at price $L$ gives \eqref{eq:regularR},
which is exactly \eqref{eq:tests3}.

Conversely a solution at $x=0$ gives $|h|\le M_s$ by $u=0$.
The function $f=\ee^\zeta P$ has \eqref{eq:profile} with
$a=1+T'-\lim T_m$. The series in \eqref{eq:tests1} converges for
$|\zeta|<s/2$. Termwise Laplace integration for sufficiently large
real $z=1/\zeta$, followed by analytic continuation, gives
\eqref{eq:transform}. Equation~\eqref{eq:tests2} gives
\eqref{eq:type}. Thus $(f,h)\in\Adm$ and by \Thm{th:formula} and
\eqref{eq:tests3},
\[
                           c_*\le L/(1-sL).
\]
This is impossible for sufficiently small $s$.

\paragraph{Finite exclusion and termination.}
We subdivide closed boxes for finite prefixes, keeping all possible
group types. We discard a box only when we certify a strict violation
throughout that box.
To evaluate \eqref{eq:tests1} use Cauchy estimates on the error in
\eqref{eq:computep} for each requested coefficient. For
\eqref{eq:tests3} approximate the kernel by its Taylor polynomial
on the given time interval and truncate the ordered integrals.
With piecewise constant inputs these polynomial integrals are
computable by successive elementary integrations. The error bounds
for \eqref{eq:computep} need only hold for extensions satisfying
\eqref{eq:tests0}.

We search for a finite cover by excluded boxes. As we increase
the prefix lengths, the number of tests and the working precision,
we also decrease the box widths. To see why the search succeeds
at $x=0$ for sufficiently small $s$, consider any point of the
compact product space. A violation of any prefix condition persists on a neighborhood. At a point satisfying
all prefix conditions, a strict failure of another test is detected
on a neighborhood by fixing a sufficiently long truncation, then
refining its finite arguments and arithmetic. Since there is no compatible point for these $s$, the resulting
open cover has a finite subcover. Each strict exclusion persists for
$0\le x\le1/N$ for sufficiently large $N$. The finitely many right
sides needed there have effective removable extensions by the
logarithm expansion used for the upper bound. Enumerating $N$ and
rechecking the strict margins yields $c_n\ge L$ for all $n\ge N$.

Finally, we interleave the two searches for all rational $0<L<U<1$
with $1/L-1/U<\eps$. Some pair satisfies $L<c_*<U$, so the search
terminates. For any certified pair we use the larger of the two
starting indices. By convergence, the interval $[1/U,1/L]$ also
contains $C_*$. This proves the remaining assertion of \Thm{th:main}. The procedure requires only strict separations and need not
decide whether a given rational equals $c_*$.

\section{The limiting spectra of asymptotically optimal rows}\label{sec:optimal}

The resolvent transformation maps infinity to a finite point.
To see which poles of $B$ in \eqref{eq:AB} can diverge before this
transformation, we normalize the quotient at $\zeta=1$. We show
that at most one pole can escape to infinity and characterize the
limiting products as minimizers of a single functional. Optimality
throughout this section refers to the price in \Def{def:feasible}.

\subsection{Compactness before the resolvent transformation}

Consider rows with feasible prices $c^{(n)}\to c_*$ along any
sequence of dimensions tending to infinity. We call such rows
asymptotically optimal. Let $-\ell_{nj}$ be the eigenvalues of
$B$ and, for $n\ge2$, set
\begin{equation}\label{eq:normalized}
            \Prof_n(\zeta)=F_n(\zeta)/F_n(1),\qquad
        F_n(\zeta)=\frac{\det(I-\zeta B)}{(1-\zeta/n)^n}.
\end{equation}
The first result identifies the possible loss of information in the
limit at zero and at infinity.

\begin{lemma}\label{lem:precompact}
Except for at most one pole, the sums of $\real\ell_{nj}$ and
$|\ell_{nj}|^2$ are bounded uniformly in $n$. For all the poles,
\begin{equation}\label{eq:rawcount}
        \#\{j:|\ell_{nj}|\ge r\}\le C/r\qquad(0<r\le1).
\end{equation}
Every subsequence of $\Prof_n$ has a further subsequence
converging uniformly on every fixed compact disk, which is
eventually free of poles as in the convention before
\Prop{prop:necessary}. Every limit has the form
\begin{equation}\label{eq:rawproduct}
 \begin{gathered}
    f(\zeta)=\zeta^{p}\ee^{a(\zeta-1)}
                   \prod_j\frac{1+\ell_j\zeta}{1+\ell_j},
       \qquad p\in\{0,1\},\quad a\ge1,\\
    \ell_j\ne0,\qquad\real\ell_j\ge0,\qquad
                  \sum_j(\real\ell_j+|\ell_j|^2)<\infty .
 \end{gathered}
\end{equation}
The list is conjugation invariant. Along a convergent sequence,
$p=1$ exactly when a real pole tends to $-\infty$. The list records
the negatives of all the finite nonzero limiting poles with
multiplicity, and
\begin{equation}\label{eq:lost}
        a-1=\lim_{r\downarrow0}\lim_{n\to\infty}
                    \sum_{|\ell_{nj}|<r}\real\ell_{nj}
\end{equation}
where $r$ avoids the moduli of the $\ell_j$.
\end{lemma}
\begin{proof}
We first bound the number of poles that can escape, then extract
the limiting product.

\par\noindent\textbf{Step 1. A bound on all but one pole.}
By \Thm{th:formula} we may fix $c_*<c'<1$ and omit finitely many
dimensions so that $c^{(n)}\le c'$. We choose $0<s<1/4$ so small
that $c'/(1-sc')<1$. By \eqref{eq:resdiff} the trace of the
resolvent difference is $s k_s b_s$. Using \eqref{eq:disks} with
$\lambda_{nj}=\ell_{nj}/(1+s\ell_{nj})$, we obtain
\begin{align*}
 s\sum_j\real\lambda_{nj}
 &\le \norm{(I-sA)^{-1}-(I-sB)^{-1}}-\frac{ns}{n-s}\\
 &\le 1+\frac1{1-sc'}-\frac{ns}{n-s}
 \le 2-s\left(1-\frac{c'}{1-sc'}\right)<2 .
\end{align*}
The first inequality uses equality between the operator norm of a
rank-one map and the product of the two vector norms, and the bound
of its trace by that product. Since
\[
   \real\frac{\ell}{1+s\ell}
      =\frac{\real\ell+s|\ell|^2}{|1+s\ell|^2},
       \qquad \frac{s\ell}{1+s\ell}\longrightarrow1
                                        \quad(|\ell|\to\infty),
\]
at most one modulus can exceed a sufficiently large fixed bound.
Indeed, if two moduli tended to infinity along a subsequence,
their combined contribution would tend to two, contradicting
the uniform gap in the estimate. An exceptional pole must be real
by conjugation symmetry. On the remaining list $|1+s\ell|$ is uniformly bounded, so the
sums of $\real\ell$ and $|\ell|^2$ are bounded.
As $|\ell|\ge r$ implies $|\ell/(1+s\ell)|\ge r/(1+sr)$,
\eqref{eq:countfinite} gives \eqref{eq:rawcount}.

\noindent\textbf{Step 2. The limiting product.}
We pass to a subsequence on which the largest modulus stays bounded
or tends to infinity. In the latter case the corresponding normalized
factor tends to $\zeta$. From the bounded list we extract limits of
the ordered groups and of the sum of real parts. We have
$\sum_{|\ell_{nj}|<r}|\ell_{nj}|^2\le C' r$ by \eqref{eq:rawcount}.
Thus \eqref{eq:logtail} gives \eqref{eq:rawproduct} and
\eqref{eq:lost} as in the proof of \Prop{prop:necessary}, with
$\ee^{\zeta-1}$ contributed by the open-loop power. Every further
extraction of a convergent sequence gives the same $p$ and list by
the zeros of $f$, and then the same $a$. At a fixed admissible
radius $r$ the inner limit in \eqref{eq:lost} is
$a-1+\sum_{|\ell_j|<r}\real\ell_j$, by subtracting the retained
factors in this extraction. These identifications prove the
assertions for the full convergent sequence.
\end{proof}

\subsection{A variational minimum and an equality constraint}

We next define a class directly by the normalized product and its
shifted responses. Its definition makes sense even when $f(0)=0$
or $f$ has zeros on the imaginary axis.

\begin{definition}\label{def:prof}
Let $\Prof$ consist of the functions in \eqref{eq:rawproduct} with
conjugation invariant list and finite growth along the positive axis.
More precisely, we require the existence of a finite limit
\begin{equation}\label{eq:D}
                   D_f=\lim_{x\to\infty}\frac{\log f(x)}x\ge2 .
\end{equation}
We further require that for every sufficiently small $s>0$ there
exists a bounded continuous real kernel $h_s$ with
\begin{equation}\label{eq:hs}
      1-\Lap h_s(z)=\frac{f(s)}{f(s+1/z)}\qquad(z\in\Hp).
\end{equation}
Set $\Act(f)=\liminf_{s\downarrow0}\cost(h_s)$.
\end{definition}

We now characterize the limiting products of asymptotically
optimal rows. For each limiting product the counting coefficient $\beta$
of the finite nonzero poles in \eqref{eq:optimality} determines
the total real part $a-1$ in \eqref{eq:lost}.
\begin{theorem}\label{th:optimal}
We have $c_*=\min_{f\in\Prof}\Act(f)$. The minimizers are exactly the
locally uniform limits in \eqref{eq:normalized} along asymptotically
optimal rows. Every minimizer can be realized in all sufficiently
large integer dimensions, with strict margins at prices tending to
$c_*$. For each minimizer, \eqref{eq:hs} holds for $0<s<1/4$ and
\begin{align}
 c_*&\le\cost(h_s)\le\frac{c_*}{1-sc_*},\label{eq:optbounds}\\
 \beta&:=\lim_{r\downarrow0}\frac{\pi r}{2}
               \#\{j:|\ell_j|\ge r\}=D_f-a,\qquad
                 a=\max(1,2-\beta).\label{eq:optimality}
\end{align}
In particular the lower limit defining $\Act$ is a limit at every
minimizer.
\end{theorem}
\begin{proof}
We prove a lower bound on the whole class, identify limits attaining
it, and realize each minimizer. A final dilation argument proves
$a=\max(1,2-\beta)$ in \eqref{eq:optimality}.

\par\noindent\textbf{Step 1. Lower bound.}
For $f\in\Prof$ put $g_s(\zeta)=f(s+\zeta)/f(s)$.
Shifting replaces $\ell_j$ by $\ell_j/(1+s\ell_j)$ and contributes
one additional parameter $1/s$ when $p=1$. The shifted list
satisfies \eqref{eq:profile}, since its real parts are bounded
termwise by $\real\ell_j+s|\ell_j|^2$ apart from the extra factor.
For $s$ small enough, \eqref{eq:hs} at $s/2$ yields
$|1/g_s(\zeta)|\le C_s|1+\zeta|^2$ on $\real\zeta\ge0$.
Indeed $1/g_s(\zeta)$ is a fixed multiple of
$1-\Lap h_{s/2}(1/(\zeta+s/2))$, and
$\real(1/(\zeta+s/2))\ge s/(2|\zeta+s/2|^2)$.

The nonnegative harmonic function
$U(\zeta)=\log(C_s|1+\zeta|^2|g_s(\zeta)|)$ satisfies
$U(x)/x\to D_f$. For fixed $\zeta\in\Hp$, the lower bound in
\eqref{eq:harnack} gives
\[
       U(\zeta)\ge D_f\real\zeta,\qquad
       \lim_{x\to\infty}x\,\frac{1-|(\zeta-x)/(\zeta+x)|}
                                   {1+|(\zeta-x)/(\zeta+x)|}
                         =\real\zeta .
\]
This proves \eqref{eq:type} by continuity to the boundary. Hence
$(g_s,h_s)\in\Adm$, and $\cost(h_s)\ge c_*$ by \Thm{th:formula}.

\par\noindent\textbf{Step 2. Limits of optimal rows.}
Let $\Prof_n\to f$ as in \Lem{lem:precompact}. For any fixed
$0<s<1/4$, \eqref{eq:quotient} and \Prop{prop:necessary} give
$(g_s,h_s)\in\Adm$ and \eqref{eq:Rnecess} with $c=c_*$. Indeed
$\Prof_n(s+\zeta)/\Prof_n(s)$ already has limit $g_s$. For each $s$ we may extract a different subsequence, since the
limiting product already determines the kernel uniquely.
By \Prop{prop:count} applied to $g_s$ we obtain \eqref{eq:D} and
the count in \eqref{eq:optimality}. The shift preserves $a$ and the
ratio $|\ell/(1+s\ell)|/|\ell|$ tends to one as $\ell\to0$, so
squeezing the counting radii by fixed factors tending to one gives
the count for the unshifted list. We have proved \eqref{eq:optbounds}
and $\Act(f)=c_*$. Such sequences exist by the definition of
$c_n$ and \Thm{th:formula}, so the minimum is attained.

\par\noindent\textbf{Step 3. Realizing an arbitrary minimizer.}
We choose $s_i\downarrow0$ with $\cost(h_{s_i})\to c_*$. The
normalization $g_{s_i}(\zeta)/g_{s_i}(1)=f(s_i+\zeta)/f(s_i+1)$
converges locally uniformly to $f$ even when $p=1$. We apply Step~1
and both parts of \Prop{prop:sufficient} to these shifted functions.

For the diagonal choice we first take the shifts small enough that
the error in the normalized function on $|\zeta|\le i$ and the
error in the cost are both below $1/i$. At fixed $i$ we then
choose data in $\Fam$ with additional error on this disk and
additional cost at most $1/i$. Here we use continuity of normalization
at a positive value. Then \eqref{eq:finitechange}, \Lem{lem:cost}
and \Prop{prop:poly} give a starting index $N_i>2i$ above which the
further errors in the function and in the upper bound for a feasible
price are at most $2/i$. Choose the indices strictly increasing and
use this design on $N_i\le n<N_{i+1}$. The resulting feasible price $c^{(n)}$ satisfies
$c_n\le c^{(n)}\le c_*+4/i$. Since $c_n\to c_*$ by \Thm{th:formula},
we obtain $c^{(n)}\to c_*$. At each fixed $n$ the change in
\eqref{eq:slack} can be made arbitrarily small in both the price
and the row, keeping the same disk accuracy up to another $1/i$.
This gives strict margins. Step 2 now applies to every minimizer.

\par\noindent\textbf{Step 4. Equality by dilation.}
For $\sigma>0$ put $f_\sigma(\zeta)=f(\sigma\zeta)/f(\sigma)$.
The parameters $a,D_f$ are multiplied by $\sigma$, and the kernel
in \eqref{eq:hs} is $\sigma h_{\sigma s}(\sigma t)$. If $a>1$ and
$D_f>2$, then for $\sigma<1$ close enough to one we have
$f_\sigma\in\Prof$ and
$\Act(f_\sigma)=\sigma\Act(f)<c_*$ by positivity and
\Lem{lem:cost}. Thus $a=1$ or $D_f=2$. With $D_f=a+\beta$ this is
exactly the last equality in \eqref{eq:optimality}.
\end{proof}

\section{Simultaneous limits after scaling the poles by dimension}\label{sec:laws}

For every fixed positive radius, only a bounded number of poles
can lie outside the disk of that radius by \eqref{eq:rawcount}.
The product in \eqref{eq:normalized} therefore describes only
part of the spectrum. We now count all poles at scale $1/n$.
For each minimizer of \Thm{th:optimal}, we determine which limiting
distributions can occur together with that minimizer at asymptotically
optimal prices.

\subsection{A harmonic inequality for the limiting law}

Fix a minimizer $f$ and use $a,\beta,D_f$ from
\eqref{eq:optimality}. Put $A_f=a-1$. We have
\begin{equation}\label{eq:Af}
     0\le A_f\le1,\qquad D_f=1+A_f+\beta\ge2,\qquad
                       A_f(D_f-2)=0.
\end{equation}
For an asymptotically optimal sequence with $\Prof_n\to f$, consider
the probability measures
\begin{equation}\label{eq:bulk}
           \nu_n=\frac1n\sum_{j=1}^n\delta_{n\ell_{nj}}
                      \qquad\text{on }\overline\Hp .
\end{equation}
Since the eigenvalues are $-\ell_{nj}$, the points $n\ell_{nj}$
belong to the closed right half-plane. We use weak convergence against
bounded continuous functions.

For a conjugation invariant probability $\nu$ on $\overline\Hp$
with $\int\log(1+|w|)\dd\nu(w)<\infty$, put
\begin{equation}\label{eq:V}
  m_\nu=\int\real w\dd\nu(w),\qquad
  V_\nu(\zeta)=\int\log|1+\zeta w|\dd\nu(w)-\log|1+\zeta|
                                  \quad(\zeta\in\Hp).
\end{equation}
On compact subsets of $\Hp$, $|1+\zeta w|/(1+|w|)$ has a positive
uniform lower bound, since $-1/\zeta$ lies strictly on the left.
Thus $V_\nu$ is harmonic. When $V_\nu\ge0$, the limit
$\delta_\nu=\lim_{x\downarrow0}V_\nu(x)/x$ exists, possibly infinite,
by \eqref{eq:harnack}.

\begin{theorem}\label{th:bulk}
For a fixed minimizer $f$, the measures \eqref{eq:bulk} are tight
along every asymptotically optimal sequence with $\Prof_n\to f$.
Their possible weak limits, over all such sequences, are precisely
the probabilities in \eqref{eq:V} satisfying
\begin{equation}\label{eq:conditions}
          \boxed{\quad m_\nu\le A_f,\qquad V_\nu\ge0
                     \ \text{in }\Hp,\qquad \delta_\nu\le D_f-2 .\quad}
\end{equation}
Each such law can be realized together with $f$ by rows in all
sufficiently large dimensions with strict margins at prices tending
to $c_*$. Every such law satisfies
\begin{equation}\label{eq:tailnu}
          \nu(\{0\})=0,\qquad
          \lim_{R\to\infty}R\nu\{|w|\ge R\}
                     =\frac2\pi(1+\delta_\nu-m_\nu).
\end{equation}
The law is unique for this $f$ if and only if $\beta=1$. In that
case it is the law of $\ii Y$ for a standard Cauchy random variable
$Y$.
\end{theorem}

We prove necessity by bounding the real-part moment and the potential
separately. We then derive the tail and uniqueness assertions from
the three inequalities. The next two subsections construct rows
realizing every admissible law together with the prescribed product.

\begin{proof}[Necessity in \Thm{th:bulk}]
\noindent\textbf{Step 1. Tightness and the real-part moment.}
For $n\ge R\ge1$, \eqref{eq:rawcount} gives
$\nu_n\{|w|\ge R\}\le C/R$. Enlarging the disk to contain the
supports for $n<R$ proves tightness. For a weak limit $\nu$, apply
the open-set inequality to $\{|w|>r\}$ for $1\le r<R$ and let
$r\uparrow R$. Thus $\nu\{|w|\ge R\}\le C/R$ for $R>1$, giving
logarithmic integrability. Symmetry is preserved. For a continuous cutoff supported on a fixed disk with
values in $[0,1]$, the integral of $\real w$ times this cutoff is
bounded for large $n$ by $\sum_{|\ell_{nj}|<r}\real\ell_{nj}$ for
each fixed $r>0$. Taking limits as in \eqref{eq:lost} and increasing
the cutoffs to one gives $m_\nu\le A_f$.

\noindent\textbf{Step 2. The potential at two scales.}
A pole tending to infinity may affect logarithmic integrals even
though its mass tends to zero. We fix
$0<s<1/4$ and replace $\ell_{nj}$ by
$\lambda_{nj}=\ell_{nj}/(1+s\ell_{nj})$. For $|n\ell_{nj}|\le R$
the corresponding scaled points differ by at most $sR^2/n$. Thus the
weak limit is unchanged. By \eqref{eq:countfinite} the transformed
probabilities have a uniform $Q_s/R$ tail bound for all $R>0$, so
their logarithmic integrals converge by truncation. For
$U_{n,s}$ of \eqref{eq:Un}, along the weakly convergent subsequence
this gives
\begin{align}
    \frac1n U_{n,s}(n\zeta)&\longrightarrow V_\nu(\zeta)
                              &&(\zeta\in\Hp),\label{eq:Unlarge}\\
    U_{n,s}(y)&\longrightarrow
          \log\big(K_s(1+y)^2 f(y+s)/f(s)\big)-2y-s/2
                              &&(y>0).\label{eq:Unsmall}
\end{align}
Since $U_{n,s}\ge0$ by \eqref{eq:Un}, \eqref{eq:Unlarge} gives
$V_\nu\ge0$. For \eqref{eq:Unsmall} we use \eqref{eq:quotient}
and \eqref{eq:normalized} at fixed $y$. To compare the two
scales, take $nx\ge y>0$. Then
$U_{n,s}(nx)/(nx)\le U_{n,s}(y)/y$ by \eqref{eq:harnack}.
Letting $n\to\infty$ and then $y\to\infty$ gives
$V_\nu(x)/x\le D_f-2$ for every $x>0$. Passing to the limit as
$x\downarrow0$ proves the last bound in \eqref{eq:conditions}.
\end{proof}

\paragraph{Mass at zero and the tail.}
We now work directly with any law satisfying \eqref{eq:conditions},
without assuming it has already been realized by a sequence of rows.
Along the positive real axis divide \eqref{eq:V} by $\log x$ and
let $x\to\infty$. The integral divided by $\log x$ tends to
$1-\nu(\{0\})$ by logarithmic integrability. Thus $V_\nu\ge0$
gives $\nu(\{0\})=0$. As $x\downarrow0$, the difference in
\eqref{eq:logreal} divided by $x$ tends to $\real w$ and is
dominated by it. Therefore
\begin{equation}\label{eq:lawlog}
    \half\int\log(1+x^2|w|^2)\dd\nu(w)
                    =(1+\delta_\nu-m_\nu)x+o(x).
\end{equation}
Taking $x=1/R$ first gives a $C/R$ tail bound for large $R$.
Now take $x=t/R$ and apply \Lem{lem:measure} to $R$ times the
distribution of $|w|/R$. This proves \eqref{eq:tailnu}.

\paragraph{Uniqueness for a fixed minimizer.}
At $\beta=1$ both of the following restrictions apply.
First, if $\beta\le1$, then $D_f=2$. By \eqref{eq:conditions},
$V_\nu$ vanishes on the positive axis and hence everywhere by
nonnegativity. For symmetric measures this is equivalent to
\begin{equation}\label{eq:reslaw}
              \int\frac{\dd\nu(w)}{z+w}=\frac1{z+1}
                                      \qquad(z\in\Hp).
\end{equation}
Indeed differentiation on the positive axis, symmetry and analytic
continuation give \eqref{eq:reslaw}. Conversely the analytic
logarithms of $1+\zeta w$ in $\Hp$ can be chosen real in conjugate
average on the positive axis. Their integrated derivative agrees
by \eqref{eq:reslaw} with that of $\log(1+\zeta)$, and the
integration constant vanishes by taking $\zeta\downarrow0$.
One must still impose $m_\nu\le1-\beta$.

Second, if $\beta\ge1$, then $A_f=0$, so the law is supported on the
imaginary axis. When also $\beta=1$, \eqref{eq:reslaw} uniquely
determines it. In fact at $z=x-\ii t$ the real part divided by
$\pi$ is the convolution of the imaginary-coordinate law with
$x/(\pi(x^2+t^2))$. This approximate identity converges weakly
to the law as $x\downarrow0$. The right side gives the standard
Cauchy density $1/(\pi(1+t^2))$ in the limit.

To see why uniqueness fails on either side of $\beta=1$, let
$w=u+\ii vY$ with $u,v\ge0$.
Closing a contour in the lower half-plane gives
\[
   \int_{\R}\frac{\dd y}{\pi(1+y^2)(z+u+\ii v y)}
       =\frac1{z+u+v},\qquad
   V_\nu(\zeta)=\log|1+(u+v)\zeta|-\log|1+\zeta|.
\]
The potential identity follows by integration as for
\eqref{eq:reslaw}. When $\beta<1$, take $0\le u\le1-\beta$ and
$v=1-u$. When $\beta>1$, take $u=0$ and $1\le v\le\beta$.
These give distinct admissible laws in each case. Their realization
will complete the uniqueness assertion.

\subsection{Finite distributions with a strict inequality on the axis}

In the polynomial construction we need to round atom weights to
integer multiplicities without losing the bound on the imaginary
axis. For this purpose we first approximate the law by finite
distributions with a positive margin proportional to $t^2/(1+t^2)$
in \eqref{eq:atomV}. The real-part mean $M$ of the approximating
law tends to $1+\delta_\nu$, which can exceed $m_\nu$ because
weak convergence need not preserve this moment.

\begin{lemma}
If $\nu$ satisfies \eqref{eq:conditions},\label{lem:atoms} there is a sequence of
finitely supported conjugation invariant probabilities $\sigma$
in $\Hp$, each with a positive real atom, converging weakly to
$\nu$, such that
\begin{align}
 M:=\int\real w\dd\sigma(w)&\ge1,\qquad M\to1+\delta_\nu,
                                                   \label{eq:atomM}\\
 \int\log|1+\ii t w|\dd\sigma(w)&\ge
  \log|1+\ii t|+\epsilon_\sigma\,\frac{t^2}{1+t^2}
                      \qquad(t\in\R) \label{eq:atomV}
\end{align}
with $\epsilon_\sigma>0$ for each member of the sequence.
\end{lemma}
\begin{proof}
Write $V=V_\nu$ and $\delta=\delta_\nu$. We first obtain bounded
support, compensate for the possible decrease of the potential
there, and then discretize.

\par\noindent\textbf{Step 1. A bounded image.}
For $s\downarrow0$ we push $\nu$ forward by
$T_s(w)=(1+s)w/(1+sw)$. The image is bounded in $\overline\Hp$.
The logarithmic difference on the left of \eqref{eq:atomV} after
subtracting $\log|1+\ii t|$ becomes
\begin{equation}\label{eq:TV}
                  V(s+\ii(1+s)t)-V(s).
\end{equation}
This follows by factoring $1+\ii tT_s(w)$ as a quotient. The
mean real part becomes $1+(1+s)\partial_x V(s)$.

We claim $V(sz)/s\to\delta\real z$ in $\Hp$, locally uniformly
with the first two derivatives. The functions are nonnegative
harmonic and bounded at one. Harnack's inequality and the Poisson
formula on smaller disks give local bounds on every fixed order of
derivatives, hence subsequential compactness. Every limit equals
$\delta x$ on the positive axis and is symmetric under conjugation.
Its difference from $\delta\real z$ has zero values and zero normal
derivative on the axis. By the harmonic equation all Taylor
coefficients there vanish, so the limit is unique. In particular
the transformed mean tends to $1+\delta$.

\par\noindent\textbf{Step 2. Compensation by one real atom.}
For fixed $0<\eps<1$ we give the image measure weight $1-\eps s$
and place mass $\eps s$ at $1/s$. The added atom contributes the
following term to the logarithmic difference.
\begin{equation}\label{eq:atomcomp}
           \frac{\eps s}{2}
                 \log\frac{1+t^2/s^2}{1+t^2}.
\end{equation}
For sufficiently small $s$ the mixture has nonnegative difference
for every $t$. To see this, write $y=(1+s)t$.

If $|y|\le s$, Step 1 and symmetry give the lower bound
$-o(s)(y/s)^2$ in \eqref{eq:TV} by Taylor's theorem.
Expression \eqref{eq:atomcomp} is at least $c\eps s(y/s)^2$ for
an absolute $c>0$, using $\log(1+x)\ge x/2$ on $[0,1]$ in the
numerator. For $|y|\ge s$ the same expression is at least
$c\eps s$, decreasing $c$ if necessary, by monotonicity in $|t|$.

Given $\eta>0$, for sufficiently small $h>0$ and $0<s\le h$,
$|y|\le h$ we have $V(s+\ii y)\ge(\delta-\eta)s$.
Indeed choose $x>0$ with $V(x)/x$ close to $\delta$ and apply
\eqref{eq:harnack} in the form
\[
           V(z)\ge\frac{4x\real z}{(|z+x|+|z-x|)^2}V(x).
\]
Thus on $s\le|y|\le h$, choosing $\eta<c\eps/3$ compensates
the negative part of \eqref{eq:TV} for $s$ small. Finally on
$|y|\ge h$ the difference in \eqref{eq:TV} is at least $-V(s)$
and \eqref{eq:atomcomp} divided by $s$ tends to infinity uniformly.
This proves the claim. Letting $\eps\downarrow0$ with $s$ sufficiently
small at each stage gives weak convergence to $\nu$ and convergence
of the means to $1+\delta$, since the real atom contributes $\eps$
to the mean.

\par\noindent\textbf{Step 3. A strict margin and discretization.}
By Step~2 the means tend to a limit at least one. We may therefore
translate each support to the right by a positive amount $\eta$
tending to zero so that every translated mean is strictly above one. For each $w$ the increase in
$|1+\ii t w|^2$ is $(2\eta\real w+\eta^2)t^2$. The support before
translation is bounded for each fixed measure. Hence the logarithmic
difference increases by at least a positive multiple of
$t^2/(1+t^2)$, with the multiple allowed to depend on the measure.

On a compact set strictly inside $\Hp$ the function
\[
    \frac{1+t^2}{t^2}\left(
       \frac{\log|1+\ii t w|+\log|1+\ii t\bar w|}{2}
                             -\log|1+\ii t|\right)
\]
extends continuously to $0\le t\le\infty$, by the second-order
expansion at zero and the limit $\log|w|$ at infinity. We discretize in conjugate pairs, keeping the real atom.
A sufficiently fine partition preserves the strict mean bound and
a positive lower bound on the integral of this normalized difference,
including at $t=0$ by continuity. This gives $\epsilon_\sigma>0$
in \eqref{eq:atomV}, where the unnormalized inequality is an
equality at zero. Taking the errors in weak
approximation and in the mean to zero proves the lemma.
\end{proof}

\subsection{Realizing the two limits with one row}

To match the exponential coefficient of the prescribed product,
we must account for the excess real part in the approximating
laws. We use two products of the same degree whose factors at
scale $1/n$ agree except on a set of small mass.

\begin{proof}[Sufficiency in \Thm{th:bulk}]
We first approximate $f$ and allocate part of the real components
of the atom locations. With these data fixed, we let the degree
increase and then choose a diagonal sequence.

\par\noindent\textbf{Step 1. Parameters of the approximating product.}
As in Step 3 of \Thm{th:optimal}, shift $f$ by $s_i\downarrow0$
and apply \Lem{lem:damping} with $R_i\downarrow1$, $R_i>1$.
This gives products in $\Reg$ with parameters $a'=1+A',\beta'$
such that
\begin{equation}\label{eq:regbulk}
 A'>A_f,\qquad A'\to A_f,\qquad \beta'=R_i\beta .
\end{equation}
Indeed the shift preserves $a,\beta$ and at fixed $R_i$ the
damped exponent tends to $R_i a>a$. Take the damping small enough
to meet \eqref{eq:regbulk}, convergence of the products normalized at
one on increasing disks, and the upper cost bound $c_*+o(1)$ from
\eqref{eq:dampkernel} and \eqref{eq:optbounds}.

\par\noindent\textbf{Step 2. Allocating the excess real part.}
Fix one such product. Choose a large disk about zero with
$\nu$-null boundary and exterior mass less than $1/i$.
Take $\sigma=\sum p_j\delta_{w_j}$ sufficiently far along
\Lem{lem:atoms}. Let $J_0'$ denote the indices outside this disk.
Before any translation we require
\begin{align}
 \sum_{j\in J_0'} p_j&<2/i,\label{eq:outmass}\\
 \sum_{j\notin J_0'}p_j\real w_j&<A',\label{eq:inmoment}\\
 M=\sum_j p_j\real w_j&<A'+\beta'.\label{eq:premoment}
\end{align}
Weak convergence and the choice of disk give \eqref{eq:outmass}.
The truncated moment converges to at most $m_\nu\le A_f<A'$,
giving \eqref{eq:inmoment}. For \eqref{eq:premoment} use
\eqref{eq:atomM} and $1+\delta_\nu\le A_f+\beta<A'+\beta'$.
Take the approximation indices tending to infinity.

If $M<A'$, we translate every $w_j$ to the right by $A'-M$.
For these translated data we set $M=A'$ and $J_0'=\varnothing$. The translation tends
to zero since the original mean is at least one and $A'\to A_f\le1$.
It preserves \eqref{eq:atomV} by Step 3 of \Lem{lem:atoms}.
When $\beta'=0$, \eqref{eq:premoment} always calls for this
translation.

With the adjusted data set $b=M-A'\ge0$, so $a'+b=1+M\ge2$.
If $b>0$, there was no translation. Then $b<\beta'$ by
\eqref{eq:premoment} and $\sum_{j\in J_0'}p_j\real w_j>b$ by
\eqref{eq:inmoment}. We can therefore choose $b_j$ equal on
conjugate atoms with
\begin{equation}\label{eq:split}
  0\le b_j\le\real w_j,\qquad b_j=0\ (j\notin J_0'),\qquad
                              \sum_j p_j b_j=b .
\end{equation}
For $b>0$ take a common proportion of the real parts on $J_0'$.
For $b=0$ set every $b_j=0$. In either case
$\sum_j p_j(\real w_j-b_j)=A'$.
Now apply \Lem{lem:replace} to the fixed product with this $b$.
We get data of the form \eqref{eq:F} with $a=a'$ to the required
local accuracy after normalization and with arbitrarily small
additional cost by \Lem{lem:cost}.

\par\noindent\textbf{Step 3. A sum of two products.}
Keep all data fixed, writing $M_+$ and $M_-$ for the numbers of
added and deleted factors in \eqref{eq:F}, so $M_+\ge M_-$.
Let $L=n-M_++M_-$. Choose integer multiplicities with
$\sum L_j=L$, $L_j/L\to p_j$, and equal multiplicities on
conjugate pairs. We round down and assign the remaining multiplicity to a
real atom. By Step~3 of \Lem{lem:atoms}, the normalized integrand is
continuous on the compactified interval. Hence for all large $n$
the rounding error is smaller than the strict margin, and
\eqref{eq:atomV} still holds with zero margin. In place of \eqref{eq:two} take
\begin{equation}\label{eq:twoprod}
    P_L(z)=
    \frac{\prod_j(z+w_j/n)^{L_j}
         +q\prod_j(z+(w_j-2b_j)/n)^{L_j}}{1+q}.
\end{equation}
On $\real z\ge0$ the modulus of each factor of the second product
is at most that of its counterpart in the first by \eqref{eq:split}.
Thus $P_L$ is real, monic and Hurwitz. For $z=\ii y\ne0$ apply
the rounded \eqref{eq:atomV} at $t=-1/(ny)$. It follows that
\[
             \left|(z-1/n)^L/P_L(z)\right|\le(1+q)/(1-q).
\]
By continuity and the maximum modulus principle the bound holds
throughout the closed right half-plane, since the quotient tends
to one at infinity. On compact $\zeta$-sets,
\[
 \ee^\zeta\zeta^L P_L(1/\zeta)
   \longrightarrow
       \frac{\ee^{(1+M)\zeta}+q\ee^{(1+M-2b)\zeta}}{1+q}
       =G_{a',b}(\zeta)
\]
uniformly, by the linear term in each logarithm and conjugate
symmetry. We surround the designated zeros of $G_{a',b}$ by disjoint small
circles. Since these zeros are simple, Rouch\'e's theorem gives
a single zero inside each circle for all large $n$, converging to
the designated zero. We delete the corresponding roots and insert
the prescribed finite list as in \eqref{eq:finitechange}. The half-plane bound and
local convergence are exactly those used in the proof of
\Prop{prop:sufficient}\,(1), so we again have uniform convergence
of the kernels on the whole half-line.

\par\noindent\textbf{Step 4. The empirical distribution.}
For $j\notin J_0'$ the factor $(z+w_j/n)^{L_j}$ is common to
both products. Hence all but at most
$\sum_{j\in J_0'}L_j+M_++M_-$ poles have the prescribed scaled
locations, with at most $M_-$ deletions. For any test function
bounded in modulus by one, the difference between its integrals
against the scaled empirical measure and $\sigma$ is bounded by
$2\sum_{j\in J_0'}p_j+o(1)$ for the fixed data as $n\to\infty$.
The $o(1)$ is uniform over these tests since there are finitely
many atoms and finitely many deletions and insertions at fixed $i$.
Choose increasing starting indices as in \Thm{th:optimal} so this
term is at most $1/i$ in modulus. Separately,
$2\sum_{j\in J_0'}p_j<4/i$ by \eqref{eq:outmass} or the reset
to the empty set. This gives both limits and prices tending to
$c_*$. To obtain strict margins we use \eqref{eq:slack} at each fixed
$n$. By continuity of the multiset of roots, we can choose the
perturbation so small that corresponding scaled poles move by less
than $1/n$. Weak convergence is preserved,
as one sees by testing against bounded Lipschitz functions. This
finishes the proof of \Thm{th:bulk}.
\end{proof}

\subsection{Logarithmic growth and pole counts at intermediate scales}

For $\beta\le1$, \eqref{eq:optimality} gives $D_f=2$.
The harmonic bounds \eqref{eq:harnack} and \eqref{eq:Unsmall}
then control the logarithmic sums between the two scales.
At $\beta=1$ we also have $A_f=0$, so the contribution in
\eqref{eq:lost} vanishes and \Lem{lem:measure} yields a pole count.

\begin{cor}\label{cor:middle}
Suppose $\Prof_n\to f$ along asymptotically optimal rows,
$x_n\to\infty$ and $x_n/n\to0$. Fix $0<s<1/4$ and put
$\lambda_{nj}=\ell_{nj}/(1+s\ell_{nj})$. If $\beta\le1$, then
\begin{equation}\label{eq:middle}
        \frac1{x_n}\sum_j\log|1+x_n\lambda_{nj}|\longrightarrow1.
\end{equation}
If $\beta=1$, then for every $t>0$,
\[
       \frac1{x_n}\#\{j:|\ell_{nj}|\ge t/x_n\}
                                 \longrightarrow\frac{2}{\pi t}.
\]
\end{cor}
\begin{proof}
When $\beta\le1$, $D_f=2$. For every fixed $y>0$ and all large $n$,
$0\le U_{n,s}(x_n)/x_n\le U_{n,s}(y)/y$. By \eqref{eq:Unsmall}
the upper bound tends to zero on taking $n\to\infty$ followed by
$y\to\infty$. Since
$n\log(1+(x_n+s/2)/(n-s))/x_n\to1$, \eqref{eq:Un} gives
\eqref{eq:middle}.

When $\beta=1$ we also have $A_f=0$. Apply \eqref{eq:middle} at
$u x_n$ for fixed $u>0$. In \eqref{eq:logreal} the total error
divided by $x_n$ for $|\ell_{nj}|<r$ is bounded by
\[
     u\sum_{|\ell_{nj}|<r}\big(\real\ell_{nj}+s|\ell_{nj}|^2\big).
\]
It tends to zero in the successive limits $n\to\infty$, $r\downarrow0$
by \eqref{eq:lost} and \eqref{eq:rawcount}. For the other poles the
count is bounded at fixed $r$ and $|\lambda_{nj}|\le1/s$, so the
normalized error tends to zero. Thus \Lem{lem:measure} applies to
$x_n^{-1}\sum_j\delta_{x_n|\lambda_{nj}|}$ on $(0,\infty)$ with
coefficient one, by \eqref{eq:countfinite}. This proves the count
for the transformed parameters. The ratio of moduli tends uniformly
to one on small nonzero poles, and the larger poles have negligible
normalized count. Squeezing $t$ proves the result.
\end{proof}

\section{Strict comparisons between dimensions}\label{sec:compare}

The limit gives a strict comparison at any fixed relative separation
once the smaller dimension is sufficiently large. For a comparison
valid from dimension one onward, we combine an explicit construction
of feedback rows with a lower bound valid for every row.

\subsection{Comparisons from the limit and from finite certificates}

First suppose $\eta>0$. Choose $0<L<c_*<U$ with $U<(1+\eta)L$.
By \sect{sec:effective}, eventually
\[
              \frac{1-\gamma_m}{1-\gamma_n}
                =\frac{n c_n}{m c_m}\le\frac{U}{(1+\eta)L}<1
                           \qquad(m\ge(1+\eta)n).
\]
For rational $\eta$ the starting dimension can be computed by refining
the price interval until this strict inequality holds.

A bound using just the last three coordinates will suffice for
several small dimensions. In particular \Thm{th:numbers}
does not require the exact thresholds in dimensions three and four.

\begin{lemma}\label{lem:triple}
For $n\ge3$ we have $nc_n\ge 1+\log(13/2)/3>3/2$.
\end{lemma}
\begin{proof}
For $a>nc_n-1$ take a common nonexpanding unit ball in
\eqref{eq:paid}. Denote the last three coordinates by $x,y,z$
and put $F(t)=\max(x+ty)$ over that ball. At every supporting
point the right derivative along full transmission gives
$y+tz\le-F(t)$. At $t=0$ take the negative of such a point
to obtain $F(2)\ge F(0)$. For $t>0$ an interruption of length $s>0$
at a supporting point gives
\[
 -\ee^{as}F(t)\le F(t)+s(y+tz)+s^2z/2
       \le (1-s)F(t)-\frac{s^2}{2t}(F(t)+y).
\]
The positive convex function $F$ is locally Lipschitz. Wherever it
is differentiable, $y=F'(t)$ by the supporting line inequality.
Integrating
$(\log F)'(t)\le -1+2t(\ee^{as}+1-s)/s^2$ from $0$ to $2$
yields $\ee^{as}\ge s^2/2+s-1$. Take $s=3$ and let
$a\downarrow nc_n-1$.
\end{proof}

\begin{proof}[Proof of \Thm{th:numbers}]
We first establish the price bounds. We then compare dimensions,
treating the four smallest values of $n$ separately.

\par\noindent\textbf{Step 1. Bounds on the prices and their limit.}
The compression estimate of \sect{sec:uniformupper} gives
$c_n\le0.6035213+0.11/n^2$ for $n\ge5$. The repeated resolvent
tests of Sections~\ref{sec:all8}--\ref{sec:sub8} give
$c_n\ge0.3378$ for $n\ge8$. These two estimates alone give the
bounds on $C_*$ in \eqref{eq:constants} by taking limits and
reciprocals. For the lower price bound at $n=7$ use the sign
test \eqref{eq:seven}. For $n=5,6$ use $nc_n>59/25$ by
\sect{sec:tail5}, for $n=3,4$ use \Lem{lem:triple}, and for
$n\le2$ use $c_n\ge1/n$.

\noindent\textbf{Step 2. Comparisons for $n\ge5$.}
For $n\ge5$ and $m\ge9n/5$ we have
\begin{equation}\label{eq:numericgap}
    c_n\le0.6079213<0.60804=\tfrac95\cdot0.3378
                                    \le (m/n)c_m .
\end{equation}
Here $m\ge9$, so the lower bound from Step~1 applies to $c_m$.
We obtain $\gamma_m>\gamma_n$. Since
$0.60804=0.90\cdot2\cdot0.3378$, it also gives
$nc_n<0.90\cdot 2n c_{2n}$.

\noindent\textbf{Step 3. Comparisons for $n=1,2,3,4$.}
The last two columns separate the estimate for all larger orders
in the stated range from the estimate at exactly twice the order.
\[
\begin{array}{c|c|c|c|c}
 n&\lceil9n/5\rceil & nc_n\ \text{at most}
 &mc_m\ \text{at least for }m\ge9n/5&2n c_{2n}\ \text{at least}\\
 \hline
 1&2&1&10/9&10/9\\
 2&4&4/3&3/2&3/2\\
 3&6&1.86&59/25&59/25\\
 4&8&2.444&8\cdot0.3378&8\cdot0.34
\end{array}
\]
The defining equation in \Prop{prop:planar} gives $1/9<a_0<1/3$,
since $x\ee^x$ is increasing for $x>0$ and
$\ee^{10/9}<9$, $\ee^{4/3}>3$. Thus $mc_m\ge1+a_0>10/9$
for $m\ge2$, with $2c_2=1+a_0<4/3$. This gives strictness in
the last two columns of the first row. The second row uses
\Lem{lem:triple}. The last two upper bounds are
\eqref{eq:compresssmall}. The third row uses \sect{sec:tail5}.
For the last entry we need \eqref{eq:eight}, since
\[
  0.90\cdot8\cdot0.3378=2.43216<2.444
          <2.448=0.90\cdot8\cdot0.34 .
\]
Thus in each row $nc_n<mc_m$ and $nc_n<0.90\cdot2n c_{2n}$.
By \eqref{eq:priceintro} these prove the comparison in
\eqref{eq:constants} and the stronger inequality \eqref{eq:doubling}.
\end{proof}

\subsection{The first four dimensions}

In dimensions three and four, two periodic products enter the
stationary equations for each threshold. The critical multipliers are $-1,+1$ in order three
and $-1,-1$ in order four. Global tests are needed to identify
the stationary solutions with the thresholds.
\begin{theorem}[Computer-assisted]\label{th:small}
Let $a_n=\gamma_n/(1-\gamma_n)=nc_n-1$. For $n=3,4$, $a_n$ is
the fourth coordinate $a_*$ of the isolated solution of
\eqref{eq:nine} in the box of \Def{def:nine} and
Table~\ref{tab:roots}. In particular
\begin{align*}
     0.4487691093494692&<\gamma_3<0.4487691093494693,\\
     0.5759755962412662&<\gamma_4<0.5759755962412664 .
\end{align*}
Moreover $\inf_{n\ge5}\gamma_n>34/59$. Thus
$\gamma_1<\gamma_2<\gamma_3<\gamma_4<\inf_{n\ge5}\gamma_n$.
\end{theorem}

The separation for $n\ge5$ follows from \sect{sec:tail5}.
For $n=3,4$ the inclusion test \eqref{eq:rootcheck} isolates a
unique solution in the box of \Def{def:nine} centered at the
corresponding column of Table~\ref{tab:roots}. This solution
determines the feedback row $k_*$, the weight $a_*$ and the
durations $(s_{i*},t_{i*})$, $i=1,2$. To see how the two results
of \sect{sec:bothcert} apply, write
\[
       M_k(b;s,t)=\ee^{s(J-bI)}\ee^{t(J-ek+I)}
\]
as in \eqref{eq:lowpair}. Each test concerns one transmission of
length $t$ followed by one interruption of length $s$.
By \Prop{prop:onepulse}, if $\spr M_k(a_*;s,t)\le1$ for every
$s,t>0$, then $k=k_*$. By \eqref{eq:nine}, the contact product
$M_{k_*}(a_*;s_{i*},t_{i*})$ has the eigenvalue
$\sigma_i\in\{-1,1\}$ specified in \Def{def:nine}. Decreasing the weight to $0\le b<a_*$ multiplies
that eigenvalue by $\ee^{(a_*-b)s_{i*}}>1$.

For sufficiency, \Prop{prop:allpulse} gives a common nonexpanding
norm at $a_*$ for $k_*$ under every measurable switching law.
In the contradiction argument of \sect{sec:allswitch}, we use
\eqref{eq:mindur} only on trajectories that preserve the extremal
norm. A complete segment runs from one zero of the switching
function \eqref{eq:sw} to the next, with no zero in its interior.
We apply \eqref{eq:blocks} to successive pairs of such segments,
each consisting of a transmission followed by an interruption.

Strict margins above the auxiliary threshold follow from
\eqref{eq:slack}. For the original plant, \eqref{eq:paid} and
\Prop{prop:period} require a strict margin for arbitrarily fast
stabilization. Thus the rates at $\rho=\gamma_n$ are bounded above,
including the endpoint $n=1,\rho=0$ treated in \sect{sec:signalwise}.

\subsection{Scope of the conclusions}

The threshold determines whether the supremal rate is infinite.
The finite value can vary with the plant. For example, adding a
scalar matrix preserves controllability and \eqref{eq:plant} gives
\[
 R_T(A_0+\lambda I,b_0;\rho)=R_T(A_0,b_0;\rho)-\lambda .
\]
For each fixed $n$, \Thm{th:dual} certifies $c<c_n$ for rational
$0\le c<1$, with no prescribed degree or word length bound.
\Cor{cor:strict} certifies $c>c_n$ for rational $c>0$. Together
they give arbitrary precision at fixed order, while \sect{sec:effective}
gives a common bound for an entire tail. These procedures give no
general test for equality. For $n\ge5$ we leave open a finite description
of each $\gamma_n$ like \Def{def:nine} and strict increase from
$n$ to $n+1$.

It is also open whether $\beta$ in \eqref{eq:optimality} is common
to all minimizers, or even whether $\beta\le1$ always holds.
\Cor{cor:middle} and the uniqueness statement of \Thm{th:bulk}
identify consequences of particular values of this coefficient.

\subsection{Source and data for the finite computations}\label{sec:data}

The linked archive \texttt{proof-data.zip} contains the
source of the paper, the verification programs, their exact inputs
and reference outputs. Its SHA256 digest is
\begin{center}
\small\texttt{\proofdigest}
\end{center}
Download the archive from the \href{https://github.com/h-lu/critical-excitation-ratio/blob/v1.0.0/reproduction/proof-data.zip}{public repository (v1.0.0)}.
After extracting the ZIP, the following commands
check its manifest, decode the inputs and run all proof computations.
\begin{verbatim}
sha256sum -c DATA.sha256
python3 -B audit_data.py --export decoded
python3 -B reproduce.py --regenerate --compare
\end{verbatim}
The reference environment uses Python 3.14.4 with assertions enabled,
python-flint 0.9.0 and FLINT 3.6.0. Adding \verb|--rational| to
the last command restricts it to the standard-library calculations
for \Thm{th:numbers}.

Three files in \texttt{checks/four} specify the finite data.
The directions and positive combination in \sect{sec:tail5} are in
\texttt{tail.json}. The split and test streams in \sect{sec:replay4}
are in \texttt{partition.json}. The basis and both sets of multipliers
in \app{app:switch4} are in \texttt{support.json}. The file \texttt{INPUTS.md} describes the
decoded tables and the corresponding programs. The supplement
\texttt{audit\_focus.py} reports the first interval of
\sect{sec:root3} and each of the $42$ bounds in \eqref{eq:arctest}.

The test in \sect{sec:sub8} checks a supplied tree and also rebuilds
it from the root. In \sect{sec:replay4} the two calculations start
with identical trees and may refine them differently. Elsewhere
the programs generate the covers during verification. Reported
node counts describe these runs. A new subdivision proves the
same bound if its closed boxes cover the required domain and each
terminal box satisfies its stated test. The optional
\verb|--compare| checks transcript equality separately from the
mathematical inequalities.

\appendix
\section{A finite algebraic certificate for every strict lower price bound}
\label{app:dual}

A strict lower bound must rule out an unbounded set of feedback rows.
We compactify the characteristic coefficients of these rows on
a simplex. At a common time step we construct two matrices whose
entries are rational functions of the coefficients. The trace tests
will apply even on the boundary of the simplex, where the second
matrix may be singular.

\subsection{Two letters at a common rational step}

Fix $n\ge1$, $d=1/n$, $A=J+dI$ and a rational $0\le c<1$. On
$\Delta=\{x\in\R^{n+1}:x_i\ge0,\ \sum_{i=0}^n x_i=1\}$ write
$P(y)=\sum_{i=0}^n x_i y^i$. Define the row $v=v(x)$ by
\begin{equation}\label{eq:homog}
         P(y)=x_0(1-dy)^n+y v\adj(I-yA)e .
\end{equation}
This specifies a rational linear function of $x$. Indeed dividing by
$(1-dy)^n$ and comparing the first $n$ nonconstant coefficients
uses the basis $e,Ae,\ldots,A^{n-1}e$. For an integer $m\ge2$
put $h=1/m$, $R_h=(I-hA)^{-1}$, and take the two letters
\begin{equation}\label{eq:letters}
      E=(1-hc)R_h,\qquad
      S=R_h-\frac{h(1-hd)^n}{P(h)}R_h e v R_h .
\end{equation}
Here $R_h$ denotes a matrix, locally in this appendix.
The denominator $P(h)$ is positive on all of $\Delta$.
For each word $W$ in $E,S$, let $j(W)$ count the appearances
of $S$ and define the homogeneous rational polynomials
\begin{equation}\label{eq:tracetest}
        H_{W,\pm}(x)=(n\pm\tr W)\,P(h)^{j(W)} .
\end{equation}

A certificate is a finite sum of polynomials \eqref{eq:tracetest}
times homogeneous polynomials with nonnegative rational coefficients.
All products must have the same degree, and the coefficient of
\emph{every} monomial of that degree in the sum must be strictly
negative. For fixed words and degree these conditions are linear
inequalities over the rationals.

\begin{theorem}\label{th:dual}
The inequality $c<c_n$ holds if and only if there is such a
certificate for some $m\ge2$. In fact, if $c<c_n$, a certificate
exists at every step $h=1/m$ satisfying
\begin{equation}\label{eq:dualprice}
                     \frac{c(1-hd)}{1-hc}<c_n .
\end{equation}
\end{theorem}

\begin{proof}
We show how a feasible sequence passes all trace tests, how to
recover a price bound from the traces, and how to turn failure on
the whole simplex into coefficient inequalities.

\par\noindent\textbf{Step 1. A certificate implies $c<c_n$.}
If $c\ge c_n$, take rows feasible at $c+1/i$ for $i$ large.
Since $\ab B\le0$, the real linear factors and conjugate
quadratic factors of $\det(I-yB)$ have nonnegative coefficients.
We divide the coefficients of the product by their sum to obtain
a point of $\Delta$.
Now $v=x_0 k$ by the determinant identity, and $S=(I-hB)^{-1}$
by rank-one inversion. Integrating the exponential bound for $B$ shows that $S$ is
nonexpanding in the corresponding norm, and
$\|E\|\le(1-hc)/(1-h(c+1/i))$. For each fixed word the upper
limit of $|\tr W|$ is therefore at most $n$. At any subsequential
limit in the simplex all \eqref{eq:tracetest} are nonnegative
by continuity. Evaluating the proposed sum at this point contradicts
strict negativity.

\par\noindent\textbf{Step 2. Recovering a price from the traces.}
Fix a step satisfying \eqref{eq:dualprice} and suppose some
point passes all the trace tests at this step. The real span of
all words, including the empty word, is an algebra containing $R_h$,
hence $R_h^{-1}$ by Cayley--Hamilton and therefore $J$. By
\eqref{eq:letters} it also contains $ev$. Evaluating
\eqref{eq:homog} at $y=1/d$ gives $v e_1\ne0$, since $P(1/d)>0$
and $\adj(I-yA)=y^{n-1}J^{n-1}$ there. Thus the columns $J^i e$
and rows $vJ^j$ for $0\le i,j<n$ each form a basis. Their outer products belong to the word span and form a basis
of the matrix algebra. In particular this span contains every
matrix unit. Expressing each unit
as a fixed linear combination of words and taking traces against
arbitrary words gives a uniform bound on every entry of every word.
The supremum of the Euclidean norm after applying all words is
therefore a norm in which $E,S$ are nonexpanding.

Let $A'=(R_h-I)/h$, $B'=(S-I)/h$. The exponential series in this norm
gives
\[
             \|\ee^{tA'}\|\le \ee^{tc/(1-hc)},\qquad
             \|\ee^{tB'}\|\le1 .
\]
The image of $A'-B'$ lies in the span of $R_h e$. The rational
function $z/(1-hz)$ has nonzero derivative at $d$, so $A'$ has a
single Jordan block at $d/(1-hd)$ with cyclic vector $R_h e$.
Explicitly $A'-dI/(1-hd)=J R_h/(1-hd)$, whose $(n-1)$st power
is nonzero on $R_h e$. After scaling both matrices by $1-hd$ and
using the Jordan chain of that vector, we obtain \eqref{eq:AB}
with feasible price $c(1-hd)/(1-hc)$. This contradicts
\eqref{eq:dualprice}. The argument used no inverse of $S$.

\par\noindent\textbf{Step 3. Coefficientwise negativity.}
If $c<c_n$, all sufficiently large $m$ satisfy \eqref{eq:dualprice}.
At each such step, the sets where a polynomial in
\eqref{eq:tracetest} is strictly negative cover $\Delta$ by Step~2.
We take a finite subcover and multiply the selected polynomials by
powers of $s=\sum x_i$ to equalize degrees. Write $H_i$ for the
resulting forms. Some $\eta>0$ satisfies
$\min_i H_i(x)\le-\eta$ throughout $\Delta$.
For each multi-index $\alpha$ with $|\alpha|=l$, choose an index
$i(\alpha)$ minimizing $H_i(\alpha/l)$. Put
\[
              G_l=\sum_{|\alpha|=l}\binom l\alpha
                                   x^\alpha H_{i(\alpha)}(x).
\]
On $\Delta$ this is a multinomial expectation. If $D$ is a common
Lipschitz constant for the forms, $G_l\le-\eta+D/\sqrt l$ because
the expected squared Euclidean deviation of the frequency vector
from $x$ is $(1-\sum x_j^2)/l$. Fix $l$ making $G_l$ strictly
negative.

The last step is the coefficient argument of P\'olya's theorem on
the simplex \cite[Section~1]{PR}. To see it here, write
$G_l=\sum_{|\beta|=a}g_\beta x^\beta$. The coefficient of $x^\alpha$ in $s^{b-a}G_l$, $|\alpha|=b\ge a$,
divided by $\binom b\alpha$, is
\[
           \sum_{|\beta|=a}g_\beta
                 \frac{\prod_j(\alpha_j)_{\beta_j}}{(b)_a}
                    =G_l(\alpha/b)+O(1/b),
\]
where the parentheses denote falling factorials. The error is
uniform by comparing highest-degree terms. For large $b$ every
coefficient is negative. All the multipliers used have nonnegative
integer coefficients. This gives the required certificate.
\end{proof}

Both the step and the degree may depend on the strict gap.
Enumeration of the step, word length and degree is sufficient.
\Thm{th:dual} does not imply that a single periodic product realizes
the threshold.

\subsection{Rational certificates on the other side}

For comparison, the strict upper bound has a short certificate
using a polyhedral norm. The two kinds of certificate together
give two-sided rational approximation at any fixed order.

\begin{cor}\label{cor:strict}
For $c\in\Q_{>0}$, we have $c>c_n$ if and only if some
$k\in\Q^{1\times n}$, $h\in\Q_{>0}$ and polytope $P=-P$ with rational
vertices and $0\in\operatorname{int}P$ satisfy
\[
             (I+hD_i)P\subset\operatorname{int}P\qquad(i=0,1),
       \qquad D_0=A-cI,\quad D_1=A-ek .
\]
In particular the sequence $(c_n)$ is computable uniformly in $n$.
\end{cor}
\begin{proof}
The inclusions can be tested on vertices by rational linear
inequalities. They imply $\|I+hD_i\|_P\le q<1$ for the norm with
unit ball $P$. Expanding $\exp(tD_i)$ in powers of $I+hD_i$ gives
the common strict rate $(1-q)/h$, hence $c>c_n$.

Conversely, take the strict margin at $c$ from \eqref{eq:slack}
and its norm $N$. As $h\downarrow0$,
\[
        \|I+hD_i\|_N\le\ee^{-\delta h}+O(h^2)<1 .
\]
Fix a sufficiently small rational $h$. Strictness persists under
rational approximation of $k$ and of the unit ball $B_N$. Indeed
a finite symmetric set of rational points in $B_N$ can be chosen
as an $\eta$-net in $N$ of $B_N$ for each $\eta>0$, by first
shrinking the ball slightly. Its convex hull $P$ contains
$(1-\eta)B_N$, by evaluating supporting functionals of dual norm
one. The loss in the operator bound is at most the factor
$(1-\eta)^{-1}$.

We interleave this search and the one in \Thm{th:dual} to find
rational brackets of arbitrarily small prescribed length, starting
from $0<c_n\le1$. Both searches succeed for strict brackets
around $c_n$. Neither search needs to terminate on equality.
\end{proof}

\section{A uniform upper bound by orthogonal compression}
\label{app:compression}

To prove the constructive half of \Thm{th:numbers} it suffices by
\Lem{lem:compression} to verify a Euclidean inequality. We reduce
it to positivity of a polynomial on a rectangle and give all
subdivisions for the finite calculation.

\subsection{A scalar majorant with polynomial coefficients}

Let $A=A^\circ$ and $w$ be as in \eqref{eq:triangular}. We use
the projection $P=I-ww\T$ of \sect{sec:compression}. Write
\[
     d=1/n,\qquad v=d^2,\qquad c(v)=6035213/10^7+11v/100 .
\]
For $f_t=P\ee^{tA\T}w$ put
\begin{equation}\label{eq:Z}
       Z(s)=P\ee^{sA\T}P\ee^{sA}P-P
                 =2\int_0^s f_t f_t\T\dd t-f_s f_s\T .
\end{equation}
The identity follows by differentiating $\ee^{tA\T}\ee^{tA}$
and using $A+A\T=2ww\T$. Since $Z$ is symmetric and the square of
the norm in \eqref{eq:compress} is the largest eigenvalue of $P+Z$,
it suffices to show
\begin{equation}\label{eq:Ztarget}
     \tr(Z(s)^2)=\sum_{k\ge2} S_k(v)\frac{s^k}{k!}
                            \le(\ee^{2c(v)s}-1)^2\qquad(s\ge0).
\end{equation}

To bound the degrees of $S_k$ let $p_i=w\T A^i w$ and
$q_{ij}=w\T A^i(A\T)^j w$. By $A-2ww\T=-A\T$ and the rank-one
determinant identity,
\[
        1+2\sum_{i\ge0}p_i x^{i+1}
                      =\left(\frac{1+dx}{1-dx}\right)^n .
\]
Differentiating and using $A=2ww\T-A\T$ yields
\begin{align}
 p_0=p_1&=1,\qquad (i+1)p_i=2p_{i-1}+(i-1)v p_{i-2}
                                  &&(i\ge2),\label{eq:pr}\\
 q_{0j}&=p_j,\qquad q_{i+1,j}=2p_i p_j-q_{i,j+1}
                                  &&(i,j\ge0).\label{eq:qr}
\end{align}
Thus $\deg q_{ij}\le\lfloor(i+j)/2\rfloor$. The coefficient of
$t^i u^j/(i!j!)$ in $\langle f_t,f_u\rangle$ is $q_{ij}-p_i p_j$.
We square this series and apply
$g\mapsto 2\int_0^s g(t)\dd t-g(s)$ in each variable. By
\eqref{eq:Z} the result is $\tr(Z(s)^2)$. In particular
$\deg S_k\le\lfloor k/2\rfloor$.

\subsection{The tail and the finite rational calculation}\label{sec:uniformupper}

Let $n\ge5$, $R=7/2$ and $C=(17/3)^5$. The inverse $(I-RA)^{-1}$
has nonnegative entries. Its largest row and column sums both equal
\[
       \frac{(1+Rd)^{n-1}}{(1-Rd)^n}
            \le\left(\frac{1+R/n}{1-R/n}\right)^n\le C.
\]
Indeed consecutive row sums have ratio $(1+Rd)/(1-Rd)$ by forward
substitution, and the column sums are in reverse order. For the
last bound expand the logarithm of the middle expression in powers
of $1/n^2$ with positive coefficients. Since the inverse is a sum of
nonnegative powers, $\|A^i\|_2\le CR^{-i}$. The absolute series of
$\langle f_t,f_u\rangle^2$ is therefore dominated coefficientwise
by $C^4\exp(2(t+u)/R)$. Replacing each subtraction by addition in
the two functionals gives
\[
                 |S_k(v)|\le C^4(4/R)^k(1+2k)^2 .
\]
Indeed, each integral of $\exp(2t/R)$ is bounded coefficientwise
by $s\exp(2s/R)$. Squaring $(1+2s)\exp(2s/R)$ and using $4/R>1$
gives the stated bound. At $k=73$ this bound is less than $(12/5)^k/2$
and the ratio of successive bounds is less than $12/5$ and
decreasing. Hence for all $k\ge73$,
$|S_k(v)|<(4c(v))^k-2(2c(v))^k$.

For the remaining terms put
$B_k(v)=(4c(v))^k-2(2c(v))^k-S_k(v)$. The finite assertion is
\begin{equation}\label{eq:bern}
        \sum_{k=2}^{72}B_k(v)\frac{s^{k-2}}{k!}>0
                         \qquad(0\le v\le1/25,\ s\ge0).
\end{equation}
The following are the exact operations used in \texttt{checks/bound.py}.
The degree bound permits interpolation of all $S_k$ from $37$ values
at $v=1/n^2$, $1\le n\le37$. These small integer dimensions are used
only for coefficient recovery. With $T=nA$, $R_0=nP$, set
\[
  D_0=R_0,\qquad D_{i+1}=T\T D_i+D_iT,\qquad
  Z^{(i)}(0)=R_0D_iR_0/n^{i+3}\quad(i\ge1).
\]
The last equality follows by differentiating \eqref{eq:Z}.
Taking the trace of the differentiated square gives the samples.
A second computation in \texttt{checks/gram.py} uses
\eqref{eq:pr}--\eqref{eq:qr} as polynomial recurrences and agrees
coefficient by coefficient.

In \eqref{eq:bern} we substitute $v=x/(25(1+x))$, multiply by
$(1+x)^{72}$ and take the coefficient of $x^j$. In each resulting
row we set $s=6y/(1-y)$ and multiply by $(1-y)^{70}$.
For $0\le i\le70$ the degree-$70$ Bernstein coefficients of row
$j$ are
\begin{equation}\label{eq:bernrow}
       \frac{6^i}{\binom{70}i(i+2)!}
          \sum_{l=0}^j [v^l]B_{i+2}(v)
                       \binom{72-l}{j-l}25^{-l}.
\end{equation}
The table specifies a subdivision of $[0,1]$ for each row.
On every subinterval of that subdivision all the Bernstein
coefficients are strictly positive. A bit selects
the left ($0$) or right ($1$) half of the current interval. For
each split form successive rows of adjacent arithmetic means
until one entry remains. The left edge from top to bottom and
right edge from bottom to top give the two child lists by the
binomial formula.

\begin{center}
\begin{tabular}{rl}
\toprule
$j$ & Binary paths to the subintervals\\
\midrule
$0$ & \texttt{0 1000000 10000010 100000110 100000111 100001 10001 1001 101 11}\\
$1$--$3$ & \texttt{0 100000 100001 10001 1001 101 11}\\
$4$--$11$ & \texttt{0 10000 10001 1001 101 11}\\
$12$--$72$ & \texttt{0 1000 1001 101 11}\\
\bottomrule
\end{tabular}
\end{center}

The strict signs on all $384$ subintervals of the $73$ rows were
verified by integer arithmetic after clearing positive denominators.
Positivity of the last row includes $v=1/25$ by taking the leading
coefficient in $x$. This proves \eqref{eq:bern}, hence
\eqref{eq:Ztarget}. Applying \Lem{lem:compression} yields
$c_n\le c(1/n^2)$ for all $n\ge5$.

\subsection{Coarser comparisons in dimensions three and four}

To prove \eqref{eq:doubling} without
computing either small threshold, we also use
\begin{equation}\label{eq:compresssmall}
                   c_3\le 0.62,\qquad c_4\le0.611 .
\end{equation}
With $R=5/2$, the maximum row sum and the maximum column sum of
$(I-RA)^{-1}$ both equal $(1+R/n)^{n-1}/(1-R/n)^n$ and are at most
$C=11^3$ for $n=3,4$. Now $C^4(4/R)^k(1+2k)^2<(4\cdot0.611)^k/2$
at $k=97$, and the ratio of successive bounds is already less
than $4\cdot0.611$. With $T=nA$ and $R_0=nP$, we compute $S_k$ through $k=96$
from $D_0=R_0$ and $D_{i+1}=T\T D_i+D_iT$ as in
\sect{sec:uniformupper}. For each indicated price $c$, after
$s=6y/(1-y)$ the degree-$94$ Bernstein coefficients to test are
\[
  \frac{6^i\big((4c)^{i+2}-2(2c)^{i+2}-S_{i+2}(1/n^2)\big)}
       {\binom{94}i(i+2)!}\qquad(0\le i\le94).
\]
They are strictly positive after subdivision along the paths
\texttt{0 1} for $n=3$ and \texttt{0 10 11} for $n=4$.
These are the two univariate tests in \texttt{checks/small\_bounds.py}.

\section{A lower bound from repeated resolvents}\label{app:det}

We prove the lower bound $c_n\ge1689/5000$ for $n\ge7$.
A product of $h$ identical full-transmission resolvents and one
interruption gives a determinant inequality of order $h$, independent
of $n$. Two such inequalities suffice at $n=7$. At $n=8$ we also
prove the sharper bound needed for \eqref{eq:doubling}. For the
uniform estimate over $n\ge8$, we bound the entries of eleven small
matrices by subdividing a single rectangle in two variables.
All signs in this appendix can be verified by rational arithmetic.

Suppose to the contrary that $c_n<c=1689/5000$. Fix a row $k$
and a norm satisfying \eqref{eq:feasible} at $c$, with
$A=J+dI$, $d=1/n$, $B=A-ek$. Write
\begin{equation}\label{eq:PolyP}
 \begin{aligned}
 P(y)&=\det(I-yB)=\prod_\nu(1+a_\nu y+b_\nu y^2),\qquad
                                     a_\nu,b_\nu\ge0,\\
 F(y)&=\frac{P(y)}{(1-dy)^n}
      =1+y k(I-yA)^{-1}e=\sum_{j\ge0}f_j y^j .
 \end{aligned}
\end{equation}
Indeed $\ab B\le0$, so the real linear and conjugate quadratic
factors have these signs, with $b_\nu=0$ allowed. In particular
$f_j=kA^{j-1}e$ for $j\ge1$.

\subsection{Reduction to a small determinant}

Take $h\ge1$ integral, $0<r<n$, $t>0$, $L>\ee^{ct}$, and put
\[
          M=I-rA,\qquad M_B=I-rB,\qquad E=\ee^{tA}/L .
\]
We have $\|M_B^{-1}\|\le1$ by resolvent integration and $\|E\|<1$.
Thus $\det(M_B^h+E)>0$, since $\det M_B>0$ and
$I+\theta M_B^{-h}E$ is invertible for $0\le\theta\le1$.
Also $\det(M^h+E)>0$ by the spectrum of $A$. To evaluate the
ratio define, for $0\le l\le2h-2$,
\begin{equation}\label{eq:gsmall}
       g_l(z)=r\left(\frac{(1-rz)^l}{(1-rz)^h+\ee^{tz}/L}
                   -\ind_{l\ge h}(1-rz)^{l-h}\right).
\end{equation}
The subtracted term is taken to be zero if $l<h$.

\begin{lemma}\label{lem:det}
The $h\times h$ matrix $U$ with entries
$U_{ij}=\ind_{i=j}+k g_{h-1+j-i}(A)e$ satisfies
\begin{equation}\label{eq:smallU}
       \det U=\frac{\det(M_B^h+E)}{\det(M^h+E)}>0 .
\end{equation}
\end{lemma}
\begin{proof}
On $h$ columns $x_1,\ldots,x_h$ define the map
$\mathcal T_M$ with outputs $v_j=Mx_j-x_{j-1}$ and $x_0=-E x_h$.
Backward elimination gives
\[
         x_i=M^{h-i}(M^h+E)^{-1}\sum_{j=1}^h M^{j-1}v_j
                             -\sum_{j>i}M^{j-i-1}v_j .
\]
Eliminating the first $h-1$ columns by the equations with $j>1$
leaves the coefficient $M^h+E$. The sign introduced by elimination is independent of $E$ and is
positive, as we see by taking $E=0$. This calculation also applies to $M_B$
without any commutation assumption on $M_B,E$.
The difference $\mathcal T_{M_B}-\mathcal T_M$ adds $re k x_j$
to each output. The determinant identity $\det(I+XY)=\det(I+YX)$
reduces the ratio to the map with entries $\ind_{i=j}$ plus the
response $k x_i$ to the input $v_j=r e$, other inputs zero.
Since $M$ commutes with $E$, these entries agree with those
of $U$ by \eqref{eq:gsmall}.
\end{proof}

\subsection{Individual estimates in orders seven and eight}

The sign in \eqref{eq:smallU} can be tested simultaneously for
all coefficients of $P$ in a fixed dimension. The size of this
calculation depends on the degree in those coefficients.

\paragraph{Order seven.}

At $d=1/7$ we use \eqref{eq:smallU} twice, with $L=q'\ee^{dt}$ and
\[
       (h,r,t,q')=(1,3.7,15,18.62),\qquad(2,1.2,10,7.025).
\]
In both cases $q'>\ee^{(c-d)t}$ by the degree-$29$ exponential
sum plus a geometric bound on its tail. Denote the determinants
by $D_1,D_2$. Let $P_i=[y^i]P(y)$, with $P_0=1$. By
\eqref{eq:PolyP},
\[
       1+k(wI-A)^{-1}e
                =\frac{\sum_{i=0}^7 P_i w^{7-i}}{(w-d)^7}.
\]
Multiplying by $g_l(w)$ and taking residues at $d$ expresses
$k g_l(A)e$ as a linear form in the $P_i$ with coefficients
\[
                         [z^6](d+z)^{7-i}g_l(d+z).
\]
This also follows by expanding the resolvent of the Jordan block.
All these numbers are rational, since the exponential term in the
denominator becomes $\ee^{tz}/q'$. Multiply the identity term in
$U$ by $P_0$ to homogenize. Then
\begin{equation}\label{eq:seven}
        D_2+\frac{37}{1000}P(5/2)D_1
                           =\sum_{i,j=0}^7 b_{ij}P_iP_j,\qquad b_{ij}=b_{ji}.
\end{equation}
The $36$ upper triangular coefficients obtained by degree-six
series division and symmetrization satisfy
$\max b_{ij}=b_{00}<-0.056$. The exact calculation in
\texttt{checks/seven.py} also evaluates the original two
seven-dimensional determinant ratios at the $36$ interpolation
nodes $(P_1,\ldots,P_7)\in\{p\in\mathbb Z_{\ge0}^{7}:\norm p_1\le2\}$.
These determine
the quadratic polynomial by first and second differences and give
the same coefficients. Since $P_i\ge0$ and $P_0=1$,
\eqref{eq:seven} contradicts \Lem{lem:det}.

\paragraph{Order eight.}
Here we prove
\begin{equation}\label{eq:eight}
                          c_8\ge17/50 .
\end{equation}
If $c_8<17/50$, a feasible pair exists at price $17/50$.
For this pair we use $d=1/8$ and $L=q'\ee^{dt}$ in \Lem{lem:det}. The following
array gives the five tests and their positive weights.
\[
\begin{array}{c|rrrrr}
  j & h_j & r & t & q' & \omega_j\\
  \hline
  1&1&1.9&12&13.198&8\\
  2&1&3.5&15&25.154&3\\
  3&2&1.15&10&8.585&20\\
  4&4&0.625&19&59.442&31\\
  5&4&0.725&8&5.585&85
\end{array}
\]
In each test $x=(17/50-d)t$ satisfies
$\sum_{i=0}^{29}x^i/i!+x^{30}/(30!(1-x/31))<q'$.
Let $D_j$ now denote the determinant ratio for test $j$.
The feedback entries $k_{l+1}$, $0\le l\le7$, are
\[
      k_{l+1}=[z^l]\sum_{i=0}^8 P_i (d+z)^{8-i}
\]
by the characteristic polynomial in companion form. They are
affine in $p=(P_1,\ldots,P_8)$ with $P_0=1$. It follows from
\eqref{eq:smallU} that $D_j$ has degree at most $h_j$ in $p$.
Thus the polynomial
\[
              G(p)=\sum_{j=1}^5 \omega_j P(12/5)^{4-h_j}D_j
\]
has degree at most four, and must be positive at a feasible row.

All $495=\binom{12}{4}$ coefficients of $G$ in the ordinary monomial
basis are less than $-4$. For the exact test, evaluate the original
eight-dimensional ratios \eqref{eq:smallU} at each nonnegative integer
vector $p$ with $|p|_1\le4$. Here $E=\ee^{tJ}/q'$ is rational.
The determinant identity is algebraic at all evaluation points,
irrespective of feasibility. The multivariate Newton formula is
\[
 G(p)=\sum_{|\alpha|_1\le4}
     \left(\sum_{0\le b\le\alpha}
        (-1)^{|\alpha-b|_1}\binom{\alpha}{b}G(b)\right)
                     \prod_{l=1}^8\binom{p_l}{\alpha_l} ,
\]
where the inner binomial is a product over coordinates. It follows
by taking forward differences in the binomial basis. Expanding those
products and checking the signs gives the stated bound in
\texttt{checks/small\_bounds.py}. As a check, \texttt{checks/identities.py}
expands the reduced determinants of orders $1,2,4$ in the rational
polynomial ring. It evaluates \eqref{eq:gsmall} directly at the
Jordan block, using a finite geometric series for the inverse
after dividing by the diagonal entry. All $495$ coefficients agree.
Since every $P_i$ is nonnegative for a feasible row, this proves
\eqref{eq:eight}.

\subsection{Two parameters for all orders from eight onward}\label{sec:all8}

We return to the price $c=1689/5000$ and take $n\ge8$ for the
rest of this appendix. To avoid interpolation in $n$ variables, we factor out the
exponential contribution in \eqref{eq:PolyP} and write
\[
   F(y)=\ee^y Q(y),\qquad
   Q(y)=\sum_{i\ge0}Q_i y^i
       =P(y)\exp\!\left(\sum_{j\ge2}d^{j-1}y^j/j\right),\qquad
   p=Q_1,\quad q=Q_2 .
\]
Here $q$ is local to this calculation. All coefficients are
nonnegative, $Q_0=1$, $p=\sum a_\nu$, $q\ge\sum b_\nu+d/2$.
Differentiation of the product in \eqref{eq:PolyP} gives
$P'\le(p+2y\sum b_\nu)P$ coefficientwise. Consequently, with
$d_0=\min(2q,1/8)\ge d$,
\begin{equation}\label{eq:recQ}
       i Q_i\le p Q_{i-1}+2q Q_{i-2}
                    +\sum_{j=3}^i d_0^{j-1}Q_{i-j}\qquad(i\ge3).
\end{equation}

\paragraph{A complex evaluation.}
Put $\Sigma=1/F$ and $M_0=1+1/(1-c)$. Since $c<1$, we may use the resolvent transformation of
\sect{sec:compact} at step one. The difference of the two resolvents has norm at most
$M_0$, and the transformed full-transmission semigroup is
nonexpanding. As in \eqref{eq:quotient}, for $\real y>1$,
\[
         |\Sigma(y)/\Sigma(1)|
                     \le1+M_0 |y-1|^2/\real(y-1).
\]
On $\real y=3/2$ the right side equals $2M_0|y-3/2+\delta|^2$,
where $\delta=(1/4+1/(2M_0))^{1/2}<0.7$. Divide the quotient
by $2M_0(y-3/2+\delta)^2$ and by $((y-n)/(y+n-3))^n$.
As in \Lem{lem:remove}, the resulting bounded rational function has
modulus at most one in $\real y\ge3/2$. Hence
\begin{equation}\label{eq:complexP}
           |P(y)|\ge\frac{P(1)|1+(y-3)d|^n}
                    {(1-d)^n\,2M_0|y-3/2+\delta|^2}.
\end{equation}

At $y=16+10\ii$ we have
$2M_0(15.2^2+100)<\ee^{7.42}$ and $y^2=156+320\ii$.
For $b\ge0$,
\[
        |1+b y^2|^2=1+312b+356^2 b^2\le\ee^{392b}.
\]
Indeed subtracting the left side from the cubic Taylor sum and
dividing by $b$ gives a quadratic with positive leading coefficient
and negative discriminant. Thus $|1+a y+b y^2|\le\ee^{196b+19a}$
for $a,b\ge0$. By \eqref{eq:complexP}, $P(1)\ge1$ and
$-n\log(1-d)\ge1$,
\begin{equation}\label{eq:growth}
   19p+196q\ge \frac{\log(1+26d+269d^2)}{2d}-6.42+98d\ge6.58 .
\end{equation}
The derivative of $\log(1+26d+269d^2)-26d+196d^2$ has
numerator $254d+3198d^2+105448d^3$ over $1+26d+269d^2$.

\paragraph{Seven rank-one tests.}
For $0<r<1/c$ put $R=(I-rA)^{-1}$, $S=(I-rB)^{-1}$.
Then $R-S=r R e k R/F(r)$. The absolute trace of a rank-one matrix
is at most its operator norm, so for $x\ge0$,
\begin{align}
 \frac{\sum_{l\ge0}f_l r^l T(l)}{F(r)}
       &=\tr((R-S)\ee^{rxA})\le(1+1/(1-rc))\ee^{rcx},
       & T(l)&=\sum_{j=0}^{l-1}(l-j)x^j/j! .\label{eq:rank}
\end{align}
To obtain the equality, expand $r k R^2\ee^{rxA} e$ and use
$f_l=k A^{l-1}e$ for $l\ge1$. The series converge because $rd<1$.
We use the following seven parameter pairs.
\[
   (r,x)=(0.7,8),(0.85,7.5),(1,6),(1.25,6),(1.5,6),(1.75,6),(2,6).
\]
For $0\le z\le50$ we bound $\ee^z$ above by
\[
 E^+(z)=\sum_{j=0}^{159}\frac{z^j}{j!}
            +\frac{z^{160}}{160!(1-z/161)} .
\]
The second term bounds the tail by a geometric series. For each
pair we use the rational numbers
\[
 K=\left(1+\frac1{1-rc}\right)E^+(rcx),\qquad
 V_i=\frac1{E^+(r)}\sum_{j=0}^{34}\frac{r^j}{j!}T(i+j)
                 \quad(i\ge0).
\]
Thus $K$ bounds the right side of \eqref{eq:rank} from above.
On multiplying \eqref{eq:rank} by $F(r)\ee^{-r}$ and expanding
$F=\ee^y Q$, the coefficient of $r^iQ_i$ on the left is
$\ee^{-r}\sum_{j\ge0}r^j T(i+j)/j!$. Truncating the nonnegative
numerator and replacing its denominator $\ee^r$ by $E^+(r)$
gives the lower bound $V_i$. Since all $Q_i\ge0$, we obtain
$\sum_i r^i(V_i-K)Q_i\le0$.
In every test $V_0<K<V_3$ and the $V_i$ increase. Moving the
constant term to the right, dropping the positive coefficients
beyond $i=10$, dividing by $K-V_0$ and rounding down yield
\begin{equation}\label{eq:rankineq}
        \sum_{i=1}^{10}c_i Q_i\le1,\qquad
        c_i=S_0^{-1}\left\lfloor
           S_0\,\frac{r^i(V_i-K)}{K-V_0}\right\rfloor ,
                  \qquad S_0=10^{44}.
\end{equation}
The coefficients are positive for $i\ge3$. In the first test
$c_1>1/5$, $c_2>7/5$, so $p+7q\le5$. In the third
$c_1>0$, $c_2>8/3$. The search therefore starts with
$0\le p\le5,\ 0\le q\le3/8$.

\subsection{Uniform Taylor bounds and the finite subdivision}\label{sec:sub8}

We use the parameters of Table~\ref{tab:det} in \eqref{eq:gsmall}.
Here $L$ is $E^+(ct)$ rounded upward to a multiple of $10^{-5}$.
On $|z|\le1/5$ each row satisfies
\[
      b=(1-r/5)^h-\ee^{t/5}/L>0,\qquad
      |g_l(z)|\le r(1+r/5)^{2h-2}(1+1/b)<200 .
\]
The bounds follow by rational comparison using $E^+(t/5)$.
\begin{table}[htbp]
\centering
\begin{tabular}{rrrrr}
\toprule
Test & $h$ & $r$ & $t$ & $L$\\
\midrule
1 & 4 & 0.31 & 6.3 & 8.39923\\
2 & 3 & 0.65 & 8 & 14.91549\\
3 & 5 & 0.50 & 9 & 20.90943\\
4 & 3 & 0.70 & 9 & 20.90943\\
5 & 6 & 0.22 & 6.5 & 8.98629\\
6 & 8 & 0.22 & 6.5 & 8.98629\\
7 & 11 & 0.16 & 6.5 & 8.98629\\
8 & 12 & 0.26 & 8 & 14.91549\\
9 & 14 & 0.13 & 6.5 & 8.98629\\
10 & 14 & 0.23 & 8.3 & 16.50627\\
11 & 8 & 0.34 & 9 & 20.90943\\
\bottomrule
\end{tabular}
\caption{Parameters for the determinants in \eqref{eq:smallU}.}
\label{tab:det}
\end{table}

Since $d\le1/8$, the series for $g_l(A)$ converges. This follows,
for example, by expanding the finitely many derivatives at $d$
for a Jordan block. Put $N=280$. We approximate $k g_l(A)e$ by
\begin{equation}\label{eq:convolution}
        \sum_{j=1}^{N}[z^{j-1}]g_l(z)\,f_j,\qquad
                       f_j=\sum_{i=0}^j Q_i/(j-i)! .
\end{equation}
Since $P(7)\le\exp(7p+49q)\le\ee^{35}$ and $-\log(1-7d)/d$
is increasing, $F(7)\le B_0=8^8\ee^{35}$. The absolute tail in
\eqref{eq:convolution} is at most $200 B_0(5/7)^N<10^{-14}$ by
Cauchy's estimate and nonnegativity of the $f_j$.
Write the entries as
\begin{equation}\label{eq:matrixX}
         U=\sum_{i=0}^N X_i U_i+\mathcal E,\qquad
         X_i=5^i Q_i,\qquad |\mathcal E_{jk}|\le10^{-12}.
\end{equation}
Here $U_0$ includes the identity, and $U_i$ uses the coefficient
of $Q_i$ from \eqref{eq:convolution} divided by $5^i$, with the
rounding convention below.

\paragraph{Integer arithmetic.}
In \texttt{checks/resolvent.py} write $L=u/v$ and substitute
$100z$ into \eqref{eq:gsmall}. For
$D(z)=u(1-100rz)^h+v\ee^{100tz}$, the integers
$I_j=(u+v)^{j+1}(1/D)^{(j)}(0)$ satisfy
\[
   I_0=1,\qquad
   I_j=-\sum_{i=1}^j\binom ji D^{(i)}(0)(u+v)^{i-1}I_{j-i}.
\]
Successive multiplication by $1-100rz$ gives all numerators.
After undoing the substitution we round the coefficients of the
fraction and the subtracted polynomial down separately to multiples
of $1/S_0$. The absolute error per coefficient is at most $2/S_0$.
For the convolution we use $N!$ as a common denominator and round
each scaled matrix entry down once more.
The error per entry of $U_i$ is at most $(2\ee+1)/S_0$ by
summing the reciprocal factorials. Since
$\sum_{i=0}^N X_i\le Q(5)\le B_0$, the resulting error is
less than $10^{-13}$, included in \eqref{eq:matrixX}.

\paragraph{Bounding a box.}
We discard a closed $(p,q)$ box if it strictly violates
\eqref{eq:growth} or \eqref{eq:rankineq}. To test the latter,
we minimize $c_1p+c_2q$ over the box using the signs of the
coefficients. If the minimum is at most one, the remaining slack
divided by $c_i>0$ bounds $Q_i$ for $3\le i\le10$. We also apply
\eqref{eq:recQ} in ascending order, using upper endpoints and
rounding upward to multiples of $1/S_0$ for $X_i$. When both
bounds are available we take the smaller one. The last sum in \eqref{eq:recQ} multiplied by $5^i$
is obtained from
\[
     J_2=0,\qquad J_i=5d_0 J_{i-1}+125 d_0^2 X_{i-3}.
\]
Use $X_0=1$, the scaled box for $X_1,X_2$, and zero as lower
bound for $i\ge3$. Denote midpoints, half widths and upper endpoints
by $x_i,\eta_i,\overline X_i$.

For each test let
\[
   W=\sum_{i=0}^{35}x_i U_i,\qquad
   e_0=10^{-12}+\sum_{i=36}^N \overline X_i\max_{j,k}|(U_i)_{jk}|.
\]
Check $\det W<0$ by exact elimination or the characteristic polynomial
recursion. Write $B'=W^{-1}$. A sufficient condition for the strict
inequality $\|B'(U-W)\|_\infty<1$ is that for every row $j$,
\begin{equation}\label{eq:leftcheck}
    \sum_{i=0}^{35}\eta_i\sum_k|(B'U_i)_{jk}|
                  + h e_0\sum_k|B'_{jk}|<1 .
\end{equation}
For right multiplication use $U_i B'$ in the sum and
$e_0\sum_{l,k}|B'_{lk}|$ in the last term. Either condition gives
invertibility on the line segment from $W$ to $U$, so $\det U<0$
contrary to \eqref{eq:smallU}.

\paragraph{Coverage.}
We bisect the $p$ interval if its width exceeds eight times the
width of the $q$ interval. Otherwise we split along $q$.
In either case both children are closed. In
\texttt{certificates/tree.txt} a binary path specifies a box, with
$0$ for the lower half. The witness \texttt{growth} records a violation of
\eqref{eq:growth} and \texttt{rank} a violation of
\eqref{eq:rankineq}. A determinant witness gives the number in
Table~\ref{tab:det} followed by
\texttt{L} or \texttt{R} for the multiplication side.
The integer checker reconstructs the tree and checks both children
of every split. The $898$ leaves have maximum depth $18$.
There are $18$ exclusions by \eqref{eq:growth}, one by
\eqref{eq:rankineq} and $879$ by negative determinants. The largest
certified row bound in \eqref{eq:leftcheck} or its right version is
at most $0.99999842$. With \verb|--regenerate|, \texttt{reproduce.py}
also rebuilds the tree from the root by trying the tests in order
and compares it byte for byte with \texttt{certificates/tree.txt}. A second program, \texttt{checks/cross\_resolvent.py},
recomputes \eqref{eq:convolution} with real balls by reversing
the series coefficients of $g_l(z/5)$ and multiplying by
$\ee^{5z}$. It checks the same cover using all $281$ coefficient
matrices in each perturbation estimate. Thus the common norm
assumption fails for every $n\ge8$, completing the lower bound.

\section{A uniform separation from dimension four}\label{app:support}

For $n\ge5$ the last five coordinates alone give an obstruction
in the normalization of \eqref{eq:paid}. We use the support function
of a projection of the unit ball, so the argument allows dependence
of the feedback on every earlier coordinate.

\subsection{Transport of supporting directions}

Assume there is a common nonexpanding norm for
$J_n-aI,J_n-e_n k+I$ with $a\ge0$. Let $C$ be the projection of
its unit ball onto the last five coordinates. For a row $w$ put
$H(w)=\max_{X\in C} wX$, and choose a maximizer $X_w$.
Rescale the ball so that $H(w_0)=1$, where $w_0=(1,0,0,0,0)$.
Writing $J=J_5$, we have
\begin{equation}\label{eq:fivebasic}
   w(I+J)X_w\le0\quad((w)_5=0),\qquad
   |w\ee^{tJ}X|\le \ee^{at}H(w)\quad(t\ge0,\ X\in C).
\end{equation}
For the first inequality we lift $X_w$ to the unit ball and take
the right derivative along the full-transmission flow.
The last component of the supporting row is zero, so the feedback
term vanishes. The other flow projects exactly to
$\ee^{t(J-aI)}$ and the ball is symmetric.

Take $w=(1,A,B,C_0,0)$ and $h>0$. Define
\begin{align*}
  P(x)&=C_0 x+B x^2/2+A x^3/6+x^4/24,\\
  D(x)&=B+Ax+x^2/2+(A+x)h/3+h^2/12,\qquad
  q(x)=D(x)-\sqrt{D(x)^2-2P(x)} .
\end{align*}
We use this path on $[0,x_0]$ only when
\begin{equation}\label{eq:fivepoly}
   D>0,\quad D^2-2P>0,\quad D'\ge0,\quad
       2DD'P'-(P')^2-2P(D')^2\ge0
\end{equation}
throughout. Then $q(0)=0$ and $q'\ge0$ because
$D'\sqrt{D^2-2P}\ge |DD'-P'|$. Define
\begin{align}
 W(x)&=w\exp\!\left(xJ-\frac{2q(x)}{h^2}(\ee^{hJ}-I-hJ)\right)
       \notag\\
     &=(1,A+x,B+Ax+x^2/2-q,P'-qD',0).
                                      \label{eq:fivepath}
\end{align}
Expansion using $J^5=0$ gives last entry $P-Dq+q^2/2=0$.
The function $\log H(W(x))$ is Lipschitz on the interval since
$W$ never vanishes and $H$ is a norm. At each differentiability
point its derivative is $W' X_W/H(W)$ for any maximizer, by
taking the two one-sided differences with that same maximizer.
In \eqref{eq:fivepath} the matrices commute, and the coefficient
of $J$ in the differentiated exponent is $1+2q'/h$ when the term
$\ee^{hJ}$ is kept intact. Using both parts of \eqref{eq:fivebasic},
\[
       \frac{\dd}{\dd x}\log H(W(x))
              \le-1+\frac{2q'}{h^2}(\ee^{ah}+1-h).
\]
Write $X_i=X_{w_i}$ for each chosen direction $w_i$, and use
$W_i$ for the path starting at $w_i$. Integration followed by
an interruption gives
\begin{equation}\label{eq:fiverule}
 \sigma\exp\!\left(x-\frac{2q(x)}{h^2}(\ee^{ah}+1-h)-at\right)
              W_i(x)\ee^{tJ}X_j-w_i X_i\le0
                 \qquad(\sigma=\pm1,\ t\ge0).
\end{equation}
For $x=0$ this uses only the second bound in \eqref{eq:fivebasic},
with $W_i(0)=w_i$ and $q(0)=0$ by convention.

\subsection{A finite positive combination}\label{sec:tail5}

At $a=34/25$ the certificate uses $63$ rational rows and $255$
positive rational multipliers. The file \texttt{checks/four/tail.json} in the archive
described in \sect{sec:data} contains the array $[a,W,R]$.
The list $W[i]=w_i$ begins with $w_0$. Each entry of the second
list has the form $R[l]=[\text{rule},c_l]$ with $c_l>0$.
We read all decimals as exact rationals, including integral
indices written with a decimal point. The $59$ rules $(i)$ denote the first inequality
in \eqref{eq:fivebasic} for $X_i$. The other $196$ rules
$(i,x,h,t,j,\sigma)$ denote \eqref{eq:fiverule}. All indices start
at zero. We multiply each left side by its coefficient $c_l$ and add the
results, keeping a separate block of five coefficients for each
$X_i$. The test for a polynomial
$g=\sum_{j=0}^m g_j x^j$ in \eqref{eq:fivepoly} uses the signs of
the rational Bernstein coefficients
$\sum_{j\le l}g_j x_0^j\binom lj/\binom mj$ for $0\le l\le m$.
The zero polynomial is allowed only for weak signs.

For any supporting point all five coordinates have modulus less
than $1252$. Indeed use the second part of \eqref{eq:fivebasic}
with $w_0$ at $t=0,1/2,1,3/2,2$. The inverse of the matrix with
these five rows $\ee^{-at}w_0\ee^{tJ}$ has maximum absolute row
sum less than $1252$. For example, if $\ell_t$ is the Lagrange
cardinal polynomial of node $t$ on these five nodes, the inverse
entry in row $j+1$ and column $t$ is
$\ee^{at}j![u^j]\ell_t(u)$ for $0\le j\le4$.

The following interval operations suffice for the inverse and the
positive combination. In \texttt{checks/support\_exact.py} set
$G=10^{48}$. For $\sqrt{v}$ take consecutive multiples of $1/G$
starting with $\lfloor\sqrt{\lfloor G^2v\rfloor}\rfloor/G$.
To bound an exponential use monotonicity, reciprocals for negative
arguments and repeated halving down to $0\le u\le1$. Use the Taylor
sum through degree $48$ and add $u^{49}/(49!(1-u/50))$ for the upper
endpoint. Round outwards to multiples of $1/G$ before evaluating
exponentials, after the Taylor bounds and after each squaring or
reciprocal. Other interval operations are exact on rational endpoints.
A second evaluation in \texttt{checks/four/tail.py} uses $180$-bit
real balls.

The coefficient of $(X_0)_1$ exceeds $0.00055714$, and the sum of
absolute values of all other coefficients is less than $2\cdot10^{-14}$.
Since $(X_0)_1=1$ and the other coordinates have modulus less
than $1252$, the combination is strictly positive. This contradicts
the nonpositivity of each of its terms.
The strict inequalities on this finite set of coefficients and on
the inverse norm persist on a right neighborhood of $34/25$ by
continuity. The path tests \eqref{eq:fivepoly} are independent of
$a$. The neighborhood is therefore common to all $n\ge5$, proving
$\inf_{n\ge5}\gamma_n>34/59$ by \eqref{eq:paid}.

\section{Isolated systems for the exact thresholds in orders three and four}
\label{app:small}

We now prove the exact low-order part of \Thm{th:small}.
The systems defining the two numbers have the same form. Each
uses two products with a unit-modulus multiplier. The other
equations impose stationarity in their durations and cancellation
of the first variations with respect to three feedback parameters.
In order four the remaining parameter is constrained by a neutral
eigenvalue during full transmission.

\subsection{Two contact products}\label{sec:contact}

For the rest of the appendices we use the normalization
\begin{equation}\label{eq:lowpair}
  D_0(b)=J-bI,\qquad D_1=J-ek+I,\qquad
  M_k(b;s,t)=\ee^{sD_0(b)}\ee^{tD_1}.
\end{equation}
Here $b$ denotes the variable interruption weight, corresponding
to the normalized price $(1+b)/n$ in \eqref{eq:feasible}.
Thus $t$ is the duration of transmission and $s$ that of the
interruption following it. In each order let $\chi$ be the
characteristic polynomial of $J-ek$ before adding $I$.
The row $k$ consists of the coefficients of $\chi(z)-z^n$ in
ascending order.

\begin{definition}\label{def:nine}
For $n=3$ use parameters $\xi=(x,y,\epsilon)$ and signs
$(\sigma_1,\sigma_2)=(-1,1)$, with
\[
             \chi(z)=(z+1/\epsilon)(z^2+yz+x).
\]
For $n=4$ use $\xi=(u,w,h)$ and
$(\sigma_1,\sigma_2)=(-1,-1)$, with
\[
        \chi(z)=(z+1)((z+1+u)^2+w^2)(z+1/h).
\]
Put $F_i=\det(I-\sigma_i M_k(a;s_i,t_i))$. In the nine variables
$(\xi,a,s_1,t_1,s_2,t_2,\theta)$ take the system
\begin{equation}\label{eq:nine}
       F_1=F_2=0,\qquad
       \partial_{s_i}F_i=\partial_{t_i}F_i=0\ (i=1,2),\qquad
       \nabla_\xi(F_1+\theta F_2)=0 .
\end{equation}
Use the unique solution in the closed box with center given by
Table~\ref{tab:roots} and common coordinate radius $10^{-27}$ for
$n=3$, $10^{-8}$ for $n=4$. Denote the solution by a star, in
particular $a_*$ for its fourth coordinate and $k_*$ for its row.
The dependence on the dimension will be understood in these appendices.
\end{definition}

\begin{table}[htbp]
\centering
\begin{tabular}{cll}
\toprule
Coordinate & $n=3$ & $n=4$\\
\midrule
$\xi_1$ & 1.3699540467789203784818714362610 & 0.1074156428\\
$\xi_2$ & 2.1091019132479272038548626049296 & 0.8550995579\\
$\xi_3$ & 0.0013359908676662288576727591030000 & 0.01798511333\\
$a$ & 0.81412184433252259801165922360818 & 1.3583548285\\
$s_1$ & 2.2100899063987076835306263322440 & 1.4919867476\\
$t_1$ & 0.010527694614335426922552238719582 & 0.08441225116\\
$s_2$ & 2.5304680934863729731292534936268 & 1.8253117748\\
$t_2$ & 4.5936121123077081234855241406185 & 6.0620141717\\
$\theta$ & 0.71245376546683640228580672928269 & 0.43955239\\
\bottomrule
\end{tabular}
\caption{Rational centers specifying the two solutions of \eqref{eq:nine}.}
\label{tab:roots}
\end{table}

We describe the formulas for evaluating \eqref{eq:nine} and the
inclusions that justify the root specification. Both will also be
used in the global estimates.

\subsection{Coordinates and root isolation}

In order three put $H_0=1-\epsilon y+\epsilon^2 x$ and
$\omega^2=x-y^2/4$. On $H_0\ne0$ use the column basis
\begin{equation}\label{eq:T3}
 T_3=\begin{pmatrix}1&0&\epsilon^2\\0&1&-\epsilon\\-x&-y&1\end{pmatrix},
 \qquad B_2=\begin{pmatrix}0&1\\-x&-y\end{pmatrix},\qquad
          T_3^{-1}D_1T_3=\diag(B_2+I,1-1/\epsilon).
\end{equation}
In order four write $b(z)=(1,z,z^2,z^3)\T$, $r=-1-u+\ii w$.
Use
\begin{equation}\label{eq:T4}
  T_4=\big(b(-1),\real b(r),\imag b(r),(-h^3,h^2,-h,1)\T\big).
\end{equation}
With $R=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$
we have $T_4^{-1}D_1T_4=\diag(0,-uI+wR,1-1/h)$.
In either case write $N=T_n^{-1}JT_n$, $D=T_n^{-1}D_1T_n$,
$E(s)=\ee^{sN}$, $L(t)=\ee^{tD}$. Thus the product in this basis
is $\ee^{-as}E(s)L(t)$ at interruption weight $a$. The exponential $E(s)$ is
a polynomial of degree $n-1$.

In order three we evaluate both contact determinants by a scalar formula.
Let $C=\cos(\omega t)$, $S=\sin(\omega t)/\omega$ with entire
continuation in $\omega^2$, and
$z=\ee^{-as}$, $r_0=\ee^{(1-y/2)t}$, $f_0=\ee^{(1-1/\epsilon)t}$.
Define
\begin{align*}
 d_1&=(y-\epsilon x)s/H_0,& d_2&=xs^2/(2H_0),\\
 l_1&=(y^2/2-2x-\epsilon^2x^2+\epsilon xy/2)s/H_0,
 &l_2&=x(y-2\epsilon x)s^2/(4H_0).
\end{align*}
Then $F_\sigma(s,t)=\det(I-\sigma M_k(a;s,t))$ is given by
\begin{equation}\label{eq:F3}
 \begin{aligned}
   A_1&=r_0[(2-d_1-d_2)C+(l_1+l_2)S]+(1+d_1+d_2)f_0,\\
   A_2&=r_0 f_0[(2+d_1-d_2)C+(l_1-l_2)S]+(1-d_1+d_2)r_0^2,\\
   F_\sigma&=1-\sigma z A_1+z^2 A_2-\sigma z^3r_0^2 f_0 .
 \end{aligned}
\end{equation}
Indeed the first two quantities are the traces of $E(s)L(t)$ and
its adjugate, obtained by multiplying
$E(s)=I+sN+s^2N^2/2$ with the two blocks of $L(t)$, and
$\adj L(t)$ with $E(-s)$. The first block of $L(t)$ equals
$r_0(CI+S(B_2+yI/2))$. In order four we use directly
$\det(T_4+\ee^{-as}\ee^{sJ}T_4L(t))/\det T_4$.

\paragraph{Enclosed arithmetic.}
The low-order certificates use Arb real balls \cite{Arb} with
outward error bounds for all operations, including elementary
functions, matrix exponentials and linear solves. Each inequality
requires separation of the entire ball from the forbidden values.
The files in \texttt{checks/three} and \texttt{checks/four}
contain the two calculations. All decimal data used in the tests
are enclosed from decimal strings or exact rationals. Where machine
numbers are used to choose a split, every resulting closed box
is tested with enclosed arithmetic. No exponentially small factor
is discarded on the basis of its size.

For both roots take the vector $\mathcal E$ consisting of the
two determinants followed by the derivatives of $F_1+\theta F_2$
in $s_1,t_1,s_2,t_2,\xi_1,\xi_2,\xi_3$. The equations are
equivalent to \eqref{eq:nine} since $\theta>0$ on both boxes.
The two \texttt{base.py} programs propagate values, gradients and
Hessians by the product and chain rules. With $z_0$ the dyadic
midpoint after six approximate Newton steps and $C_0$ the dyadic
midpoint of the inverse Jacobian there, they check for the box $X$
\begin{equation}\label{eq:rootcheck}
 \begin{gathered}
   |\det C_0|>0,\qquad \|I-C_0\mathcal E'(X)\|_\infty<1,\\
 z_0-C_0\mathcal E(z_0)
       +(I-C_0\mathcal E'(X))(X-z_0)\subset\operatorname{int}X.
 \end{gathered}
\end{equation}
The norm here and in subsequent matrix interval tests with subscript
$\infty$ is the maximum absolute row sum. The checks at $240$ bits
apply to enclosures of the boxes of Table~\ref{tab:roots} and also
to inner boxes about $z_0$ with nominal radii $10^{-40}$ and
$10^{-38}$, respectively. The inner enclosures lie strictly inside
the specified rational boxes. Thus the map
$z\mapsto z-C_0\mathcal E(z)$ has exactly one fixed point there,
by contraction on the enclosing box and existence on the inner box.
The bounds on $a_* /(1+a_*)$ in \Thm{th:small} follow by interval
division.

\subsection{Why the two certificates suffice}\label{sec:bothcert}

The remaining task is to prove $a_n=a_*$. We use the following
two statements in each order.
\begin{prop}[Computer-assisted]\label{prop:onepulse}
If a real row $k$ satisfies
$\spr M_k(a_*;s,t)\le1$ for every $s,t>0$, then $k=k_*$.
\end{prop}
\begin{prop}[Computer-assisted]\label{prop:allpulse}
The two generators \eqref{eq:lowpair} at $b=a_*$ and $k=k_*$
have a common nonexpanding norm.
\end{prop}

Appendices~\ref{app:exclude3} and~\ref{app:exclude4} prove
\Prop{prop:onepulse}. Appendices~\ref{app:extreme}
through~\ref{app:blocks} prove \Prop{prop:allpulse}.

\begin{proof}[Conclusion of \Thm{th:small} from the two propositions]
Suppose a pair were strictly stable at an interruption weight
$0\le b<a_*$. Increasing the weight only decreases the modulus
of each multiplier for positive interruption time. Thus the row
would pass all single-product tests at $a_*$ and would equal $k_*$.
But at either specified contact its multiplier at the lower weight
has modulus $\ee^{(a_*-b)s_{i*}}>1$. Thus $a_n\ge a_*$.
Conversely a common nonexpanding norm at $a_*$ implies
$c_n\le(1+a_*)/n$ by the scaling in \eqref{eq:paid}. Strict margins
at every larger normalized price follow from \eqref{eq:slack}, including in
order four where $D_1$ for $k_*$ has eigenvalue zero. Thus
$a_n=a_*$, and \eqref{eq:threshold} applies with the original
quantifiers and includes finiteness at equality. The ordering follows
from \Prop{prop:planar}, $a_0<1/3$, the two isolated intervals,
and \app{app:support}.
\end{proof}

\section{Excluding the other rows in dimension three}\label{app:exclude3}

We prove \Prop{prop:onepulse} first for $n=3$. A trace inequality bounds
the remaining coefficients of the full-transmission polynomial
in terms of its quadratic coefficient. When that coefficient is
large, we isolate a real root and use its reciprocal after a shift.
The resulting bounded region covers arbitrarily large gains.

\subsection{A bounded coefficient region}

Fix $a=a_*$ and assume $\spr M_k(a_*;s,t)\le1$ for every $s,t>0$
as in \Prop{prop:onepulse}. By letting
$s\downarrow0$, all roots of the characteristic polynomial
$z^3+Uz^2+Vz+W$ of $D_1$ have nonpositive real parts. Grouping a
real root and the other two roots gives
$U,V,W\ge0$ and $W\le UV$.

Let $P$ be the lower triangular Pascal matrix with entries
$P_{ij}=\binom{i-1}{j-1}$ for $j\le i$. Multiplication by $P$
takes the monomial column at $z$ to the one at $z+1$. Thus $P D_1 P^{-1}=D_c$ is the companion
matrix with last row $(-W,-V,-U)$ and first rows those of $J$.
Indeed the top rows act by the shift by the binomial identity, and
the last row follows from the characteristic coefficients. Write
$O_s=\ee^{-as}P\ee^{sJ}P^{-1}$.

Every product $O_s\ee^{tD_c}$ has positive determinant, hence
at least one positive real eigenvalue in this odd dimension. Its
trace is at least $-2$. Averaging this scalar inequality gives
\[
   2+\tr\big(O_s(I-\tau D_c)^{-1}\big)
    =\int_0^\infty \ee^{-v}
         \big(2+\tr(O_s\ee^{\tau vD_c})\big)\dd v\ge0 .
\]
Multiplication by the positive determinant at $s=2.2$,
$\tau=0.15$ gives the necessary inequality
\begin{equation}\label{eq:affine3}
 B_0+B_1 U+B_2 V+B_3 W
 =2\det(I-0.15D_c)+\tr\!\big(O_{2.2}\adj(I-0.15D_c)\big)\ge0.
\end{equation}
All minors are affine since the parameters occur in only one row.
Evaluation at the origin and three unit vectors
gives coefficients of $(1,U,V,W)$ within $10^{-8}$ of
\[
             (2.292026841,\ 0.188497933,\ -0.066001721,\ -0.061221980).
\]
In particular,
\begin{equation}\label{eq:trace3}
                         0.065 V+0.06 W\le2.30+0.19 U .
\end{equation}

For $0\le U\le22$ we enclose the coefficients of \eqref{eq:affine3}
directly. In a band $[l,h]$ of Table~\ref{tab:small3} we start with
$0\le V\le-(B_0+B_1h)/B_2$ and $0\le W\le-(B_0+B_1h)/B_3$,
rounding the upper bounds outwards. First, if $l\ge9$ and
\begin{equation}\label{eq:transfer3}
                     0.52V+0.36W<6.48+0.25U,
\end{equation}
throughout the box, we transfer it to \sect{sec:root3}.
Next we discard boxes violating \eqref{eq:affine3} or $W\le UV$
throughout. For each remaining box we seek a strictly negative
value of
\begin{equation}\label{eq:small3}
 \begin{aligned}
   \det(I-\sigma O_s\ee^{tD_c})
     &=1-\sigma\tr(O_s\ee^{tD_c})\\
     &\quad+\ee^{-2as}\tr(P\ee^{-sJ}P^{-1}\ee^{t(-D_c-UI)})
                         -\sigma\ee^{-3as-Ut}.
 \end{aligned}
\end{equation}
This follows from the adjugate and $\tr D_c=-U$.
The determinant must be nonnegative for $\sigma=\pm1$ by the
real roots and conjugate pairs of the product. The interval matrix
exponential can be used also at multiple roots.

With $m$ the midpoint of the current $U$ interval, put
$s=2.21-0.57/(1+0.15m)$ and $t=(1.1+\log(1+m))/(1+m)$.
The four tests $(\sigma,s,t)$ in order are
\[
     (-1,s,t),\quad(-1,1.95,0.23),\quad(1,2.45,4.9),\quad
                                           (-1,1.85,0.6t).
\]
Test 2 is enabled for $V_{\rm mid}+W_{\rm mid}>8$, test 3 for
$V_{\rm mid}+W_{\rm mid}<15$. Both can be enabled. We stop at the
first strict exclusion. Otherwise we bisect the coordinate of
largest width divided by one plus its midpoint, taking the first
maximizer in the order $U,V,W$. Table~\ref{tab:small3} records the $96$-bit
calculation in \texttt{three/small.py} under \texttt{checks}. Each
number after the node count is a count of terminal boxes.

\begin{table}[htbp]
\centering
\begin{tabular}{rrrrrrrr}
\toprule
$U$ & Nodes & Test 1 & Test 2 & Test 3 & Test 4 & Algebra & \eqref{eq:transfer3}\\
\midrule
$[0,6]$   &68505 &12602 &286 &19315 &601 &1449 &0\\
$[6,9]$   &61973 &8306  &97  &22170 &2   &412  &0\\
$[9,14]$  &283   &56    &27  &0     &40  &8    &11\\
$[14,22]$ &355   &102   &0   &0     &45  &9    &22\\
\bottomrule
\end{tabular}
\caption{Exclusion or transfer for the cubic coefficient boxes.}
\label{tab:small3}
\end{table}

\subsection{An unbounded real root and the contact point}\label{sec:root3}

For $U\ge9$ with \eqref{eq:transfer3}, or for $U\ge22$ with
\eqref{eq:trace3}, respectively, we have
\begin{align*}
 6^3-36U+6V-W&\le216-36U+6(6.48+0.25U)/0.52<0,\\
 12^3-144U+12V-W&\le1728-144U+12(2.30+0.19U)/0.065<0 .
\end{align*}
These are the negatives of the polynomial values at $-6$ and
$-12$. Thus there is a root $-r$ with $r>6$ or $r>12$ respectively.
Write the polynomial as $(z+r)(z^2+qz+v)$, so
\[
  U=r+q,\quad V=rq+v,\quad W=rv,\quad
  \epsilon=1/(1+r),\quad y=2+q,\quad x=1+q+v .
\]
Here $q,v\ge0$. In the first case,
$(0.52r-0.25)q+(0.52+0.36r)v\le6.48+0.25r$, so $q,v\le3$.
In the second case,
$(0.065r-0.19)q+(0.065+0.06r)v\le2.30+0.19r$, so $q,v\le8$.
It suffices to check the two closed regions
\begin{equation}\label{eq:largereg}
 \begin{array}{ll}
  0\le\epsilon\le1/13,&0\le q,v\le8,\\
  1/13\le\epsilon\le1/7,&0\le q,v\le3 .
 \end{array}
\end{equation}
In both regions $H_0=1-\epsilon y+\epsilon^2 x>0$ in
\eqref{eq:T3} since $\epsilon y\le\max(10/13,5/7)$. We can use
\eqref{eq:F3} with $\omega^2=v-q^2/4$. Including $\epsilon=0$ in the closed boxes lets us cover
arbitrarily small positive values. We require a feedback row
only for positive $\epsilon$.

Let $q_*=y_*-2$, $v_*=x_*-y_*+1$ and
$b_{\rm t}=t_{1*}/\epsilon_*+\log\epsilon_*>1$.
The subscript in $F_{\pm1}(s,t)$ is the multiplier sign in
\eqref{eq:F3}. Thus at the two contact durations the functions
$F_{-1}$ and $F_{+1}$ give respectively $F_1$ and $F_2$ of
\eqref{eq:nine}. To exploit stationarity, use moving durations
\begin{align}
      t&=\epsilon(b_{\rm t}-\log\epsilon),&
      t'&=t_{2*}-2.6(q-q_*)-5.7(v-v_*),\label{eq:moving3}\\
      A_1'&=F_{-1}(s_{1*},t),&
      A_2'&=F_{+1}(s_{2*},t'),\qquad H=A_1'+\theta_* A_2' .
                                                \notag
\end{align}
Where $t'>0$, nonnegativity is necessary for each of the three
quantities. The fast exponential at the first duration equals
$\epsilon\ee^{t-b_{\rm t}}$. At the starred point $H=0$ and
$\nabla_{q,v,\epsilon} H=0$ exactly by \eqref{eq:nine} and the
chain rule. This cancels variations of the durations as well as
the combined variation of the feedback.

\paragraph{Finite tests on \eqref{eq:largereg}.}
The program \texttt{three/large.py} uses $112$ bits and starts
with the $20$ intervals cut by the endpoints
$0,2^{-21},2^{-20},\ldots,2^{-4},1/13,1/7$.
Each box must pass at least one of the following tests or be
bisected into two closed subboxes.

\begin{itemize}
\item Reject a strict violation of \eqref{eq:trace3} after
multiplying by $\epsilon$ and substituting $U,V,W$.

\item Test $F_{-1}$ at $s_{1*}-2.55(\epsilon_{\rm mid}-\epsilon_*)$
with $t$ from \eqref{eq:moving3}, replacing $t$ by $2\epsilon$
if the midpoints of $q,v$ sum to more than two. In the latter
case the fast exponential is $\ee^{2\epsilon-2}$. On a box
touching zero include its positive-side limit, and also zero.
For the logarithmic choice use monotonicity of $t$ to zero.
If the first sign test fails to exclude the box, test
$F_{+1}(s_{2*},\tau)$ with
\[
 \tau=\begin{cases}
  6.4 & v_{\rm mid}<0.08,\\
  5.4 & 0.08\le v_{\rm mid}<0.19,\\
  4.75 & v_{\rm mid}\ge0.19 .
 \end{cases}
\]
For this duration the fast
exponential is in $[0,\exp((1-1/\epsilon_{\max})\tau)]$.
A strictly negative determinant excludes the box.

\item We try a Taylor test if $q,v<0.65$ with radii below
$0.06$, $v-q^2/4>0.02$ and $t'>0.5$ on the box. Away from
$\epsilon=0$ we test $G=H,A_1',A_2'$ in that order in
\eqref{eq:moving3}. An upper bound using the center
$m$, radii $\Delta_i$ and interval Hessian $J_G$ on the box is
\[
 G(m)+\sum_i |G_i(m)|\Delta_i
  +\half\sum_i\max(0,\sup(J_G)_{ii})\Delta_i^2
  +\sum_{i<j}\sup|(J_G)_{ij}|\Delta_i\Delta_j .
\]
The diagonal terms can be increased to absolute bounds.
\par
\textbf{Taylor test on boxes meeting $\epsilon=0$.}
On the first interval we use a different necessary test. With $h_1$ the upper endpoint of the enclosure of $\epsilon$,
put $t_0=h_1(b_{\rm t}-\log h_1)>0$ and replace $A_1'$ by
$\widetilde A_1=F_{-1}(s_{1*},t_0)$ throughout, including in
$\widetilde H=\widetilde A_1+\theta_* A_2'$. This choice is
allowed by the quantifier over all positive durations in
\Prop{prop:onepulse}. All of $r_0,C,S$ in the first determinant
of \eqref{eq:F3} use $t_0$. For $0<\epsilon\le h_1<1$,
\[
 0<\ee^{(1-1/\epsilon)t_0}\le h_1\ee^{t_0-b_{\rm t}},\qquad
 0<\ee^{(1-1/\epsilon)t'}\le\ee^{(1-1/h_1)/2}.
\]
We enclose the two fast factors independently between zero and
their respective upper bounds. Holding both factors and $\epsilon$
fixed, we apply Taylor's inequality only in $q,v$, first to
$\widetilde H$, then to $\widetilde A_1$ and $A_2'$ in that order. The bounds are uniform in the
three interval parameters. The slow part of $A_2'$ retains the
dependence of $t'$ on $q,v$.

\item Off the first interval, when $|q-q_*|,|v-v_*|<0.001$
and $|\epsilon-\epsilon_*|<0.0005$ within the Taylor test, we
enlarge the box to its rectangular hull with the root enclosure.
On this hull we check that the three leading principal minors
of the Hessian of $H$ have signs $-,+,-$.
By strict concavity and the exact stationary value, only the
starred point can remain.
\end{itemize}

In the direct tests if $\omega^2$ straddles zero one can bound
the entire series of $C$ and $S/t$ by their absolute series
after the constant term. When $|\omega^2t^2|\le p<0.6$ the
calculation keeps terms through degree four in $-\omega^2 t^2$.
Each remainder is at most $p^5/3000000$, by $10!$ and the subsequent
ratio bound $0.6/(11\cdot12)$. For strictly negative $\omega^2$
one can equivalently use hyperbolic functions.

For unresolved boxes we bisect along the largest weighted width
in the order $q,v,\epsilon$, taking the first maximum. The weights
are $1,1,3+8/(1+250\epsilon_{\rm mid})$. On the first interval
only $q,v$ are eligible. Its $471$ nodes include $4,33,67$ leaves
excluded by $\widetilde A_1,A_2',\widetilde H$, respectively.

The $149146$ nodes of the calculation give $40933$ and $23695$
leaves for the two direct determinant tests, $903,870,3452$ for
the three Taylor tests, $14$ for strict concavity and $4716$ for
the affine constraint. No box remains unresolved. Together with
Table~\ref{tab:small3} this leaves only the row specified by
\Def{def:nine}, proving \Prop{prop:onepulse} for $n=3$.

\section{Excluding the other rows in dimension four}\label{app:exclude4}

To prove \Prop{prop:onepulse} for $n=4$, we first exclude a cone
of large coefficients by homogeneous rescaling. Outside this cone,
the polynomial of every sufficiently large row has a real root
that we can isolate. We use this root to parametrize the remaining
rows on a bounded set. Near the contact point, the neutral
full-transmission eigenvalue leads to a one-sided condition in
addition to stationarity in the three variables of \eqref{eq:nine}.

\subsection{A homogeneous exclusion}

Use the Pascal change of coordinates of \app{app:exclude3} in
dimension four. In these coordinates $D_1$ is the companion
matrix $H$ of
\[
                p(z)=z^4+Uz^3+Vz^2+Wz+X .
\]
The interruption matrix at $a_*$ is $O(s)=\ee^{-a_*s}\ee^{sN_c}$
where
\[
               N_c=PJP^{-1}=
               \begin{pmatrix}
                -1&1&0&0\\0&-1&1&0\\0&0&-1&1\\-1&4&-6&3
               \end{pmatrix}.
\]
Suppose $\spr M_k(a_*;s,t)\le1$ for every $s,t>0$, as in
\Prop{prop:onepulse}. As in order three,
all roots of $p$ lie in the closed left half-plane. Pairing the
real roots and grouping the conjugate pairs, we can write $p=(z^2+g z+h)(z^2+j z+l)$ with
$g,h,j,l\ge0$. It follows that
\begin{align}
 U,V,W,X&\ge0,\qquad UV\ge W,\qquad V^2\ge4X,\qquad
                W(UV-W)\ge U^2X,\label{eq:hur4}\\
 \det(I+\sigma O(s)\ee^{tH})&\ge0\qquad(\sigma=\pm1,\ s,t>0).
                                      \label{eq:det4}
\end{align}
For instance $W(UV-W)-U^2X=gj[(h-l)^2+(g+j)(gl+hj)]$.
In \eqref{eq:det4} we use the sign convention with a plus sign
in front of $\sigma$.

We first verify
\begin{equation}\label{eq:cone4}
        \mathcal L:=0.314V+0.191W+0.064X<6.420+0.372U .
\end{equation}
If it fails, put $(q,u,v,w,x)=(1,U,V,W,X)/\mathcal L$.
Then
\begin{equation}\label{eq:coneregion}
 \begin{gathered}
  0\le(q,u,v,w)\le(5/32,11/4,13/4,21/4),\qquad
  x=(1000-314v-191w)/64\ge0,\\
  6420q+372u\le1000,\qquad uv\ge wq,\qquad
            v^2\ge4qx,\qquad w(uv-wq)\ge u^2 x .
 \end{gathered}
\end{equation}
With $H'=qJ-e(x,w,v,u)$ we have $\ee^{\tau H'}=\ee^{q\tau H}$.
The subdivision in \sect{sec:replay4} gives a finite closed
cover of the rectangle in \eqref{eq:coneregion}. For each terminal
box either one necessary inequality fails throughout the box or
$\det(I+O(s)\ee^{\tau H'})<0$ throughout it at a single pair
$(s,\tau)$ chosen from
\begin{equation}\label{eq:coneinputs}
 \begin{gathered}
 (1.4,2.5),\ (1.75,4.25),\ (1.25,1.8),\ (1.8,2),\ (0.95,2.3),\\
 (1.75,7),\ (1.2,3.2),\ (1.8,10),\ (1.75,1.2).
 \end{gathered}
\end{equation}
Here and below, extension of a search box to zero reciprocal
parameter only enlarges the set to be excluded. This argument
requires no prior bound on the number of fast roots.

\subsection{The two remaining regions}

If $U\le32$, \eqref{eq:cone4} implies
\[
       (U,V,W,X)\in[0,32]\times[0,60]\times[0,100]\times[0,300].
\]
On each terminal box of this rectangle, \sect{sec:replay4}
either excludes it by \eqref{eq:hur4}--\eqref{eq:cone4} or
certifies transfer to the large-root region by
\begin{equation}\label{eq:fast4}
           U>6,\qquad (V-2(U-2))(U-2)^2+X<0.
\end{equation}
In fact \eqref{eq:fast4} implies $p(-(U-2))<0$.
When $U\ge32$ this condition holds automatically, since
\[
       V+X/(U-2)^2\le\mathcal L/0.314
        < (6.42+0.372U)/0.314<2(U-2).
\]
Thus in both cases there is a real root $-r$ with $r>U-2>4$.

Write $p=(z+r)(z^3+Az^2+Bz+C)$ and $x=1/r$.
Then $(U,V,W,X)=(r+A,rA+B,rB+C,rC)$ and $0\le A<2$.
By \eqref{eq:cone4},
$(0.314+0.191r)B\le6.42+0.372r+(0.372-0.314r)A$,
whence $B\le8$. The cubic has $0\le C\le AB\le16$.
The remaining region is contained in
\begin{equation}\label{eq:fastregion}
 \begin{gathered}
   (A,B,C,x)\in[0,2]\times[0,8]\times[0,16]\times[0,1/4],
                                               \qquad C\le AB,\\
   314(A+xB)+191(B+xC)+64C\le6420x+372(1+xA).
 \end{gathered}
\end{equation}
Let $F$ be the cubic companion and
\[
 T=\begin{pmatrix}
  1&0&0&-x^3\\0&1&0&x^2\\0&0&1&-x\\-C&-B&-A&1
 \end{pmatrix}.
\]
Its determinant is $1-Ax+Bx^2-Cx^3\ge(1-Ax)(1+Bx^2)\ge1/2$.
The first three columns give the invariant graph of $F$, and the
last is a fast eigenvector. By \eqref{eq:det4},
\begin{equation}\label{eq:graph}
    D_\sigma(s,t):=
      \det\!\left(T+\sigma O(s)T\diag(\ee^{tF},f_0)\right)\ge0,
             \qquad f_0=\ee^{-t/x}.
\end{equation}
For $t=xd$ with $d>0$ the fast factor is exactly $\ee^{-d}$.
For a duration bounded away from zero we may enclose the factor by
$[0,\exp(-\inf t/\sup x)]$ throughout a box.

\subsection{Strict concavity and a one-sided derivative}\label{sec:local4}

The closed cover in \sect{sec:replay4} reduces
\eqref{eq:fastregion} to the following neighborhood of the
solution. Put
\[
 (A_0,B_0,x_0)=(2u_*,u_*^2+w_*^2,h_* /(1-h_*)),\quad
   (l,m,j)=(A-A_0,B-B_0,x-x_0).
\]
The neighborhood has $|l|,|m|\le0.002$, $|j|\le0.0003$,
$0\le C\le0.0002$. Take moving durations
\begin{align*}
 s&=s_{1*}-0.16l+0.05m-1.50j,
       & t&=x(t_{1*}/x_0-\log(x/x_0)),\\
 v&=s_{2*}+0.24l+0.05m-1.07j,
       & y&=t_{2*}-0.65l-3.03m+1.03j .
\end{align*}
All four are strictly positive on the box. Set
$\Psi=D_+(s,t)+\theta_*D_+(v,y)$ with the sign of \eqref{eq:graph}.
The calculation in \texttt{four/local.py} checks two strict
derivative conditions at $126$ bits. For each condition unresolved
boxes are bisected in $A,B,x$ by the largest width divided by
the corresponding initial radius $0.002,0.002,0.0003$, with the
first maximizer chosen.

\paragraph{The transverse derivative.}
We first check $\partial_C\Psi<0$ throughout the box. The derivative of
$\ee^{tF}$ is the upper right block of
\[
     \exp\!\left(t\begin{pmatrix}F&-e_3 e_1\T\\0&F\end{pmatrix}\right)
\]
by the exponential series. We differentiate each determinant one
column at a time and add the results, including the dependence
of $T$ on $C$. The check uses $4095$ nodes in $A,B,x$, keeping the
full $C$ interval.

\paragraph{Strict concavity on the face.}
On the face $C=0$ the two nonreal slow roots are $r'$ and its
conjugate, where $r'=-A/2+\ii\omega$ and $\omega=\sqrt{B-A^2/4}$.
Use $b(0)$, $\real b(r')$ and $\imag b(r')$ from \eqref{eq:T4}
as the first three columns of $T$. From their first three components
the determinant of the change of basis is $B\omega>0$. The function tested is
$\Phi=B\omega\,\Psi|_{C=0}$. The first fast factor now equals
$(x/x_0)\ee^{-t_{1*}/x_0}$. In $511$ nodes, second-order
differentiation gives signs $-,+,-$ for the three leading minors
of the Hessian of $\Phi$ in $A,B,x$.

At $C=0$ the two determinant terms in $\Phi$ are the normalized
determinants of \eqref{eq:nine} multiplied by the same positive
basis determinant, with $u=A/2$, $w=\omega$, $h=x/(1+x)$.
Both vanish at the center. The duration derivatives vanish there
and the combined parameter derivatives vanish by \eqref{eq:nine}.
Thus $\Phi=0$ and $\nabla\Phi=0$ there exactly. Strict concavity
gives $\Phi<0$ elsewhere on the face. The transverse inequality
then excludes $C>0$ throughout. Hence the only possible row in
this neighborhood is $k_*$.

\subsection{Reconstructing the global exclusion}\label{sec:replay4}

The file \texttt{checks/four/partition.json} embedded as specified
in \sect{sec:data} contains a separate byte stream for each of
twelve initial trees. The keys are \texttt{cone-0},
\texttt{bounded-}$l$ and \texttt{fast-}$l$, where $l$ denotes the
integer left endpoint in the lists for $U$ and $1024x$ below.
After Base64 decoding and zlib decompression, each stream lists
the nodes in preorder. A byte $32+j$, $0\le j\le3$, splits
coordinate $j$ at the midpoint, with coordinates numbered from zero
in the displayed order. The lower closed child comes first.
Each other byte is a leaf test number, starting at one.
The streams contain $541990$ nodes, including $271001$ leaves.

Each initial leaf defines a reference box for both computations
in Table~\ref{tab:trees4}. If the selected test is inconclusive,
we subdivide further. Every descendant retains the test number
and midpoints of the reference box, but we evaluate the variable
terms on the current subbox. In particular the $x$ in $t=xd$ varies even
when $d$ is fixed. Each computation checks interior splits, complete
consumption of the streams and a valid whole-box test on every
terminal subbox. Internal nodes need no sign decision.

\paragraph{Tests for the homogeneous and bounded regions.}
For \eqref{eq:coneregion} we start with one box. Test 1 discards
a box if an inequality in \eqref{eq:coneregion} fails throughout it.
Tests 2 through 10 seek a negative determinant at the respective
pairs in \eqref{eq:coneinputs}, with $\sigma=1$.

For the bounded region we split $U$ at $0,3,6,10,32$. Test 1
discards a box only if one of the inequalities in \eqref{eq:hur4}
or \eqref{eq:cone4} fails throughout the box. For \eqref{eq:cone4}
we require the strict reverse inequality on the box. Test 2
transfers the whole box to the large-root case when
\eqref{eq:fast4} holds throughout. The remaining tests seek a negative
determinant in \eqref{eq:det4}. With $m,p$ the reference midpoints
of $U,V$, respectively, write $\tau=(1.42+\log(1+0.46m))/(1+m)$.
The durations in Table~\ref{tab:bounded} have $\sigma=1$ except
for test 8, which has $\sigma=-1$.
\begin{table}[htbp]
\centering
\begin{tabular}{rllrll}
\toprule
Test & $s$ & $t$ & Test & $s$ & $t$\\
\midrule
3 & $1.535-\frac{0.58}{1+0.19m}$ & $\tau$ & 6 & $1.82$ & $6.05$\\
4 & $1.45$ & $\min(0.31,0.62\tau)$ & 7 & $1.8$ & $8$\\
5 & $1.68$ & $\min(0.20,\tau)$ & 8 & $1.72$ & $2.7$\\
9 & $1.45$ & $\min(0.85,1.2\tau)$ & 10 & $1.8$ & $5.2$\\
14 & $0.94+0.06\min(6,m)$ & $1.55/\sqrt{p+0.32m^2}$ & 11 & $1.8$ & $6.6$\\
15 & $1.25$ & $\min(0.44,0.85\tau)$ & 12 & $1.9$ & $10$\\
16 & $1.45$ & $0.54$ & 13 & $1.8$ & $4$\\
\bottomrule
\end{tabular}
\caption{Single-product tests for bounded quartic coefficients.}
\label{tab:bounded}
\end{table}

\paragraph{Tests for a large real root.}
For \eqref{eq:fastregion} we split $1024x$ at
$0,8,16,24,40,80,160,256$. Test 1 discards a box if an inequality in \eqref{eq:fastregion}
fails throughout it. Test 2 transfers a box contained in the
neighborhood of \sect{sec:local4} to the local argument.
In \eqref{eq:graph} we use $\sigma=-1$ for test 10 and $\sigma=1$
for tests 3 through 9. The following choices specify
the durations, with $m$ the reference midpoint of $x$.
\begin{itemize}
\item In test 3 use $s=1.536-2.6m/(1+6m)$, $t=xd$,
$d=4.60904-\log(m/0.01831450178)$. In test 4 use $s=1.38$
and replace $d$ by $\min(1.45,d)$.
\item In test 5 put $(l,m',j)=(A-0.214831285924,B-0.742733373911,
x-0.018314501778)$ and use
\[
  s=1.82531177+0.24l+0.05m'-1.07j,\qquad
  t=6.06201417-0.65l-3.03m'+1.03j .
\]
Use $(1.8,6)$ instead when the enclosures extend below $s=1$,
below $t=3$ or above $t=10$. Test 6 uses the sum of test 3 and
$0.43955238836$ times test 5.
\item Tests 7 to 10 use $(1.8,7.9),(1.815,5.95),(1.9,10)$ and
$(1.8,2.8)$ respectively.
\end{itemize}
These choices are legitimate because the necessary condition holds
at every pair of positive durations for each row. The lower bounds
on the durations, or on $d$ in a duration $xd$, are checked when
used. In particular, the decimal weight in test 6 is a positive
rational, whereas the local argument uses the exact $\theta_*$.

\paragraph{Enclosure on a box.}
With normalized coordinates $|z_i|\le1$ we represent a scalar
or matrix by $M+\sum_{i=1}^4 z_i G_i+E$, where $|E|\le R$
entrywise and $H_0=\sum_i |G_i|$. In a product with primed data
we retain the constant and linear terms. The entrywise remainder
is bounded by
\[
        |M|R'+R|M'|+(H_0+R)(H_0'+R').
\]
For matrix exponentiation keep $\ee^M$ and the four Fr\'echet
derivatives $\mathrm d\exp(M)[G_i]$, using upper triangular
block exponentials as for the transverse test. A remainder bound is
\[
      \exp(|M|+H_0+R)-\exp(|M|)
                            -\mathrm d\exp(|M|)[H_0] .
\]
Indeed these are the terms of the ordered series left after removing
the pure center terms and terms with exactly one linear insertion,
with absolute values taken in the factors. For a scalar one can
use $\ee^M(\ee^{H_0+R}-1-H_0)$. The program \texttt{four/cover.py}
scales the argument by a power of two before exponentiating and
then squares back. It expands each determinant by the two-row
minors, propagating all four linear terms to the end. A result is
declared negative only when its center plus the sum of absolute
linear bounds and the remainder is strictly negative.

\begin{table}[htbp]
\centering
\begin{tabular}{lrrrr}
\toprule
Region & Initial nodes & Initial leaves & Extra splits I & Extra splits II\\
\midrule
Homogeneous &21129 &10565 &9 &73\\
Bounded &367074 &183539 &3298 &2510\\
Large real root &153787 &76897 &5025 &24259\\
\bottomrule
\end{tabular}
\caption{Full covers in the two quartic calculations.}
\label{tab:trees4}
\end{table}

For additional subdivisions, choose the first coordinate maximizing
$r_j/(d_j+m_j)$, where $r_j,m_j$ are the current radius and midpoint.
For the large-root region use $d=(0.33,0.25,0.26,0.04)$ in the
first calculation and $(0.35,0.27,0.25,0.045)$ in the second.
Both use $(2,1,1,0.9)$ elsewhere.

Table~\ref{tab:trees4} gives the counts at $100$ bits for the
first computation and $128$ bits for the second. The latter,
\texttt{four/second.py}, shares the initial partition and test
identifiers. It evaluates the matrix exponential by the degree-$14$
Taylor polynomial after scaling to maximum absolute row sum
$b\le0.45$, adding the entrywise error
$b^{15}/(15!(1-b/16))$ before squaring back. It expands determinants
by pairs of columns. Both computations exhaust all twelve trees.
The only transfer out of the last region is to the neighborhood of \sect{sec:local4}. This finishes \Prop{prop:onepulse} for $n=4$.

\section{Reduction of the upper bounds to extremal trajectories}
\label{app:extreme}

The preceding exclusions test one product at a time. To prove
\Prop{prop:allpulse} we must control every measurable switching
law, including in dimension four where $D_1$ has a neutral direction.
We treat both orders by studying the trajectories that preserve
an extremal norm. For these trajectories we derive the supporting
covector condition familiar from the theory of Barabanov norms
\cite[Theorem~3]{CGM}.

\subsection{An interruption weight at which growth is nonpositive}

Work at $k_*$ in the coordinates $N,D$ of \app{app:small} or an
indicated further similarity. For each measurable
$\alpha\colon[0,\infty)\to[0,1]$, let $\Phi_{\alpha,b}$ be the
transition for $(1-\alpha)(N-bI)+\alpha D$. We set
\[
       \Lambda(b)=\lim_{t\to\infty}\frac1t
                   \log\sup_{\alpha}\norm{\Phi_{\alpha,b}(t,0)}_2 .
\]
The limit exists by submultiplicativity and boundedness of
the generators. Indeed splitting at any fixed duration and bounding
the shorter remainder gives the infimum of the normalized logarithms.
The function is nonincreasing and $1$-Lipschitz in $b$, since
changing $b$ by $\Delta b$ multiplies each transition by
$\exp(-\Delta b\int(1-\alpha))$.

In order three we use $\bar b=3$. Both Euclidean symmetric parts
are negative definite in the additional coordinates of
\app{app:switch3}. In order four we take $\bar b=1.7$.
To prove $\Lambda(\bar b)\le0$ we first equip the first three
modal coordinates with the norm
$|Sx|_2$ with $S=\diag(1/2,1,1)$. For
$M(s)=S E(s)_{1:3,1:3}S^{-1}$ the bound is
\begin{equation}\label{eq:price17}
                        \|M(s)\|_2\le\ee^{1.7s}\qquad(s\ge0).
\end{equation}
In fact let $p$ be the degree-$22$ Taylor polynomial of
$\exp(3.4s)$ at zero. Each order-$j$ leading minor of
$p(s)I-M(s)\T M(s)$ is divisible by $s^j$ since all entries
vanish at zero. The polynomial after division has strictly
positive Bernstein coefficients on each half-unit interval of
$[0,3]$ and positive power coefficients in $s-3$ on $[3,\infty)$.
These $18$ interval and three tail tests in \texttt{four/cap.py}
give positive definiteness for $s>0$ and \eqref{eq:price17}.
At zero $M(0)=I$.

Put $\beta_0=1/h_*-1$ in order four. Write $D=\beta_0(Z-I)$.
The matrix $Z$ vanishes on the last coordinate and maps into
the first three. It is nonexpanding on this subspace since
$(1-u_*/\beta_0)^2+(w_*/\beta_0)^2<1$.
In products of $Z$ and $\ee^{s(N-\bar b I)}$ use \eqref{eq:price17}
between successive $Z$ factors. The two end flows are uniformly
bounded. All products are bounded, and the same holds with
$\ee^{tD}$ in place of $Z$ by its expansion as a Poisson average
of powers of $Z$. Equal-integral pulse approximation after
\eqref{eq:common} in \sect{sec:unrestricted} gives $\Lambda(\bar b)\le0$.

\subsection{Switching zeros and complete segments}\label{sec:zeros}

Suppose $\Lambda(a_*)>0$. For every sufficiently small $\eta>0$
choose $b\in[a_*,\bar b]$ with $\Lambda(b)=\eta$ and set
\begin{equation}\label{eq:deduct}
        A_0=N-(b+\eta)I,\qquad A_1=D-\eta I .
\end{equation}
The maximal growth exponent of this pair is zero. The common
subtraction in \eqref{eq:deduct} allows this choice even if
$\Lambda$ is zero on an interval of large $b$.

We record the elementary extremal argument for any zero exponent
of this form, including $\eta=0$. The pair is irreducible. In chain
coordinates a nonzero common invariant subspace is invariant
under $J$ by the formula for $A_0$, so it contains $e_1$.
Since $A_1e_1=(1-\eta)e_1-(k_*e_1)e_n$ and $k_*e_1\ne0$,
it contains $e_n$ and hence the entire chain. For $\tau>0$ let
\[
        N_\tau(x)=\sup_{t,\alpha}\ee^{-\tau t}|\Phi_\alpha(t,0)x|_2
\]
for the pair \eqref{eq:deduct}. It is a finite norm by the
zero growth exponent. Normalize its maximum on the Euclidean unit
sphere to one. These functions are uniformly Lipschitz, so as
$\tau\downarrow0$ a subsequence converges locally uniformly to a
nonzero seminorm $\mathcal N$. Concatenation gives nonexpansion of
all transitions in $\mathcal N$. Its kernel is invariant under both
generators, hence zero.

\paragraph{The supporting row.}
For each duration $l$ the maximum transition norm in $\mathcal N$
is one, since a smaller value would imply a negative exponent.
Compactness of the primitives gives a maximizing transition and
a trajectory $X$ on $[0,l]$ with $\mathcal N(X)=1$ throughout.
We pull a norming row at the endpoint back along the trajectory
and denote the resulting row by $p$. Thus with
$A_\alpha=(1-\alpha)A_0+\alpha A_1$,
\[
 \dot X=A_\alpha X,\qquad \dot p=-p A_\alpha,\qquad
               \mathcal N^*(p)=pX=\mathcal N(X)=1 .
\]
In particular for arbitrary times $i,j$ on the interval and any
transition $W$ of this same pair,
\begin{equation}\label{eq:support}
                        |p(j) W X(i)|\le1 .
\end{equation}
Taking a right derivative for each constant generator at equal
times gives $p A_i X\le0$ for $i=0,1$. At differentiability points
of $X$ the pairing with the supporting row fixed at that time is
maximal, so $p A_\alpha X=0$ almost everywhere. By continuity
$\max(p A_0X,p A_1 X)=0$ everywhere. The switching function
\begin{equation}\label{eq:sw}
           \mathcal H=p(D-N+bI)X,\qquad
              \dot{\mathcal H}=p(DN-ND)X
\end{equation}
is $C^1$ because its almost everywhere derivative is the continuous
right side. On positive intervals $\alpha=1$ almost everywhere,
and on negative intervals $\alpha=0$ almost everywhere.

\paragraph{Compactness of the pairings.}
To study the zeros as $\eta\downarrow0$ we need a bound on the
pairings $Y\mapsto p(j)Y X(i)$ that is uniform even when the
underlying norms vary. In the
original coordinates the span of all finite words in the two
flows at $b=\eta=0$ is an algebra containing their generators by
differentiation in finite dimension. It contains $J$ and $e k_*$,
so the matrices $J^i e k_* J^j$ span all matrices as in
Step 2 of the proof of \Thm{th:dual}. Fix a basis of transition words. Varying $b,\eta$
multiplies each of these words by a scalar bounded below away from
zero for the indicated parameters. Hence \eqref{eq:support} bounds
all coordinates of the pairings. The same holds after a fixed
similarity. At a limiting zero write $\ell(Y)$ for the limiting
same-time pairing. It has rank one, since the rank-one identities
are closed and $\ell(I)=1$. Using the first and second right
derivatives of \eqref{eq:support} at each zero gives in the limit
\begin{equation}\label{eq:zeros}
       \ell(I)=1,\quad\ell(D)=0,\quad\ell(N)=b,\qquad
              \ell(D^2)\le0,\qquad \ell(N^2)\le b^2 .
\end{equation}
In fact at a zero both first derivatives vanish, giving the
nonpositive second derivatives for the two constant flows.
The weight $b$ in \eqref{eq:zeros} denotes the subsequential limit.

\paragraph{Complete segments.}
A segment $[t_i,t_{i+1}]$ with $t_i<t_{i+1}$ is complete if
\[
   \mathcal H(t_i)=\mathcal H(t_{i+1})=0,\qquad
   \mathcal H(\tau)\ne0\quad(t_i<\tau<t_{i+1}).
\]
Its duration is the full difference $t_{i+1}-t_i$.
Appendices~\ref{app:switch3} and~\ref{app:switch4} exclude
limiting counterexamples to transversality and to the following
bounds on complete segments of norm-preserving trajectories,
uniformly for sufficiently small $\eta>0$.
\begin{equation}\label{eq:mindur}
\begin{array}{ccll}
 n &\text{range of } b &\text{transmission }t &\text{interruption }s\\
 \hline
 3 &[a_*,3]&t>0.008&s>1.1\\
 4 &[a_*,1.5]&t>0.06&s>0.8\\
 4 &[1.5,1.7]&t>0.06&s>0.65 .
\end{array}
\end{equation}
Transverse zeros are finite in number on compact intervals since
\eqref{eq:sw} holds up to the one-sided endpoints. This allows
us to group complete segments in pairs in \app{app:blocks}.
The bounds in \eqref{eq:mindur} impose no dwell-time condition on
the original signals.

\section{Separation of switching times in dimension three}
\label{app:switch3}

In order three we can bound the switching derivative using just the
two-dimensional rotation and the scalar fast mode. Throughout this
appendix $x,y,\epsilon,\omega$ refer to \eqref{eq:T3} at the
isolated root. We make a further change of state in the $T_3$ coordinates
using the matrix
\[
   S=\begin{pmatrix}
    \sqrt{x}&y/(2\sqrt{x})&0\\0&\omega/\sqrt{x}&0\\0&0&1/1.78
   \end{pmatrix}.
\]
Write the matrices in these coordinates as
\[
 N=\begin{pmatrix}L&u\\v\T&h_0\end{pmatrix},\qquad
 D=\diag(H,-\beta_0),\qquad H=-\delta I+\omega R,\qquad
 \delta=y/2-1,\quad \beta_0=1/\epsilon-1 ,
\]
where $R$ is the rotation generator in \app{app:small}.
The bounds checked in \texttt{three/switches.py} at $112$ bits are
\begin{equation}\label{eq:rotation}
 \begin{gathered}
 0.054<\delta<0.055,\quad 0.507<\omega<0.509,\quad
 747<\beta_0<748,\quad 0.814<a_*<0.815,\\
 \|L-H+I\|_2<0.006,\quad |u|_2,|v|_2<1.8,\quad
             0<h_0<2.2,\quad \ab((N+N\T)/2)<3 .
 \end{gathered}
\end{equation}
The last inequality, obtained by absolute row sums, justifies the
choice $\bar b=3$ in \app{app:extreme}.

\subsection{Which cross term is large at a zero}

At a limiting zero of \eqref{eq:sw}, write $\ell(Y)=pYX$,
$X=(\xi,z)$, $p=(q,m)$ in the slow and fast coordinates. Put
$j=mz$. By \eqref{eq:zeros},
\[
      q\xi=1-j,\qquad qR\xi=B:=(\delta+(\beta_0-\delta)j)/\omega .
\]
Inserting a full-transmission interval in \eqref{eq:support} gives
\[
 \left|\ee^{-\delta\tau}\big((1-j)\cos(\omega\tau)
                 +B\sin(\omega\tau)\big)+j\ee^{-\beta_0\tau}\right|\le1.
\]
At $\tau=0$ the expression inside the absolute value attains
its maximum one. Its first derivative there vanishes and its
second derivative there is nonpositive.
Using also its lower bound at $\tau=4.6$, with $c=\cos(4.6\omega)$,
$s=\sin(4.6\omega)$, gives
\[
 -0.00065<
 \frac{-\ee^{4.6\delta}-c-\delta s/\omega}
      {-c+(\beta_0-\delta)s/\omega+\ee^{4.6(\delta-\beta_0)}}
 \le j\le\frac{\delta^2+\omega^2}{(\beta_0-\delta)^2+\omega^2}
 <0.0000005 .
\]
The denominator on the left is positive. Rescale $X,p$ inversely
at this zero to have $|\xi|_2=1$. Then
$0.999<|q|_2=\sqrt{(1-j)^2+B^2}<1.32$.

Let $U=quz$ and $V=mv\T\xi$. Since $qH\xi=\beta_0 j$,
\begin{equation}\label{eq:UV3}
     U+V=b+1-(1+\beta_0+h_0)j-q(L-H+I)\xi>1.8,\qquad
     |UV|<0.0028.
\end{equation}
The product bound uses $|j|\,|q|_2|u|_2|v|_2$.
Thus the larger term exceeds $1.79$ and the other has modulus
below $0.0016$, by the quadratic equation for the two terms.

To control the remaining terms of the derivative put $Q=\ee^{0.4N}$
with blocks in the same splitting. Direct interval evaluation of
$I+0.4N+0.08N^2$ gives
\[
      \|Q_{11}\|_2<1,\quad
      0.8<\|Q_{12}\|_2,\|Q_{21}\|_2<1,\quad |Q_{22}|<2 .
\]
In the limit of \eqref{eq:support} we test $\ee^{\tau D}Q$ and
$Q\ee^{\tau D}$, allowing the factor $\ee^{0.4 b}<3.33$.
We take $\tau=0.02$ and $0.02+\pi/(2\omega)$ so that the rotations
differ by a right angle. At both times $\ee^{\delta\tau}<1.2$ and
$\ee^{-\beta_0\tau}<4\cdot10^{-7}$. Hence
\begin{align*}
 |q|_2 |Q_{11}\xi+Q_{12}z|_2
   &\le\sqrt2\,(1.2)[3.33+4\cdot10^{-7}(|m|+2|j|)],\\
 |qQ_{11}+mQ_{21}|_2
   &\le\sqrt2\,(1.2)[3.33+4\cdot10^{-7}(1.32|z|+2|j|)] .
\end{align*}
Applying the reverse triangle inequality on the left for the larger
of $|z|,|m|$ gives both less than $20$. In \eqref{eq:sw},
\[
        \dot{\mathcal H}=\beta_0(U-V)+q(HL-LH)\xi
                                     +qHu z-mv\T H\xi.
\]
The last three terms have total absolute value less than $50$ by
$\|H\|_2<0.52$, $\|L\|_2<1.53$ and \eqref{eq:rotation}.
Thus the derivative is bounded away from zero in any limit.
On an upward crossing $U>1.79$, and on a downward crossing
$V>1.79$. From these bounds and $|mz|<0.00065$ we get
\begin{equation}\label{eq:cross3}
   \begin{array}{lcc}
    \text{crossing}& |z| & |m|\\
    \hline
    \text{upward}& >0.75 & <0.00087\\
    \text{downward}& <0.00066 & >0.99 .
   \end{array}
\end{equation}
These strict bounds also hold for sufficiently small $\eta$ on
the actual zeros. Indeed the normalized variables are continuous
in the rank-one pairing up to simultaneous sign near each limit
with $q\xi\ne0$. For example $|\xi|_2|q|_2$ is the Frobenius
norm of the slow outer product. A contrary sequence has a limiting
pairing by the compactness argument between \eqref{eq:sw}
and \eqref{eq:zeros} in \sect{sec:zeros}.

\subsection{Duration of a complete segment}

Along a transmission segment, with the slow column normalized at
each end, the final $|m|$ equals the initial $|m|$ times
$\ee^{(\beta_0-\delta)t}$. The common subtraction $\eta$ cancels
between state and adjoint. By \eqref{eq:cross3} and
$\ee^{0.008(\beta_0-\delta)}<500$ we have $t>0.008$.

For a complete interruption we normalize the initial slow column
to unit length. Let $r$ be the norm of the final slow column
without further rescaling. In terms of the separate normalization
at the final time, the final row is $(q_1,m_1)/r$. We insert a
transmission of duration $\tau\in[0,\pi/\omega]$ that rotates the
initial slow column into a vector parallel to $q_1\T$. Equation~\eqref{eq:support} gives
\[
       r\ge\ee^{-\pi(\delta+\eta)/\omega}|q_1|_2-|m_1 z_0|>0.709
\]
for sufficiently small $\eta$, since
$\ee^{-\pi\delta/\omega}>0.71$, $|q_1|_2>0.999$ and the
initial fast component satisfies $|z_0|<0.00066$.

Write the actual transition as
$W=\ee^{-(b+\eta)s}(I+sN+s^2 N^2/2)$. To bound its blocks, it suffices to use $b=a_*$ and $\eta=0$,
since the extra scalar factor is at most one. On $1100$ consecutive
closed intervals of width $0.001$ the $112$-bit block tests in
\texttt{checks/three/switches.py} give
\[
 \begin{array}{ll}
    0\le s\le0.21 & \|W_{21}\|_2<0.42,\qquad |W_{22}|<2,\\
    0.21\le s\le1.1 & \|W_{11}\|_2<0.70,\qquad\|W_{12}\|_2<2 .
 \end{array}
\]
For the two-dimensional square block test positive definiteness
of $0.70^2 I-W_{11}\T W_{11}$. In the first range the final fast
component has modulus below $0.42+2\cdot0.00066$, contradicting
the lower bound $0.75r$ at the upward crossing. In the second
range $r<0.70+2\cdot0.00066$ is impossible. This proves the first
row of \eqref{eq:mindur}.

\section{Separation of switching times in dimension four}
\label{app:switch4}

In the modal basis \eqref{eq:T4}, the neutral direction remains
outside the rotation plane. To bound the switching derivative we
test the supporting pair against a finite family of transition
words. A rank-one identity then determines which of two cross terms
is large, and hence the sign of the derivative.

\subsection{Inequalities at one switching time}

Let $P$ be the projection onto the last coordinate, $L_0=I-P$,
$R_0$ the rotation generator $R$ on coordinates two and three
extended by zero elsewhere, and $Q=-R_0^2$. Define
\[
 B=N+I-D=T_4^{-1}e k_*T_4,\quad \kappa=B_{44},\quad
 B_U=L_0BP,\quad B_V=PBL_0,\quad B_W=L_0BL_0 .
\]
At a limiting zero as in \eqref{eq:zeros} write
$j=\ell(P)$, $U=\ell(B_U)$, $V=\ell(B_V)$, $W=\ell(B_W)$.
Since both $B$ and the pairing have rank one, factoring each into a
column and a row gives
\begin{equation}\label{eq:rankcross}
                U+V=1+b-\kappa j-W,\qquad UV=\kappa j W .
\end{equation}
The linear inequalities below give the bounds in
\eqref{eq:linear4} at every limiting zero.
\begin{equation}\label{eq:linear4}
 \begin{gathered}
 -0.0223<j<0.00031,\qquad -0.222<W<0.079,\qquad
                  |h_*\dot{\mathcal H}-U+V|<0.29,\\
          |\ell(B_W R_0)|<0.24,\qquad |\ell(B_W Q)|<0.23 .
 \end{gathered}
\end{equation}
In this formula $\dot{\mathcal H}$ denotes the limiting
$\ell(DN-ND)$.

\paragraph{The linear certificate.}
For $b\in[b_-,b_+]$ take the ordered lists
\[
 \begin{aligned}
 S&=(0,0.24,0.55,0.9,1.3,1.8,2.5),\\
 T&=(0,0.08,0.6,1.8,3.2,4.5,5.8,7,40).
 \end{aligned}
\]
All indices in the certificate start at zero. Let $s_k$ and $t_i$
run through $S$ and $T$, respectively. We form two lists, each
in lexicographic order of the indicated index triples. The first contains the $567$
products $L(t_i) E(s_k)L(t_j)$ indexed by $(i,k,j)$. The second
contains the $441$ products $E(s_k)L(t_i)E(s_l)$ indexed by
$(i,k,l)$. Thus the unsigned indices of these products
are $63i+9k+j$ and $567+49i+7k+l$, respectively. We concatenate the lists and multiply each product by
$\exp(-b_+\sum s)$, where the sum is over the interruption lengths
of that product.
Denote the resulting matrices by $G_i(b_+)$ for $0\le i<1008$.
By \eqref{eq:support}, $|\ell(G_i(b_+))|\le1$ in the limit.
The array \texttt{basis} in \texttt{checks/four/support.json}
(\sect{sec:data}) is
\[
 (27,0,39,129,193,225,28,32,351,99,291,102,100,289,104,230).
\]
At $b_+=1.7$ we form a matrix by stacking the rowwise
vectorizations of the indicated $G_i$ in the listed order. The resulting matrix is invertible and
its inverse has maximum absolute row sum less than $16$. Hence every coordinate of the
functional has modulus less than $16$. The same argument applies
to the limiting pairings at different times.

For \eqref{eq:linear4} we use $[b_-,b_+]=[1.358,1.7]$.
The rows begin with the $G_i$ followed by their negatives, all
with upper bound one. The six additional constraints have the indicated quantities
as upper bounds and occur in the order shown.
\[
 \begin{array}{c|rrrrrr}
   \text{matrix}&D^2&-N&N&N^2&I&D\\
   \text{bound}&0&-b_-&b_+&b_+^2&1&0 .
 \end{array}
\]
The final two are equalities and all follow from \eqref{eq:zeros}.
For each of $P,B_W,h_*(DN-ND)-B_U+B_V,B_W R_0,B_W Q$, in
that order and with both signs starting with the positive sign,
use the corresponding list \texttt{point}[$j$], $0\le j<10$,
in \texttt{checks/four/support.json}. Its entries are pairs of
row index and decimal multiplier. The signed words occupy
rows $0$--$2015$ and the displayed six rows have indices
$2016$--$2021$. Only the last two admit negative multipliers.
For example the positive target $P$ uses indices
$1200,2016,2020,2021$ with respective weights
\[
  10^{-14}(14957875649,\ 33683360643,\ 14957875649,\ 7987129196).
\] If the combination
gives matrix $Z$ and upper bound $q$, then for target $Y$
\begin{equation}\label{eq:pointcert}
                \ell(Y)\le q+16\sum_{i,j}|(Z-Y)_{ij}|.
\end{equation}
The ten comparisons in \texttt{four/switches.py} at $126$ bits
verify \eqref{eq:linear4}. This calculation includes the residual
in \eqref{eq:pointcert} and checks
$58<\kappa<59$, $0<u_*<0.108$, $0<w_*<0.856$,
$54<\beta_0=1/h_*-1<55$.

\paragraph{Orientation.}
By \eqref{eq:rankcross} and \eqref{eq:linear4},
$U+V>2.26$ and $|UV|<59\cdot0.0223\cdot0.222<0.293$.
If the smaller term were at least $0.14$, the product would be
at least $0.14(2.26-0.14)>0.293$. If it were at most $-0.14$
the absolute product would be larger still. Thus the smaller has
modulus below $0.14$ and the larger lies in $(2.12,5.4)$ by
\eqref{eq:rankcross}. The larger plus $\kappa j$ exceeds
$b+0.781$. By \eqref{eq:linear4} the derivative is bounded away
from zero, with $U$ large on an upward crossing and $V$ large on
a downward crossing. By compactness of the pairings these zeros
are transverse for all sufficiently small $\eta$.

\subsection{Excluding short transmission segments}

Suppose there are complete transmissions of length at most $0.06$
for arbitrarily small $\eta$. Passing to a subsequence, we take
limits of the durations and the endpoint pairings. Subscripts
$i,f$ refer to the initial and final endpoints.
The initial crossing is upward and the final crossing downward.
Conjugation by $L(t)$ along a transmission leaves $j$ unchanged.
The scalar subtraction cancels, and the rank-one factorization
also gives
\begin{equation}\label{eq:fastUV}
             U_i V_f=\ee^{\beta_0 t}\kappa j\,\ell_i(B_W L(t)).
\end{equation}
Indeed $V_f=\ee^{\beta_0 t}p_i PBL_0 L(t)X_i$ before taking the
limit. The product with $p_i L_0BP X_i$ is \eqref{eq:fastUV}.
Expanding the rotation block of $L(t)$ gives
\[
 |\ell_i(B_W L(t))|
 \le0.222+0.23\big(0.108t+(0.856t)^2/2\big)
                       +0.24\cdot0.856t<0.24.
\]
Consequently $|U_iV_f|\le7\kappa|j|$. For $j\ge0$ this is less
than $0.13$, whereas both factors exceed $2.12$. For $j<0$
each factor exceeds $2.1+\kappa|j|$, and
$(2.1+\kappa|j|)^2>7\kappa|j|$. Both cases are impossible,
including a zero limiting duration.

\subsection{Excluding short interruptions}

We consider the two intervals $[1.358,1.5]$ and $[1.5,1.7]$ for
$b$, taking $s_0=0.8$ and $0.65$, respectively. Suppose a complete
interruption of length $s\le s_0$ occurs for arbitrarily small
$\eta$. We set
\[
         F=E(s),\qquad z(Y)=\ee^{-(b+\eta)s}p_f Y X_i .
\]
Then $\ell_i(Y)=z(FY)$ and $\ell_f(Y)=z(YF)$ for the same-time
pairings at the two ends. Pass to a convergent subsequence of
$z,s,b$. In the limit $|z(G_j(b_+))|\le\ee^{-b_-s}$ by
\eqref{eq:support}. The coordinates of $z$ have modulus at most
$16$ by the basis at $1.7$. The following ordered constraints are
linear in $z$.
\begin{enumerate}
 \item Use the two signed lists of words for $z$, replacing
 $\ee^{-b_-s}$ by its upper secant on the current interval.
 \item Use the same signed words with upper bound one, followed by
 the four inequality rows $D^2,-N,N,N^2$ of the point calculation
 and $B_U,B_V$ with upper bounds $5.4$. Use this entire list
 first for $\ell_f$, then for $\ell_i$, using $b_-,b_+$ from
 the current interval.
 \item Use $|U_i|\le0.15$ and $|V_f|\le0.15$, each in positive then
 negative order. Next use $V_i+\kappa j_i\ge b_-+0.75$,
 $U_f+\kappa j_f\ge b_-+0.75$, written as upper bounds on the
 negatives. These follow from the downward and upward crossings.
 \item Use the equalities $z(F)=1$, $z(DF)=z(FD)=0$.
\end{enumerate}

We divide $[0,s_0]$ into three equal subintervals and map each
affinely to $[0,1]$. Each row $z(A(s))\le q(s)$ or equality
has degree at most three because $N^4=0$.
The row indices for items 1--4, in order, are
\[
  0\text{--}2015,\quad
  2016\text{--}4037\ (\ell_f),\quad4038\text{--}6059\ (\ell_i),
  \quad6060\text{--}6065,\quad6066\text{--}6068 .
\]
The array \texttt{arcs}[$d$][$j$][$r$] in
\texttt{checks/four/support.json} lists pairs of row index and
multiplier. The index $d=0,1$ selects the interval for $b$ in the
order given above. The index $j=0,1,2$ selects a third in increasing
time, and $r=0,1,2,3$ is the cubic Bernstein index.
Unlisted entries are zero. Only rows $6066$--$6068$ may have
signed coefficients. The product of basis elements
$i,j$ has degree-six index $i+j$ and factor
$\binom3i\binom3j/\binom6{i+j}$. With $A_k,q_k$ the resulting
degree-six coefficients after summation, all six intervals satisfy
\begin{equation}\label{eq:arctest}
             |q_k+1|+16\sum_{i,j}|(A_k)_{ij}|<10^{-5}
                                         \quad(0\le k\le6).
\end{equation}
Indeed \texttt{four/switches.py} computes the cubic coefficients
from $F$ and its derivatives at the left endpoint and the value
at the right endpoint. A second computation in
\texttt{four/resegment.py} reconstructs the degree-six polynomial
from seven rational nodes and bounds its power coefficients after
centering. The bounds \eqref{eq:arctest} imply $z(A(s))-q(s)>1-10^{-5}$
by positivity and partition of unity of the Bernstein basis,
contradicting the combined inequality. This proves both remaining
rows of \eqref{eq:mindur}.

\section{A quadratic bound for complete products}\label{app:blocks}

We finish the proof of \Prop{prop:allpulse}. For each order we
construct a single quadratic norm in which \emph{complete} products
over the ranges \eqref{eq:mindur} are nonexpanding, before the
subtraction in \eqref{eq:deduct}. The same calculation identifies
all neutral periodic switchings at the two critical rows.

\subsection{A metric determined by two contacts}

We return to the bases $T_3,T_4$ of \eqref{eq:T3} and \eqref{eq:T4}. Write
$M_b(s,t)=\ee^{-bs}E(s)L(t)$, with $N,D$ in these coordinates
and the row fixed at $k_*$. Let $M_i=M_{a_*}(s_{i*},t_{i*})$.
We choose right eigenvectors $r_i$ and left eigenvectors $q_i$ for
the eigenvalue
$\sigma_i$ in \Def{def:nine}, with $q_i r_i=1$. In order three we form the cross products of rows one and three
and of columns one and three of $I-\sigma_i M_i$, and scale
$r_i$ so that $(r_i)_3=1$. In order four we start with first
coordinate one and solve the last three equations for $I+M_i$
and its transpose. We then normalize $r_i$ to unit Euclidean norm
with positive first coordinate. In both
cases the nonzero minors and nonzero left-right pairings, checked
in \texttt{checks/three/blocks.py} and \texttt{checks/four/blocks.py}
respectively, give algebraic simplicity
since the nullity is one and a generalized eigenvector would
imply $q_i r_i=0$.

Put $f=q_1r_2$, $g=q_2r_1$. The root enclosures give $0<fg<1$.
For the first two rows of $C$ take
\begin{equation}\label{eq:metric}
                   q_1,\qquad
        \sqrt{\frac{f/g}{1-fg}}\,(q_2-gq_1).
\end{equation}
All other rows annihilate $r_1,r_2$. In order three take the
row with last entry $1/\sqrt{10}$. In order four prescribe the
first two entries of the two remaining rows by the matrix
\[
                  \begin{pmatrix}
                    0.144&-0.462\\ -4.112&-4.362
                  \end{pmatrix}.
\]
Solving for the other entries is nonsingular, and the resulting
$C$ is invertible in each order. By \eqref{eq:metric},
$C\T C r_1=q_1\T$ and $C\T C r_2=(f/g)q_2\T$.

We will prove that $\|Y\|_2\le1$ for $Y=C M_b(s,t)C^{-1}$ whenever
$(b,s,t)$ belongs to one of the closed ranges in \eqref{eq:blocks}.
\begin{equation}\label{eq:blocks}
 \begin{array}{crll}
       n&b & s & t\\
       \hline
       3&a_*&s\ge1.1&t\ge0.008\\
       4&a_*&s\ge0.8&t\ge0.06\\
       4&1.5&0.65\le s\le0.8&t\ge0.06 .
 \end{array}
\end{equation}
Equality occurs only at the two contacts in each order at $a_*$.
Increasing $b$ by $\Delta b>0$ multiplies $Y$ by
$\ee^{-\Delta b\,s}<1$.

Define
\begin{equation}\label{eq:testnorm}
               F_2=\|Y\|_F^2,\qquad H=\det(I-Y\T Y).
\end{equation}
We check $F_2<2$ and $H\ge0$. At most one singular value can
then reach one, and none can exceed one. At a contact $Y$ and
$Y\T$ both act on $Cr_i$ by $\sigma_i$. Hence $H=0$ there.
For either duration derivative $\partial$, \eqref{eq:nine} and
simplicity give $q_i(\partial M_i)r_i=0$ since
$\adj(I-\sigma_i M_i)$ is a nonzero multiple of $r_iq_i$.
It follows that $(Cr_i)\T\partial(Y\T Y)(Cr_i)=0$.
The adjugate of $I-Y\T Y$ is zero or a multiple of
$(Cr_i)(Cr_i)\T$, proving
\begin{equation}\label{eq:criticalH}
                 H=\partial_s H=\partial_t H=0
                                 \quad\text{at each contact}.
\end{equation}
These identities are used exactly, including when the fast
exponential is extremely small.

\subsection{The quadratic norm in dimension three}\label{sec:quad3}

Use $\delta,\beta_0,\omega$ from \app{app:switch3}.
For $r=\ee^{-\delta t}$, $f_0=\ee^{-\beta_0 t}$,
$F_2$ is $\ee^{-2a_*s}$ times the row $(1,s,\ldots,s^4)$
multiplied by a constant matrix and the column
\[
  (r^2,\ r^2\cos(2\omega t),\ r^2\sin(2\omega t),\
    r f_0\cos(\omega t),\ r f_0\sin(\omega t),\ f_0^2)\T .
\]
Indeed collect the Frobenius inner products after expanding
$E(s)$ in powers of $s$ and $L(t)$ in its two modal blocks.
For $\|\adj Y\|_F^2$ use
$\adj Y=\ee^{-2a_*s} C(\adj L(t))E(-s) C^{-1}$, with slow
rotation reversed and $(r,f_0)$ replaced by $(r f_0,r^2)$.
The scalar factor after squaring is $\ee^{-4a_*s}$. Thus
\[
       H=1-F_2+\|\adj Y\|_F^2-\ee^{-6a_*s-4\delta t-2\beta_0 t}.
\]
All basis functions are closed under differentiation by constant
matrices, giving the partial derivatives through order two.

For $s\ge12$ or $t\ge100$ bound each term of $F_2$ by the
absolute coefficient times $s^k\ee^{-2a_*s-2\delta t}$ at its
maximum on the appropriate strip. The maximizing $s$ is the larger
of the left endpoint and $k/(2a_*)$. The resulting bounds are
$0.006$ and $0.005$ respectively. On $[1.1,12]$ start the
$t$ subdivision at
\[
 0.008,\ 0.01,\ 0.012,\ 0.016,\ 0.025,\ 0.05,\ 0.1,\ 0.3,\
                       1,\ 3,\ 5,\ 7,\ 12,\ 24,\ 50,\ 100 .
\]
On each rectangle we first test $F_2<2$ and $H>0$. We use either
a direct enclosure or the center value with error bounded by the
sum of the half widths times the corresponding absolute derivative
bounds. If $F_2<2$ but the test on $H$ is inconclusive, we can
enlarge the rectangle to contain a contact and check $H_{ss}>0$
and $H_{ss} H_{tt}>H_{st}^2$ on the entire enlargement. Strict convexity
and \eqref{eq:criticalH} give $H\ge0$ with equality only at the
contact. The implementation tries the rectangular hull with a
contact only for radii below $(0.4,0.5)$, componentwise. It skips
a contact if either center distance is certified to exceed the
corresponding cutoff in $(0.5,0.55)$. For an unresolved rectangle
of widths $w_s,w_t$ we bisect $s$ if $w_s>\lambda w_t$,
otherwise $t$. Here $\lambda=50$ if the upper $t$ endpoint is
below $0.03$, and $1$ otherwise. The $112$-bit check gives $25133$ nodes,
$501$ direct leaves, $11975$ first-derivative leaves and $98$
strict convexity leaves.

\subsection{The quadratic norm in dimension four via exterior powers}\label{sec:quad4}

In order four the constant full-transmission mode persists at
large $t$. We retain it in the determinant estimate. By the
Cauchy--Binet formula,
\begin{equation}\label{eq:wedge}
                 H=1+\sum_{k=1}^4(-1)^k
                               \|\textstyle\bigwedge^k Y\|_F^2 .
\end{equation}
The entries of $\bigwedge^k Y$ are the minors of order $k$.
Each nonzero minor of $\ee^{sJ}$ has degree equal to the sum
of the column indices minus the sum of the row indices, hence
at most $k(4-k)$. Constant multiplications preserve the degree
bound, so the coefficients for $\bigwedge^k(CE(s))$ are recovered
by interpolation at the integers from zero to $k(4-k)$.

In $\bigwedge^k L(t)$ selecting zero or two indices from the
rotation plane contributes only a scalar, and selecting one gives
a single sine or cosine. After squaring and using the angle addition
formulas we obtain
\[
                F_2=S(s)\mathcal F T(t),\qquad
                H=1+S(s)\mathcal D T(t).
\]
The row $S$ has entries $s^j\ee^{-2kb s}$ for $0\le j\le2k(4-k)$.
The column $T$ has entries $\ee^{-(r u_*+l\beta_0)t}$ times one,
$\cos(m w_* t)$ or $\sin(m w_* t)$, with
$0\le r\le4$, $0\le l\le2$, $1\le m\le2$. Nonzero frequencies
have $r>0$. The two coefficient matrices are sums of Frobenius
products as specified by \eqref{eq:wedge}, with only $k=1$
used for $\mathcal F$.

For $s\ge10$ each term of $S$ decreases. The sum of the absolute
coefficient bounds for $F_2$ at $s=10$, using $|T_j|\le1$, is less
than $0.00013$. On the remaining intervals in \eqref{eq:blocks}
split $t$ at
\[
 0.06,\ 0.085,\ 0.12,\ 0.18,\ 0.3,\ 0.5,\ 1,\ 3,\ 5,\ 7,\
                                      10,\ 20,\ 40,\ 80,\ +\infty .
\]
On the last strip keep the constants and bound each other term
of $T$ by $\pm\exp(-80(r u_*+l\beta_0))$.

On finite intervals either univariate column $v=S\T,T$ satisfies
$v'=Dv$ for a constant matrix $D$ of the basis derivatives.
For $x=x_0+\Delta z$, $0\le z\le1$, use the Taylor polynomial
through degree nine with an interval coefficient of $z^{10}$
given by
\[
                   \frac{\Delta^{10}}{10!}D^{10}
                                    v([x_0,x_0+\Delta]).
\]
Taylor's theorem justifies these enclosures componentwise. In the
degree-ten Bernstein basis the coefficients of $z^j$ are
$\binom ij/\binom{10}j$ for $i\ge j$ and zero otherwise.
We multiply the two Bernstein tables with $\mathcal F$ or
$\mathcal D$ between them. The range of each resulting expression lies in the
hull of its coefficients. This also applies to derivatives by
multiplication with the corresponding derivative matrices.

Test $F_2<2$ and $H>0$ coefficientwise. As in the cubic check we
can replace the strict test on $H$ by convexity on an enlargement
containing the exact contact, checking
$\inf H_{ss}>0$ and
$(\inf H_{ss})(\inf H_{tt})>(\sup|H_{st}|)^2$. The enlargement
uses a grid of spacing $10^{-9}$. For finite rectangles with
$F_2<2$ we skip a contact if either distance from the lower corner
is certified to exceed the corresponding cutoff in $(0.4,0.6)$.
We take the hull with the grid box extending ten units each way
from the truncated contact indices and check strict containment
of the exact contact.
On the infinite strip we split $s$ only. Elsewhere we bisect
$s$ if $w_s>\lambda w_t$, otherwise $t$, rounding the grid
midpoint down. Here $\lambda=10$ if the lower $t$ endpoint is
below $0.25$, and $1$ otherwise. At $122$ bits the range at $a_*$
uses $1964$ nodes with $986$ direct leaves and three convexity leaves.
The range at $1.5$ uses $42$ nodes with $28$ direct leaves. These
computations in \texttt{four/blocks.py} complete \eqref{eq:blocks}.
The check in \texttt{four/reblock.py} also evaluates the norm
inequality using direct matrix enclosures.

\subsection{From complete products to every measurable signal}\label{sec:allswitch}

We can now return to the trajectories of \app{app:extreme}. The
two complete-product estimates yield the required bound without
any restriction on switching in \eqref{eq:lowpair}.

\begin{proof}[Proof of \Prop{prop:allpulse}]
Suppose $\Lambda(a_*)>0$. We fix a sufficiently small positive
$\eta$ and the corresponding $b$ in \eqref{eq:deduct}. On arbitrarily
long norm-preserving trajectories, the complete segments alternate
and satisfy \eqref{eq:mindur} by Appendices~\ref{app:switch3}
and~\ref{app:switch4}. We remove at most two segments or parts of segments at each end.
The remaining segments form consecutive pairs, each consisting
of a complete transmission followed by a complete interruption. Before the
common subtraction, every such two-segment factor is nonexpanding
in the same $C$ norm by \eqref{eq:blocks}. Both individual
semigroups before subtraction are bounded for all positive
durations, including the neutral mode in dimension four. Thus the
transition on an interval of length $l$ has norm at most
$K\ee^{-\eta l}$ in these coordinates, for some $K$ independent
of $l$. The same estimate up to a fixed factor holds in
$\mathcal N$, contradicting norm preservation as $l\to\infty$.

Hence $\Lambda(a_*)\le0$. The contact products in \eqref{eq:nine}
give the reverse inequality by repetition. The zero-exponent
construction in \sect{sec:zeros} with $\eta=0$ now gives the common nonexpanding
norm at $a_*,k_*$, finishing the proof.
\end{proof}

The equality directions also determine all the neutral periodic
products. We state the result for the unrestricted auxiliary pair,
where the scalar weights are part of the generators.

\begin{cor}\label{cor:neutral}
For $n=3,4$ fix $k=k_*$ and $b=a_*$ in \eqref{eq:lowpair}.
Let $\alpha$ be a measurable periodic control with values in
$[0,1]$. Its period matrix has spectral radius one if and only if
one of the following holds up to time translation and null sets.
\begin{enumerate}
\item For one fixed $i\in\{1,2\}$, $\alpha$ repeats transmission
for $t_{i*}$ followed by interruption for $s_{i*}$.
\item In dimension four, $\alpha=1$ almost everywhere.
\end{enumerate}
\end{cor}
\begin{proof}
\noindent\textbf{Necessity.}
Suppose a multiplier has modulus one. We choose a real eigenline
or a real invariant plane on which a subsequence of powers of the
period matrix converges to the identity. This uses the real rotation representation for
a nonreal conjugate pair and compactness of the circle.
Nonexpansion then implies that any nonzero state in this subspace
keeps its norm at all integer periods and throughout each one.
On arbitrarily many periods the pullback in \sect{sec:zeros}
applies with $b=a_*,\eta=0$. At this value every zero satisfies
\eqref{eq:zeros} directly. The cross-time bound \eqref{eq:support}
holds without a limit, so the proofs in Appendices~\ref{app:switch3}
and~\ref{app:switch4} give transversality and \eqref{eq:mindur}
on these trajectories. All zeros in the interior are therefore crossings, and there
are only finitely many in any period. Away from them the sign in
\eqref{eq:sw} determines the control almost everywhere. Thus either
$\alpha=0$ almost everywhere, $\alpha=1$ almost everywhere, or the
control alternates between the two values up to null sets. In the
last case each switch in the interior is a zero by continuity.
Taking a period inside a longer run of periods, we obtain
\eqref{eq:mindur} for every full interval between switches,
including one that crosses a period boundary. Constant interruption
is strictly stable, and
constant transmission is neutral only in dimension four.

In the switching case we translate time so that the period starts
at the end of an interruption. The new period matrix is similar to
the original one.
Its factors satisfy \eqref{eq:blocks}. Since its spectral radius
is one, its Euclidean norm in the $C$ coordinates is one, and a
maximizing unit vector must give equality in each factor. By \eqref{eq:blocks}, \eqref{eq:testnorm} and the strict tests in
Sections~\ref{sec:quad3} and~\ref{sec:quad4}, each factor must be a
contact and its unique equality line is $\R C r_i$, mapped to
itself. These lines differ since $fg<1$. Hence every factor has
the same contact type.

\noindent\textbf{Sufficiency.}
We check the two possibilities separately.

\noindent\textbf{(1)} By \eqref{eq:nine}, the repeated product
has a multiplier of modulus one.

\noindent\textbf{(2)} In dimension four the first column $b(-1)$ of
$T_4$ in \eqref{eq:T4} satisfies $D_1 b(-1)=0$, since
$\chi(-1)=0$. Thus $\ee^{tD_1}b(-1)=b(-1)$, giving
a multiplier equal to one.

In both cases the common nonexpanding norm bounds the spectral
radius by one.
\end{proof}

\section*{Declaration of AI use}
OpenAI GPT-6.3 Astra, accessed through Codex, was used to assist in
developing mathematical arguments, checking symbolic calculations,
drafting and revising the manuscript, and reviewing the proofs and
reproducibility materials. The author takes responsibility for the
mathematical conclusions and the final content of the manuscript.

\end{document}